\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newcommand{\C}{\mathbb C}
\newcommand{\Sn}{\mathfrak S}
\newcommand{\OO}{\mathcal O}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathbb P}

\newcommand{\cA}{\mathcal A}

\newcommand{\Ht}{\widetilde H}
\newcommand{\one}{\mathbf 1}
\newcommand{\bw}{\bigwedge}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Ann}{Ann}

\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}

\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{9D421C}
\definecolor{bluegrey}{HTML}{DCECF2}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\renewcommand{\arraystretch}{1.11}
\newcommand{\m}{\mathfrak m}
\newcommand{\JJ}{\mathcal J}
\newcommand{\FF}{\mathcal F}
\newcommand{\KK}{\mathcal K}
\newcommand{\CC}{\mathcal C}
\newcommand{\SH}{\mathbb S}
\newcommand{\AAf}{\mathbb A}
\newcommand{\RG}{\mathbf R\Gamma}
\newcommand{\RH}{\mathbf R\mathcal Hom}
\newcommand{\tL}{\otimes^{\mathbf L}}
\newcommand{\rstar}{\mathbf Rr_*}
\newcommand{\DD}{\mathbf D}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Std}{Std}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Supp}{Supp}

\hypersetup{pdftitle={Bergeron's Modules conjecture and the Carlsson-Mellit Tor conjecture for powers of nabla},pdfauthor={Eren Ercan}}
\title[Bergeron's Modules conjecture]{Bergeron's Modules conjecture and the Carlsson--Mellit\\ Tor conjecture for powers of nabla}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\DeclareMathOperator{\CT}{CT}
\newcommand{\EE}{\mathcal E}
\newcommand{\Vd}{\mathcal V}
\DeclareMathOperator{\Spec}{Spec}
\newcommand{\eps}{\varepsilon}
\newcommand{\cM}{\mathcal M}
\newcommand{\cI}{\mathcal I}
\DeclareMathOperator{\rk}{rank}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\A}{\mathbb A}
\newcommand{\pd}{\operatorname{pd}}
\newcommand{\depth}{\operatorname{depth}}
\newcommand{\Alt}{\operatorname{Alt}}
\hypersetup{pdftitle={Bergeron's Modules conjecture and the Carlsson-Mellit Tor conjecture for powers of nabla},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
We prove Bergeron's Modules conjecture for every hook and the Carlsson--Mellit Tor conjecture for the positive affine Springer fibre in every rank and at every positive power. The inert determinant and the marked Vandermonde derivative define the same ideal in diagonal coinvariants at each arm. For every partition $\lambda$, the corresponding ordered Koszul complex of the Procesi bundle is a Cohen--Macaulay sheaf shifted by the number of boxes below the diagonal. Its annihilator is radical. We determine its support and count the generic ranks by pairs of semistandard tableaux. We obtain the equivariant Betti spaces for permutation graphs and all positive powers of the alternating ideal, a positive binomial formula for the multiplicities, and rectangular Delta equations in every width above an explicit power bound. With free ordered points we determine the last Tor degree at each positive power. We compute the Betti numbers of every punctual Procesi fibre from the multiplication table of its algebra and prove Turner's product formula for two levels of pair orders.
\end{abstract}
\maketitle
{\small\tableofcontents}
\begin{center}\small\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}p{.24\linewidth}Xr@{}}
\toprule
Input & Conclusion & Result and proof\\\midrule
Every hook, two rows & The same ideal and normalized hook character & \hyperref[ma]{A}, \hyperref[descent]{\S\ref*{descent}}\\
Every $k\ge1$ & All first returns in one descending chain & \hyperref[mb]{B}, \hyperref[returns]{\S\ref*{returns}}\\
Any slot partition & One Tor degree and double Schur positivity & \hyperref[mc]{C}, \hyperref[bound]{\S\ref*{bound}}--\hyperref[concentration]{\ref*{concentration}}\\
Alternating ideal & All bigraded Betti spaces of every power & \hyperref[betti]{Corollary \ref*{betti}}\\
Every arm & Cohen--Macaulay quotients and duality & \hyperref[md]{D}, \hyperref[identify]{\S\ref*{identify}}\\
Any input and label & Splitting and degree $n-d$ in the power & \hyperref[me]{E}, \hyperref[degree]{Corollary \ref*{degree}}\\
Affine Springer fibre & One weight step for each left type & \hyperref[mf]{F}, \hyperref[gkm]{\S\ref*{gkm}}\\
Support cycles & Generic lengths and Littlewood--Richardson coefficients & \hyperref[mg]{G}, \hyperref[cycles]{\S\ref*{cycles}}\\
Rectangular skews & One power bound for all widths and Delta products & \hyperref[mh]{H}, \hyperref[rect]{\S\ref*{rect}}\\
Punctual components & Tableau multiplicities, classes, degrees and limit laws & \ref{sc:main}--\ref{sc:many}, \S\ref{sc:geom}\\
All simple labels & Radical annihilator and the rectangular trace & \ref{rs:rad}, \ref{rs:rect}, \S\ref{rs:finish}\\
Additional ordered points & Blocks, regular equations and signed positivity & \ref{rs:global}, \ref{rs:test}, \S\ref{rs:eqns}\\
Every positive power & Last Tor degree for general equations & \ref{op:test}\\
Punctual algebras & Betti numbers and minimal generator counts & \ref{op:sing}, \ref{op:standard}\\
Two levels of pair orders & Turner's product formula and the criterion for freeness at all powers & \ref{op:prod}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Two determinants and one filtration}\label{opening}

In a Vandermonde determinant replace the column of exponent $a$ by an inert column $\theta$. Differentiating all the labels together moves the missing exponent from $a$ to $a+1$. Bergeron asked for the character of what is lost at each step \cite[Conjecture 1.2]{B}. Theorem~\ref{ma} answers this question. Its proof gives a geometric model for every Schur input, stated in Theorem~\ref{mc}. The same model proves the Tor conjecture of Carlsson and Mellit \cite[Conjecture A]{GKM} by identifying the equivariant homology of their positive affine Springer fibre with the space of sections in Theorem~\ref{mc}. The comparison is in \S\ref{gkm}.

Put $N=n-1$, where $n\ge1$. Write $X_i=(x_i,y_i)$, $R=\C[X_1,\ldots,X_n]$, $I=R^{\Sn_n}_+R$ and $R_n=R/I$. For $0\le a\le N$ put
\[
 D_a=\det[\,\theta_i,\ x_i^j\ (0\le j\le N,\ j\ne a)\,]_{i=1}^n,
 \qquad Q_a=\sum_i\theta_i\partial_{x_i}^a\Delta_n,\qquad
 \Delta_n=\det[x_i^j]_{i,\,0\le j\le N}.
\]
Take the spans generated by ordinary derivatives in the $X_i$ and by
\[
       \sum_i w_i\partial_{x_i}^r\partial_{y_i}^s,
       \qquad w=x,y,\quad r+s>0 .
\]
Row changes give the mixed derivatives from the pure powers in \cite[(5)]{B}. Denote the spans from $D_a,Q_a$ by $M_a,F_a$ respectively. At zero we include $F_1$ in $F_0$, so that $F_0=(\sum_i\theta_i)\mathcal H_n\oplus F_1$, with $\mathcal H_n$ the two-row diagonal harmonics. Put $M_n=F_n=0$. The label group permutes the $X_i$ together with their $\theta_i$. The inert variables have weight one in the multiplicative notation for characters.

Write $[\,\cdot\,]$ for the graded Frobenius series in the label alphabet $Z$ with row weights $q,t$. The operator $\nabla$ multiplies $\Ht_\mu$ by $T_\mu=\prod_{(i,j)\in\mu}q^it^j$ with coordinates starting at zero. Put
\[
        G_a^{(k)}=(-qt)^{-a}\nabla^k s_{(a+1,1^{N-a})},\qquad G_a=G_a^{(1)}.
\]
The graded dual $(-)^\vee$ retains polynomial weights and transposes the row action. A polynomial acts on it by the transpose of the corresponding constant-coefficient differential operator.

\begin{maintheorem}\label{ma}
For all $n$ and $0\le a<n$,
\[
             [M_a/M_{a+1}]=[F_a/F_{a+1}]=G_a.
\]
After multiplying weights by $q^a$, both graded duals identify with the same bigraded $\Sn_n$-stable ideal $I_a$ of $R_n$. The maps in \eqref{ideals} describe the two embeddings. The isomorphism between the duals respects the row action before the shift.
\end{maintheorem}

The assertion for $M_a$ is the Modules conjecture, including every label type and every bidegree. The row specialization in its statement is essential. The ideal has a distinguished first coordinate, though the isomorphism between quotients is intrinsic.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\definecolor{gold}{HTML}{F5CA82}
\begin{scope}[x=.62cm,y=-.62cm]
\foreach \row/\n in {1/5,2/4,3/4,4/2,5/1}{
  \foreach \col in {1,...,\n}{
    \ifnum\row>\col \def\fillcell{sea}\else
      \ifnum\row=\col \def\fillcell{gold}\else\def\fillcell{bluegrey}\fi\fi
    \draw[draw=white,fill=\fillcell,line width=.8pt] (\col-1,\row-1) rectangle (\col,\row);
    \ifnum\row=\col \node at (\col-.5,\row-.5) {$\row$};\fi}}
\draw[black!75,line width=.7pt] (0,0) rectangle (3,3);
\end{scope}
\node[anchor=west,sea] at (3.45,-.34) {$6$ below};
\node[anchor=west] at (3.45,-1.04) {$3$ on the diagonal};
\node[anchor=west] at (3.45,-1.74) {$7$ above};
\node[anchor=west] at (3.45,-2.65) {$6+7=16-3$};
\draw[black!25] (7.47,.16)--(7.47,-3.27);
\begin{scope}[shift={(8.14,-.14)},x=.68cm,y=-.78cm]
\foreach \row/\n/\gen in {0/8/1,1/5/y,2/3/y^2}{
 \foreach \col in {1,...,\n}{
  \draw[white,fill=bluegrey,line width=.8pt] (\col-1,\row) rectangle ++(1,1);}
 \draw[white,fill=gold,line width=.8pt] (0,\row) rectangle ++(1,1);
 \node at (.5,\row+.5) {$\gen$};
 \draw[->,sea,thick] (1.15,\row+.5)--(\n-.14,\row+.5);
 \node[anchor=west,sea] at (\n,\row+.5) {$\n$};}
\end{scope}
\node at (10.98,-3.04) {$\dim B/xB=3$};
\end{tikzpicture}
\caption{Two bounds for $\lambda=(5,4,4,2,1)$. The six dark cells give the first possible Tor degree. The square requires at least three Jordan blocks for multiplication by $x$. On the right an algebra with blocks of lengths $8,5,3$ has the three indicated classes modulo $xB$. The block bound gives support dimension at most $13$. The seven cells above the diagonal give the complementary bound by duality, so only degree six remains.}\label{squarefig}
\end{figure}

Let $J\subset R$ be the ideal generated by alternating polynomials. The higher diagonal coinvariants in our sign convention are
\[
                 D^{(k)}=\sgn^{k-1}\otimes J^{k-1}/I J^{k-1}.
\]
Thus $D^{(1)}=R_n$. This notation with a superscript distinguishes these modules from the determinants $D_a$.

\begin{maintheorem}\label{mb}
For every $k\ge1$ there is a filtration by bigraded $\Sn_n$-stable $R_n$-submodules
\begin{equation}\label{chain}
    D^{(k)}=I_0^{(k)}\supseteq I_1^{(k)}\supseteq\cdots
          \supseteq I_N^{(k)}\supseteq I_n^{(k)}=0,\qquad
    [I_a^{(k)}]=q^a G_a^{(k)} \quad(0\le a<n).
\end{equation}
Here $I_a^{(1)}=I_a$. The quotient at $a$ realizes first return at $(k(a+1),a+1)$ in the compositional shuffle formula, with $q$ recording area. For $k>1$ the invariants generate each submodule. They are the sign multiplicity space in the preceding power.
\end{maintheorem}

Bergeron asked about inclusions inside higher diagonal coinvariants in the discussion of \cite[Questions 3 and 4]{O}. The character inequalities follow from the hook expansion of Haglund, Morse and Zabrocki \cite[Proposition 5.3]{HMZ} and the compositional shuffle theorem \cite{CM,M}. Blasiak, Haiman, Morse, Pun and Seelinger proved the Loehr--Warrington formula for powers of nabla on arbitrary Schur functions \cite{BH}. Here we construct the submodules and identify the two filtrations of determinants. The geometric input to the construction is a bound on each slot representation separately.

\section{The first possible Tor degree}\label{bound}

Write $H_n=\Hilb^n(\C^2)$, $B_n$ for the tautological algebra, $L_n=\det B_n$ and $P_n$ for the Procesi algebra of ordered points. Denote by $Z_n$ the Hilbert--Chow fibre over $n[0]$. This fibre is integral and Cohen--Macaulay of dimension $n-1$ in the smooth $2n$-fold $H_n$ \cite{Br,H1,H2}. We use the algebra normalization
\[
                 P_n^*=P_n L_n^{-1}\otimes\sgn ,
\]
where $*$ on bundles denotes the ordinary dual. Weight factors in formulas for bundles denote tensor products by representations. In particular $qt$ represents the determinant of the space of linear forms.

Use a second set of ordered pairs $Y_i=(u_i,v_i)$, put $S=\C[Y_1,\ldots,Y_n]$, and let $A_n$ be the coordinate ring of the reduced union of the graphs $Y_i=X_{\sigma(i)}$ for $\sigma\in\Sn_n$. Call the $X$ indices sites and the $Y$ indices slots. For a partition $\lambda\vdash n$ let $[\lambda]$ denote the Specht module, and put
\begin{align*}
  \KK_\lambda&=\Hom_{\Sn_Y}\bigl([\lambda],P_n\tL_S\C\bigr),&
  T_{\lambda,i}&=\Hom_{\Sn_Y}\bigl([\lambda],\Tor_i^S(A_n,\C)\bigr).
\end{align*}
Coordinates act on $P_n$ by evaluation. The remaining permutation action on $T_{\lambda,i}$ is on the sites. We use cohomological indexing, so a sheaf shifted by $[a]$ lies in degree $-a$.

Number rows and columns of a partition from one. Write $d=d(\lambda)$ for the side of its Durfee square and
\[
             b=b(\lambda)=\sum_{j\ge1}\min(j-1,\lambda_j).
\]
This counts the cells strictly below the diagonal. In particular $b(\lambda)+b(\lambda')=n-d$.

\begin{maintheorem}\label{mc}
For every partition $\lambda\vdash n$ the complex $\KK_\lambda$ is $\mathcal E_\lambda[b]$ for a nonzero Cohen--Macaulay sheaf of pure dimension $n-d$ on $Z_n$. Every ideal in its support lies in $(x,y)^d$. For $k\ge1$ put
\[
                 A_{n,k}=\Gamma(H_n,P_n\otimes P_n\otimes L_n^{k-1}).
\]
Then
\begin{align*}
   \Hom_{\Sn_Y}([\lambda],\Tor_i^S(A_{n,k},\C))
      &\simeq
          \begin{cases}
            \Gamma(Z_n,P_n L_n^{k-1}\otimes\mathcal E_\lambda), &i=b,\\
            0,&i\ne b ,
          \end{cases}\\
  [\Gamma(Z_n,P_n L_n^{k-1}\otimes\mathcal E_\lambda)]
      &=(-1)^b\nabla^k s_{\lambda'} .
\end{align*}
There is no higher cohomology in the displayed formula. In particular $A_{n,1}=A_n$, and each $(-1)^b\nabla^k s_{\lambda'}$ is Schur positive simultaneously in $q,t$ and $Z$.
\end{maintheorem}

Bergeron, Garsia, Haiman and Tesler credit Bousquet-M\'elou with the sign in \cite[Conjecture I]{BGHT}. In their notation $\iota(\lambda)=\binom{\ell(\lambda)}2+\sum_{i\le\ell(\lambda)}(i-1-\lambda_i)_+$, so $\iota(\lambda)\equiv b(\lambda)\pmod 2$. Thus the sign records the parity of the unique Tor degree. For each label and each fixed total degree the coefficients along the $q,t$ diagonal are symmetric and unimodal, by the Schur characters in two variables. Figure~\ref{squarefig} illustrates how the two bounds meet. Deleting sites bounds the first Tor degree. Imposing just one coordinate bounds the dimension of support, after which duality excludes every later degree.

\subsection{Two equivalences}
We use the derived McKay equivalence in the form of \cite[\S5]{H2}. On bounded coherent complexes both
\[
       \Psi_n(E)=\RG(P_n^*\otimes E),\qquad
       \Phi_n(E)=\RG(P_n\otimes E)
\]
are equivalences to the derived category of finitely generated equivariant modules on the ordered plane configuration space. They differ by a line bundle and sign. In particular $\Psi_n^{-1}(\C\otimes[\lambda])=\KK_\lambda$ by resolving the origin by its equivariant Koszul complex. The inverse of either functor takes complexes in degrees at most $c$ to complexes in degrees at most $c$. Indeed one resolves by equivariant projectives in those degrees, whose images are summands of sums of $P_n$ or $P_n^*$ respectively. Such finite resolutions exist by regularity and averaging.

We have
\begin{equation}\label{comparison}
 \RG(P_n\otimes P_n)=A_n,\qquad H^{-i}\Phi_n(\KK_\lambda)=T_{\lambda,i}.
\end{equation}
The first assertion uses \cite[Proposition 3.1]{BL} for vanishing and \cite[Remark 3.6 and Theorem 3.7]{E} for sections. The two polynomial actions are the evaluation actions in the two factors. The multiplication pairing identifies the dual Procesi module with the indicated determinant twist as a module over the ordered coordinates, since multiplication is commutative. The second assertion follows by tensoring with the finite Koszul complex in $Y$. Positive symmetric functions in the ordered points act null-homotopically on that complex, so the cohomology sheaves of $\KK_\lambda$ are modules on $Z_n$.

\subsection{Deleting sites and omitting slots}

We describe the restriction complex from \cite[Theorem 3.1, Remark 3.5 and proof of Theorem 3.7]{E}. For a set $U$ of $k$ sites and a set $D$ of slots write
\[
          N(U,D)=\Gamma(H_k,P_k^*\otimes B_k^{\otimes D}).
\]
There is no higher cohomology. On distinct points a section gives polynomial coefficients indexed by maps $D\to U$, using the coordinate idempotents in the tautological factors and the dual ordering basis. Slot coordinates act by the point at the assigned site. Write $N^+(U,D)$ for the submodule supported on surjective maps. At $U=\varnothing$ the space is zero unless $D=\varnothing$, when it is $\C$.

On $n$ sites the terms
\begin{equation}\label{restriction}
   \bigoplus_{|J|=j} N([n]\setminus J,D)\otimes\C[X_i:i\in J]
                                     \otimes\det\C^J
       \qquad (0\le j\le n)
\end{equation}
have cohomology $N^+([n],D)$ in degree zero only. The maps restrict assignments by deleting a site, with the alternating incidence signs. Adding a slot by the unit of $B$ commutes with restriction. When $D=[n]$, multiplication of the bijection components by their permutation signs gives
\begin{equation}\label{signs}
           N^+([n],[n])=A_n\otimes\sgn_X\otimes\sgn_Y .
\end{equation}
Indeed the generator of \cite[Theorem 3.7]{E} has those signs as entries, and its annihilator is the intersection of the graph ideals. Relabelling either side multiplies the generator by sign.

For each $D\subseteq[n]$ take the Koszul complex on the slot coordinates in $D$ in \eqref{restriction}. Put this complex in additional degree $-|[n]\setminus D|$ with the orientation line of the missing slots. The maps insert a unit and include the old Koszul complex in the new one. We use the ordinary tensor signs for complexes. In this calculation the site coordinates are left free. Taking restriction cohomology first leaves only $D=[n]$, since a smaller set cannot map onto all sites. The result is $A_n\tL_S\C$ with the two signs of \eqref{signs}.

Now fix $J$ in \eqref{restriction} and put $k=n-j>0$. Inside derived sections on $H_k$ each slot contributes, with internal weights suppressed,
\begin{equation}\label{single}
 T=\bigl[B_k\xrightarrow{\beta\mapsto(-y\beta,x\beta,0)}
       B_k^{\oplus2}\oplus\OO\xrightarrow{(u,v,c)\mapsto xu+yv+c} B_k\bigr]
           \quad\text{in degrees }-2,-1,0.
\end{equation}
The scalar term inserts the missing slot. The last arrow is onto because $1,xB_k,yB_k$ span every quotient algebra. Write $T=V[1]$ in the derived category by replacing the last two terms by the kernel, so $V$ has degrees $-1,0$. The permutation action on $T^{\otimes n}$ is the tensor action with Koszul signs. Passing to $V^{\otimes n}[n]$ introduces sign on the slots, cancelling the slot sign in \eqref{signs}. Consequently the $\lambda$-part of the untwisted complex has a filtration in the derived category whose terms, up to the site orientation and site sign, are
\begin{equation}\label{column}
   \Psi_k(\SH_\lambda V)\otimes\C[X_i:i\in J]\,[k].
\end{equation}
Here $\SH_\lambda$ is the Schur functor with tensor signs. The shift is $n-j$. The terms for a fixed $j$ are induced from the stabilizer of $J$. At $k=0$ only the empty slot set remains, and its orientation cancels the slot sign. This gives the trivial slot type in degree zero.

\subsection{The cost of a large socle}
At a point of $H_k$ let $s$ be the socle dimension of the local factor at zero, with $s=0$ if the origin is absent. The fibre of $V$ has cohomology of dimensions $s,s+1$ in degrees $-1,0$. Indeed the kernel at the left of \eqref{single} is the common kernel of $x,y$, and the alternating rank of $V$ is one.

\begin{lemma}\label{socdim}
In any fixed Hilbert--Chow fibre the stratum with this value of $s$ has dimension at most $k-\binom{s+1}2$. At a point of this stratum the cohomology of $\SH_\lambda V$ vanishes in degrees above $-D_s$, where
\[
               D_s=\sum_{j>s+1}\lambda_j .
\]
It vanishes in all degrees if $\lambda_{s+2}>s$.
\end{lemma}

\begin{proof}
For a punctual algebra of length $h$ represent multiplication by commuting nilpotent matrices $X,Y$ with a cyclic vector. If $X$ has $r$ Jordan blocks and centralizer dimension $c$, the nilpotents in its centralizer have dimension $c-r$. In fact the semisimple quotient is a product of full matrix algebras on the multiplicity spaces of the equal block sizes. Nilpotence cuts out their nilpotent cones.

On $\ker X$ the image of the centralizer is the full block triangular algebra ordered by size. This follows by mapping one cyclic summand $\C[x]/x^u$ to another of length $v$. The socle of the source can map nontrivially exactly when $v\ge u$. Choose complete flags on the equal-size multiplicity spaces and take the diagonal blocks strictly triangular. With flags fixed, $Y|_{\ker X}$ ranges over all strictly upper triangular matrices. The flags add back precisely the dimensions needed for the bound $c-r$.

Nullity at least $s$ costs at least $\binom s2$ further parameters. Read the columns in order. At the $j$th failure to enlarge the span, say at column $i$, the preceding span has dimension $i-j$ in the allowed space of dimension $i-1$. Sum the losses $j-1$ over the first $s$ failures, taking the finite union over their positions. Adding the orbit dimension $h^2-c$ and the vector, then dividing by free change of basis, leaves at most $h-r-\binom{s}{2}$. Since $r\ge s$, this proves the bound for the origin factor. Use the product over the other support points and their punctual dimensions for the assertion on $H_k$.

Near our point, cancel an invertible minor of the differential of $V$ to get a two-term free complex of ranks $s,s+1$. In a term with $i$ odd factors the even subdiagram has at most $s+1$ rows and the remaining skew diagram has $i$ boxes. The odd factors transpose the skew diagram. Thus $i\ge D_s$, and the first row below the even rows can have at most $s$ boxes. These claims also follow by filtering the tensor power by the set of odd positions and applying the Littlewood--Richardson rule.
\end{proof}

\begin{proof}[The lower bound in Theorem \ref{mc}]
For a coherent sheaf on $H_k$, cohomology vanishes above the maximum dimension of its support in a Hilbert--Chow fibre. This follows from properness, formal functions and the affine base. Apply this to each cohomology sheaf of $\SH_\lambda V$ in \eqref{column}. On a stratum meeting the support of its degree $-i$ sheaf one has $i\ge D_s$, so the resulting total degrees are at most
\[
             -k-i+k-\binom{s+1}2
                \ \le\ -D_s-\binom{s+1}2\ \le\ -b.
\]
Indeed the first $s+1$ rows contain at most $\binom{s+1}2$ cells below the diagonal, and the remaining rows have $D_s$ cells in all. This proves $T_{\lambda,i}=0$ for $i<b$. By \eqref{comparison} and the degree bound for $\Phi_n^{-1}$ we also have $\KK_\lambda\in D^{\le-b}$.
\end{proof}

\section{Support and duality}\label{concentration}

\subsection{The sign in one coordinate}

The size of the largest square is detected by using the two coordinates in succession. We first show that, at any algebra $B$, the Koszul homology for the $u_i$ contains only partitions with at most $\dim B/xB$ rows. The second coordinate can lengthen a partition. It cannot enlarge the Durfee square beyond this bound.

Let $W_h=\C^h$ be the permutation representation. On $H_h$ we use the Koszul complex of the first coordinates with coefficients in $P_h$, in degrees $-h,\ldots,0$. For this support calculation we suppress the internal powers of $q$.
\begin{lemma}\label{wedge}
Its sign multiplicity complex is
\[
          \OO\ \xrightarrow{x\wedge}\ B_h\
            \xrightarrow{x\wedge}\ \bw^2 B_h\longrightarrow\cdots
                      \xrightarrow{x\wedge}\bw^h B_h.
\]
It is supported on the schemes contained in the line $x=0$.
\end{lemma}
\begin{proof}
In degree $-i$ the multiplicity space is
$\Hom_{\Sn_h}(\bw^{h-i}W_h,P_h)$ by exterior duality. For $j=h-i$ the map from $\bw^jB_h$ to this space evaluates $f_1\wedge\cdots\wedge f_j$ on a list of $j$ labels by the determinant of their ordered evaluations.

Here is why this description works even at a nonreduced algebra. A covariant is specified by its value on the first $j$ labels, alternating in those and invariant in the others. Lift it to an ordered polynomial using generation of the Procesi algebra and average with those symmetries. Multisymmetric polynomials in the remaining points are generated by their power sums. Each such sum is the full trace minus the sum on the first $j$ points, so the lift reduces to an alternating polynomial in the first $j$ pairs with base coefficients. Alternating monomials give precisely the displayed determinants. This proves surjectivity, and both bundles have rank $\binom hj$ by the regular representation property of $P_h$. Under exterior duality the Koszul differential becomes insertion of $x$ by expansion of the determinant in the new column, with the choice of signs in successive degrees fixed accordingly. Where $x$ is nonzero in the fibre algebra this exterior complex is locally contractible.
\end{proof}

On the nested scheme use the maps
\[
       H_{h-1}\times\AAf^2\xleftarrow{\ p\ } H_{h-1,h}
                       \xrightarrow{\ r\ } H_h
\]
remembering the shorter algebra with the residual point, and the longer algebra. The nested Procesi formula of \cite[\S3.8]{H1}, \cite[Corollary 4.5]{G} is
\begin{equation}\label{nested}
       \rstar p^*(P_{h-1}\boxtimes\OO)=\Res_{\Sn_{h-1}}P_h .
\end{equation}
Ordered multiplication agrees in this formula, with the last label at the residual point. It agrees on distinct configurations and both sides are bundles.

\begin{lemma}\label{line}
Fix a scheme in $H_n$ with algebra $B$ and let $r_x=\dim B/xB$. In the derived fibre of the first-coordinate Koszul complex at this scheme every label partition has at most $r_x$ rows. In the fibre for both coordinates every partition $\lambda$ has $d(\lambda)\le r_x$.
\end{lemma}

\begin{proof}
Take $h\le n$ and impose just $u_1,\ldots,u_h$. Take sign under permutations of these $h$ labels. By \eqref{nested} this complex at length $n$ is obtained from Lemma~\ref{wedge} at length $h$ by adding one free point at a time using
\[
                        E\longmapsto\rstar\mathbf Lp^*(E\boxtimes\OO).
\]
Indeed apply \eqref{nested} termwise to the bounded complexes of bundles, whose terms have no higher direct images. The differentials are the indicated ordered multiplications. Taking sign is a direct summand operation. Thus the support lies among schemes having a length-$h$ subscheme on $x=0$, since derived pullback and proper direct image preserve the corresponding support inclusions at each step. Any such subscheme is a quotient of $B/xB$.

If $r_x<n$, take $h=r_x+1$. This complex is zero near our point in the derived category, so its derived fibre vanishes. Adding the remaining first-coordinate equations preserves that vanishing on the sign summand since their operators commute with $\Sn_h$ and their Koszul generators are fixed by it. By branching, every partition with at least $h$ rows would contain this sign on restriction, since one can delete corners until only the first $h$ cells of the first column remain. This proves the first bound, which is automatic at $r_x=n$.

For the second bound take first-coordinate homology in the double Koszul complex. In second-coordinate degree $-i$ one tensors it with $\bw^i W_n$. For a constituent $[\nu]$ of the first homology calculation this tensor product is
\[
 \operatorname{Ind}_{\Sn_{n-i}\times\Sn_i}^{\Sn_n}
       \bigl(\Res[\nu]\otimes(\mathbf1\boxtimes\sgn_i)\bigr).
\]
Every pair $[\alpha]\boxtimes[\beta]$ in the restriction has both partitions of length at most $r_x$. After the sign twist the product is $s_\alpha s_{\beta'}$. The Littlewood--Richardson inequality gives $\lambda_{r_x+1}\le\alpha_{r_x+1}+\beta'_1\le r_x$ for each constituent. Indeed before reading a given row of a Littlewood--Richardson tableau let $a_j$ count the letters $j$ already read. Reading from the right, one can add at most $a_{j-1}-a_j$ letters $j>1$ and at most $\beta'_1-a_1$ ones. The sum is at most $\beta'_1$ and row $r_x+1$ lies wholly outside $\alpha$. The same square bound holds on every page and on the abutment.
\end{proof}

A perfect complex vanishes near a point if its derived fibre vanishes there. Thus Lemma~\ref{line} bounds the support of $\KK_\lambda$ by the locus where $\dim B/xB\ge d$ for every nonzero linear form $x$. For a punctual ideal $I'$ this is equivalent to
\begin{equation}\label{order}
                       I'\subseteq (x,y)^d .
\end{equation}
Indeed restriction to a general line preserves the least order of a nonzero element of the ideal, and the quotient on the line has length equal to that order. The Jordan block count in Lemma~\ref{socdim} now gives
\[
                     \dim\Supp\KK_\lambda\le n-d .
\]
For example the partition $(3,3,3)$ requires every quadratic monomial to survive independently modulo the cube of the maximal ideal. A length-nine algebra with only two Jordan blocks for some linear form cannot contribute, even if it is noncurvilinear.

\subsection{The hook calculation on the curve chart}
On the open chart of $Z_n$ with basis $1,x,\ldots,x^N$ we have
\begin{equation}\label{chart}
 \begin{gathered}
 B_n=\OO[x]/x^n,\qquad y=c(x)=\sum_{i=1}^{N}c_i x^i,\\
 P_n=C_n[c_1,\ldots,c_N],\qquad C_n=\C[z_1,\ldots,z_n]/(e_1,\ldots,e_n).
 \end{gathered}
\end{equation}
Here $e_i$ are elementary symmetric polynomials and $X_i=(z_i,c(z_i))$. Before imposing punctuality the ordered chart has coordinates $z_i,c_0,c_1,\ldots,c_N$, obtained by ordering the roots of the monic polynomial for $x$ and interpolating $y$ \cite{H1}. In the Koszul equations $u_i=z_i$, $v_i=c_0+c(z_i)$, subtract multiples of $u_i$ from $v_i$ to leave $n$ copies of $c_0$. There remain a regular sequence and $N$ redundant equations of weight $t$ transforming by $\Std_n$. Thus the hook $(n-a,1^a)$ gives a free line in degree $-a$ here, and all nonhooks vanish. 

\subsection{The upper Tor bound}
Write $\DD=\RH_{H_n}(-,\OO_{H_n})$. The Koszul complex and the multiplication pairing on $P_n$ give
\begin{equation}\label{duality}
          \DD\KK_\lambda=\KK_{\lambda'}L_n^{-1}(qt)^{-n}[-2n].
\end{equation}
The determinant of the $2n$ equations has trivial slot sign. All complexes are perfect on $H_n$. If their cohomology is supported in codimension at least $c$, duality carries degrees $\le h$ into degrees $\ge c-h$ by the local Ext bound on a smooth scheme. Apply this to $\KK_{\lambda'}$, using its upper bound $-b(\lambda')$. It follows that
\[
                \KK_\lambda\in D^{\ge c+b(\lambda')-2n}.
\]
Taking $c=n+d$ gives the lower bound $-b(\lambda)$ on cohomological degrees. The opposite bound from \S\ref{bound} proves concentration. As $\Phi_n$ preserves lower bounds on degrees, \eqref{comparison} also gives concentration of Tor for $A_n$. Formula \eqref{duality} now says that the sole sheaf has Ext only in codimension $n+d$. It is Cohen--Macaulay of that codimension by local duality. Its tensor product with $P_n$ is acyclic by \eqref{comparison}. Nonvanishing follows also from the equivalence $\Psi_n$.

\begin{lemma}\label{iterate}
If $P_n\otimes E$ has no higher cohomology for a coherent sheaf $E$, then the same holds with $EL_n$ in place of $E$. The sections of $P_n\otimes EL_n$ are generated over $R$ by their invariants $\Gamma(L_n E)$, the sign multiplicity space of $\Gamma(P_n\otimes E)$.
\end{lemma}
\begin{proof}
For $E=P_n^*$ this is \eqref{comparison}. The invariant sections for the site permutations are precisely the slot polynomials, which generate $A_n$ over the site polynomial ring. Indeed averaging over the site permutations gives multisymmetric polynomials in the site pairs with slot coefficients. Every multisymmetric polynomial has the same values on the sites and slots of a graph. Resolve $E$ in nonpositive degrees by summands of sums of $P_n^*$ using $\Phi_n$. After tensoring by $P_n L_n$ all terms are acyclic. This proves vanishing, and sections of the degree-zero term surject. Generation passes to summands and quotients by naturality and averaging.
\end{proof}

\begin{proof}[Character in Theorem \ref{mc}]
Use Lemma~\ref{iterate} successively, both on $\mathcal E_\lambda$ and on $P_n$ itself, starting from \eqref{comparison}. This gives the higher cohomology vanishings for the individual sheaf and for the bundle defining $A_{n,k}$. Tensoring the latter with the finite slot Koszul complex gives the asserted Tor identification at every $k$. In the modified Macdonald Cauchy identity write $M=(1-q)(1-t)$ and use the norm $w_\mu$ of \cite[\S3]{H2}. With slot alphabet $U$, localization of $P_n L_n^{k-1}\otimes(P_n\tL_S\C)$ gives the Euler series
\begin{equation}\label{euler}
      \sum_{\mu\vdash n}\frac{T_\mu^k}{w_\mu}
           \Ht_\mu[Z]\Ht_\mu[MU]=\nabla_Z^k e_n[ZU].
\end{equation}
The tangent denominator is $w_\mu/T_\mu$. A slot cycle of length $j$ contributes $(1-q^j)(1-t^j)$ from the Koszul terms, explaining the plethystic $MU$. Take the coefficient of $s_\lambda[U]$ and remove the cohomological sign. The row characters are polynomial at $k=1$ by the ordinary nonnegative weights of the Koszul calculation on $A_n$. Lemma~\ref{iterate} preserves polynomiality for the natural $\GL_2$-action.
\end{proof}

\subsection{Powers of the alternating ideal}\label{powers}
Theorem~\ref{mc} gives the bigraded Betti spaces of every power of the ideal generated by all plane alternants. In the next statement $J_Y$ denotes this ideal in $S$, and $\langle -,s_\rho\rangle$ takes a label coefficient, leaving the row variables unchanged.

\begin{corollary}\label{betti}
For every $r\ge1$, each irreducible representation of the slot group occurs in exactly one homological degree in the minimal $S$-free resolution of $J_Y^r$. More precisely
\begin{equation}\label{bet}
\left[\Hom_{\Sn_Y}\bigl([\lambda]\otimes\sgn^r,
                 \Tor_i^S(J_Y^r,\C)\bigr)\right]
  =\begin{cases}
    (-1)^b\langle\nabla^{r+1}s_{\lambda'},s_{(n)}\rangle,&i=b,\\
    0,&i\ne b .
    \end{cases}
\end{equation}
The nonzero value also equals $(-1)^b\langle\nabla^r s_{\lambda'},s_{(1^n)}\rangle$. The projective dimension is $n-1$. For every $k\ge2$, every label occurs in $(-1)^b\nabla^k s_{\lambda'}$.
\end{corollary}

\begin{proof}
The site invariants in $A_{n,r+1}$ are
\[
           \Gamma(H_n,P_n L_n^r)=\sgn_Y^r\otimes J_Y^r
\]
by the ordinary case of \cite[Lemma 8.1]{E}. In fact $A_{n,r+1}$ is $\sgn_Y^r\otimes J_Y^r A_n$. Trivialize the determinant by ordering the slots on the distinct locus. The invariant sections give the indicated polynomials there and generate over the sites by Lemma~\ref{iterate}. Restriction to this locus is injective. Now take site invariants in Theorem~\ref{mc}, which commutes with the slot Koszul complex. The two formulas agree since $P_n^{\sgn}=L_n$ and $P_n^{\Sn_n}=\OO$.

For nonvanishing, $\Gamma(P_n L_n^r\otimes\mathcal E_\lambda)$ is nonzero by the equivalence $\Phi_n$ and acyclicity. By Lemma~\ref{iterate} it is generated by $\Gamma(L_n^r\otimes\mathcal E_\lambda)$, which is therefore nonzero. Any nonzero section here gives a nonzero section after tensoring by every label bundle of $P_n$. Indeed the ordered polynomials generate $P_n$, hence also its multiplicity bundles by projection. Choose a global section of the desired bundle nonzero in the fibre at a point where the original section has nonzero germ. Its tensor with the germ is nonzero by local splitting. This proves the full label assertion. The maximum of $b$ is $n-1$ at $\lambda=(1^n)$.
\end{proof}

\begin{corollary}\label{fibres}
For any punctual ideal $I'$ let $P(I')$ denote the fibre of the Procesi algebra. In $\Tor_i^S(P(I'),\C)$ the type $[\lambda]$ either never occurs or occurs in every degree of the interval
\[
                     b(\lambda)\le i\le 2n-b(\lambda')
\]
and nowhere else. The latter case holds precisely on $\Supp\mathcal E_\lambda$. In particular it holds for all hooks at every punctual ideal.
\end{corollary}
\begin{proof}
The multiplicity complex is the derived fibre of $\mathcal E_\lambda[b]$ since the Koszul terms on $H_n$ are locally free. A nonzero stalk at a closed point has projective dimension $n+d$ by Cohen--Macaulayness over the smooth ambient scheme. A minimal local free resolution has a nonzero term in every degree from zero to its length. For hooks use \eqref{chart} and irreducibility.
\end{proof}

\section{The individual hook sheaves}\label{identify}

On $Z_n$ write $\m=\ker(B_n\to\OO)$ for the augmentation ideal and put
\[
 \JJ_b=(0:_{B_n^*}\m^b),\qquad
 \FF_{n,a}=\JJ_{a+1}/\JJ_a,\qquad
 \CC_n=B_n^*/\m B_n^*.
\]
The algebra acts on its dual by precomposition with multiplication. We have $\JJ_0=0$, $\JJ_n=B_n^*$ since $\m^n=0$ on the reduced fibre. Each $\FF_{n,a}$ is torsion free, as $B_n^*/\JJ_a$ embeds in a sum of copies of $B_n^*$ by the monomials of degree $a$.

\begin{maintheorem}\label{md}
For every $n\ge1$ and every $0\le a<n$ there are equivariant isomorphisms
\[
      \KK_{(n-a,1^a)}=(qt)^a\FF_{n,a}[a],
      \qquad \FF_{n,N-a}\simeq\mathcal Hom_{Z_n}(\FF_{n,a},\CC_n).
\]
These are rank-one maximal Cohen--Macaulay sheaves on $Z_n$ after removing the shifts. With coefficients in $P_n L_n^{k-1}$, every interval $\JJ_v/\JJ_u$ for $0\le u\le v\le n$ has no higher cohomology and its sections have character $\sum_{a=u}^{v-1}G_a^{(k)}$.
\end{maintheorem}

Write $E_a=(qt)^{-a}\HH^{-a}(\KK_{(n-a,1^a)})$, leaving the rank $n$ implicit. Theorem~\ref{mc} gives maximal Cohen--Macaulayness. Formula \eqref{chart} gives rank one. We identify these sheaves before using sections to compare the polynomial modules.

\subsection{The two ends}
The equivalence $\Psi_n$ sends $\OO_{Z_n}$ to the trivial representation at the origin by \cite[Theorems A and 4.1]{E}. Thus $E_0=\OO_{Z_n}=\JJ_1$. Haiman's resolution of the punctual fibre \cite[Propositions 2.3 and 2.4]{H2} is the Koszul complex over $B_n$ on the inclusion of the trace kernel together with the sections $x,y$. Dualizing it over $H_n$ gives
\begin{equation}\label{can}
       \DD\OO_{Z_n}=\CC_n L_n^{-1}(qt)^{-1}[-n-1].
\end{equation}
In fact the last cokernel, after undoing the determinant, is the quotient of $B_n^*$ by the actions of the trace kernel and $x,y$. These actions kill the traces of every positive monomial in the quotient, so it lives on $Z_n$ and equals $\CC_n$ there. Cohen--Macaulayness gives the other Ext vanishings. In particular $\CC_n$ is torsion free and is a line bundle twist of the canonical module. By \eqref{duality} and change of rings,
\[
      E_N=\CC_n,\qquad E_{N-a}=\mathcal Hom_{Z_n}(E_a,\CC_n).
\]
Also $\JJ_N=\m B_n^*$, by containment, equality on \eqref{chart} and torsion freeness of $\CC_n$. This handles both ends, including the initial rank one.

\subsection{Deleting the socle}
Suppose the identification holds at $m=n-1$ and take $0<a<N$. Apply \eqref{nested} to the Koszul complexes, with the residual point set to zero in the derived sense. Branching for $\Sn_m\subset\Sn_n$ exhibits $\KK_{(n-a,1^a)}$ as a direct summand of
\[
       \rstar\mathbf Lp^*\bigl((qt)^a\FF_{m,a}[a]\boxtimes\C_0\bigr).
\]
Let $U\subseteq Z_n$ be the open set of Gorenstein algebras. Its complement has codimension at least two by Lemma~\ref{socdim} with $s=2$. On $U$ dividing by the socle line defines $f:U\to Z_m$. The ordinary inverse image of $Z_m\times0$ in the nested scheme over this open is $U$ itself. Indeed the longer algebra has zero positive traces by additivity. Its joint kernel of $x,y$ is a line subbundle on $U$ and commutes with base change by constant rank. The residual line must be this kernel, and conversely division by it leaves zero positive traces. This proves the assertion on schemes.

The direct image on this support is finite, also for sheaves on its infinitesimal thickenings. Taking degree $-a$ therefore makes $E_a|_U$ a summand of $f^*\FF_{m,a}$. The dual of the algebra quotient carries the pulled-back annihilators into the corresponding annihilators. Passing to their quotients by right exactness yields
\begin{equation}\label{ua}
                         E_a|_U\longrightarrow\FF_{n,a}|_U.
\end{equation}
On \eqref{chart} the whole pullback is a line, and the inclusion of algebra duals identifies the functionals extracting the coefficient of $x^a$. Thus \eqref{ua} is an isomorphism there.

For a local generator $\psi$ of $B_n^*$ as a $B_n$-module on $U$, pair opposite quotients by
\[
 \FF_{n,a}\otimes\FF_{n,N-a}\longrightarrow\CC_n,\qquad
               (u\psi,v\psi)\longmapsto\psi(uv)[\psi].
\]
On the chart $uv$ is in the socle and changing either entry by an element of the preceding cut gives zero change in the product. These identities extend by density since $B_n$ is locally free. Replacing $\psi$ by $w\psi$ for a unit $w$ contributes inverse factors of $w(0)$ in evaluation and in the class of $\psi$, so the pairing is well defined. Its composite with \eqref{ua} and the opposite map is the canonical duality of the $E$ sheaves up to a nonzero constant. Indeed on the affine-space chart the ratio of the two perfect pairings is a unit, hence constant. Equality extends on $U$ by torsion freeness. Pairing against $E_{N-a}$ now splits \eqref{ua}. The complement has rank zero and $\FF_{n,a}$ is torsion free, so \eqref{ua} is an isomorphism on $U$.

\subsection{A sum of hooks}\label{sum}
Here are the two symmetric function identities we shall need. Denote by $\Delta_f$ the diagonal operator with eigenvalue $f[B_\mu]$ on $\Ht_\mu$, where $B_\mu=\sum_{(i,j)\in\mu}q^it^j$. Indicate the label skew by a subscript $Z$. Then
\begin{equation}\label{sumid}
     e_{1,Z}^\perp\bigl((-qt)^{-n}\nabla s_{(n+1)}\bigr)
            =\sum_{a=0}^{N}G_a=\Delta_{e_N}e_n .
\end{equation}
For a verification put
$\mathcal D_j f=[v^j]f[Z+M/v]\sum_{i\ge0}(-v)^i e_i[Z]$,
where $M=(1-q)(1-t)$. Macdonald Pieri and $\mathcal D_0=1-M\Delta_{e_1}$ \cite{BGHT} give
\[
 \nabla^{-1}e_{1,Z}^\perp\nabla
       =[e_{1,Z}^\perp,\Delta_{e_1}]=\mathcal D_{-1}/M.
\]
Indeed the ratio of determinant weights is the difference of tautological weights at a removed cell. Apply this to $h_{n+1}$. Before applying $\nabla$ the left side of \eqref{sumid} becomes
\[
       (-qt)^{-n}\sum_{i=0}^n(-1)^i e_i h_{n-i}\,h_{i+1}[M]/M .
\]
Since $h_j[M]/M=\sum_{v=0}^{j-1}(qt)^v$ for $j>0$, Pieri gives the coefficient $(-qt)^{-a}$ at $(a+1,1^{N-a})$ and no nonhooks. For the last equality, $\nabla^{-1}\Delta_{e_N}$ has eigenvalues $B_\mu(q^{-1},t^{-1})$. By modified Macdonald inversion it is $\omega\Delta_{e_1}(q^{-1},t^{-1})\omega$, where $\omega$ transposes Schur indices. Apply the formula for $\mathcal D_0$ at the inverse parameters to $h_n$ and transpose. At our hook the coefficient is
\[
        (-1)^a\left(\sum_{v=0}^a(qt)^{-v}
                            -\sum_{v=0}^{a-1}(qt)^{-v}\right)=(-qt)^{-a}.
\]
Only hooks occur, proving \eqref{sumid}.

\begin{proof}[Completion of Theorem \ref{md}]
The $E_a$ extend uniquely across $Z_n\setminus U$ by depth at least two there. Thus the inverse of \eqref{ua} gives an injection $\FF_{n,a}\to E_a$ on all of $Z_n$. The sum of the Euler characters of their cokernels, after tensoring by $P_nL_n^{k-1}$, is zero for every $k\ge1$. Indeed the sum for $E_a$ is $\sum_aG_a^{(k)}$ by Theorem~\ref{mc}. For $\FF_{n,a}$ it is the Euler character with $B_n^*$, which equals $\nabla^{k-1}\Delta_{e_N}e_n$ by \cite[Theorem 4.1]{E}, since
$P_n B_n^*=\sgn\otimes P_n^*\otimes\bw^N B_n$.
Use \eqref{sumid}. The determinant $L_n$ is ample on the projective punctual fibre. For large $k$ each nonzero cokernel would contribute a strictly positive dimension by Serre vanishing and global generation. This proves equality everywhere. The vanishing and characters for intervals follow by extensions.
\end{proof}

\section{First returns in higher diagonal coinvariants}\label{returns}

\begin{proof}[Proof of Theorem \ref{mb}]
Use the identification $\Gamma(Z_n,P_n L_n^{k-1})=D^{(k)}$ of \cite{H1,H2,E}. In this identification alternants are determinant sections and the sign records the choice of ordering. Define
\begin{equation}\label{evaluation}
      I_a^{(k)}=\im\left\{\Gamma(Z_n,P_n L_n^{k-1}\otimes\JJ_{a+1})
             \xrightarrow{\ \phi\mapsto\phi(x^a)\ }D^{(k)}\right\}.
\end{equation}
On \eqref{chart} the kernel evaluates to zero on $\m^a$ because the functional already kills $\m^{a+1}$. These vanishings hold everywhere by density in a vector bundle. Thus the kernel is the preceding cut. Theorem~\ref{md} identifies the image with the sections of the individual quotient, adding weight $q^a$. The maps commute with $R_n$ and the label action. Multiplication by $x$ on the dual sends $\JJ_{a+2}$ into $\JJ_{a+1}$, proving nesting. Lemma~\ref{iterate} applies to each quotient and gives the generation assertion.

With $t$ the parameter of the creation operators of \cite{HMZ}, their hook identity reads
\[
      q^aG_a^{(k)}
          =\sum_{\alpha\models n,\ \alpha_1>a}
                              \nabla^k C_\alpha(1).
\]
The compositional shuffle formula \cite{CM,M} records the first return at $(k\alpha_1,\alpha_1)$. Subtract consecutive terms of \eqref{chain}, with the last term zero, to obtain exactly the paths with $\alpha_1=a+1$.
\end{proof}

\section{From polynomial spaces to sections}\label{polys}

The remaining issue is to show that the ideals in \eqref{evaluation} are the ones obtained by the polynomial operations in \S\ref{opening}. Write $I_a=I_a^{(1)}$. We give both maps on the chart \eqref{chart}. We use $C_n$ for the ordinary one-row coinvariants and $\CC_n$ for the sheaf in \S\ref{identify}.

\subsection{Ordered operators}
Let $W_c$ stand for $D_c$ or $Q_c$ and write $E_j=\sum_i y_i\partial_{x_i}^j$. The corresponding space at $a$ is spanned by
\begin{equation}\label{words}
       P(\partial_x)\prod_{j=1}^{N}E_j^{m_j}\,W_c,
       \qquad a\le c\le N ,
\end{equation}
with the convention on $F_0$ above. Indeed derivatives and polarizations form a Lie algebra, by differentiating the linear multipliers. Order the operators differentiating $y$ on the right, and next those of the form $\sum_i x_i\partial_{x_i}^j$. The former kill the seeds. Of the latter the first acts by degree, and higher ones act by multiples of $W_{c+j-1}$, taken to be zero past $N$. For $D_c$ only a move into the missing exponent survives. For $Q_c$ commute through the marked derivative and use that an alternating polynomial of degree below $\binom n2$ vanishes. Powers beyond $N$ in $E_j$ act by zero on the seeds. Finally total $x$-differentiation takes $D_c$ to $(c+1)D_{c+1}$. Marked differentiation
$\sum_i\theta_i f_i\mapsto\sum_i\theta_i\partial_{x_i}f_i$
takes $Q_c$ to $Q_{c+1}$. For $c\ge1$ the latter seed lies in the preceding space since
$\sum_i x_i\partial_{x_i}^2$ acts on $Q_c$ by $-cQ_{c+1}$. Both derivatives commute with the left factors of \eqref{words}, so each maps its space onto the next one. Row symmetry gives the same assertion for $y$.

\subsection{The marked derivative}
Pair tuples of polynomials $(f_i)$ against the inert coefficients by the ordinary differential pairing. Transposing $\exp(\sum c_j E_j)$ on a seed depending on $x$ alone substitutes $y_i=c(z_i)$ and $x_i=z_i$. The annihilator of $\Delta_n$ under differentiation is the elementary symmetric ideal. Thus the dual of $F_a$ is the image of
\[
          (f_i)\longmapsto
           \left(\sum_i z_i^c f_i(z,c(z))\right)_{a\le c\le N},
\]
where $c$ as an integer exponent is distinguished from the polynomial $c(z)$. The weight of each $z_i^c$ is removed. Equivalently these are the values at $x^a,\ldots,x^N$ of
\begin{equation}\label{mark}
        \phi:B_n\longrightarrow P_n,\qquad
                        h\longmapsto\sum_i f_i(X)h(X_i).
\end{equation}

All sections of $P_n\otimes B_n^*$ on $Z_n$ arise this way. On $H_n$ the ordered evaluations form a basis on distinct ordered points and the coefficients extend to polynomials since the pairwise diagonals have codimension two. Conversely the evaluations are regular on the isospectral scheme. Restriction of sections to $Z_n$ is onto by tensoring Haiman's resolution from \S\ref{identify} by $P_n\otimes B_n^*$ and using \cite[Theorem A]{E} termwise. The same argument applies to the reversed dual resolution ending in $\CC_n$, since all its terms start with $B_n^*$ times exterior powers of the trace kernel and constant factors. We will use that surjection at $n+1$.

Passing to the dual of $F_a/F_{a+1}$ sets all entries above $a$ to zero. This says precisely that $\phi$ belongs to $\JJ_{a+1}$ with coefficients in $P_n$, as can be checked on the dense chart. Thus after the indicated shift the dual is $I_a$.

\subsection{The added label}
Index the longer configuration by $0,\ldots,n$. In this paragraph $P_{n+1}$ and $\CC_{n+1}$ are on $Z_{n+1}$. Set
\[
   V^{\rm tot}=\Gamma(Z_{n+1},P_{n+1}\otimes\CC_{n+1}),\qquad
   V_j=\{v\in V^{\rm tot}:(x_0,y_0)^jv=0\}.
\]
Thus $V_0=0$. On the longer chart, evaluate the dual socle factor at $x^n$. By torsion freeness and the preceding surjection this identifies $V^{\rm tot}$ with
\begin{equation}\label{cof}
             \sum_{i=0}^n z_i^n R_{n+1}\subset C_{n+1}[c_1,\ldots,c_n]
\end{equation}
with the weight $q^n$ removed. The filtration there is $V_j=\Ann_{V^{\rm tot}}z_0^j$, since $y_0=c(z_0)$. The algebra $C_{n+1}$ is free over $\C[z_0]/z_0^{n+1}$ and reduces modulo $z_0$ to $C_n$. Indeed eliminate the elementary functions of the other $n$ variables by setting them equal to $(-z_0)^i$, using freeness over the symmetric polynomials in those variables. It follows that $\Ann z_0=z_0^n C_n$ inside the ordinary coinvariants and $z_0^n z_i^n=0$ for all $i$. In particular $V_n=V^{\rm tot}$.

On $n+1$ labels $D_n$ has coefficients equal up to a common scalar to $\partial_{x_i}^n\Delta_{n+1}$. By \eqref{words} its generated space has graded dual \eqref{cof}. On restriction to the permutations fixing zero this space identifies with $M_0$ on $n$ labels by setting $X_0=\theta_0=0$. Indeed the coefficients are translation invariant and sum to zero, so the inverse translates the other columns and inert variables by $-X_0,-\theta_0$. Translation invariance follows also from \eqref{words}, since commutation of total differentiation past a polarization gives an invariant differential of positive order, killing each Vandermonde on the complementary labels. The seed restricts to $D_0$ up to sign, ordinary polarizations restrict to the shorter ones, and differentiation at zero becomes negative total differentiation. These facts give both inclusions.

Hence $(M_a/M_{a+1})^\vee=V_{a+1}/V_a$ by the image assertion following \eqref{words}. The two maps to be compared are
\begin{align}
      (F_a/F_{a+1})^\vee &\longrightarrow R_n, & \phi &\longmapsto\phi(x^a),\notag\\
      (M_a/M_{a+1})^\vee &\longrightarrow C_n[c_1,\ldots,c_n],&
       [v]&\longmapsto f,\qquad z_0^a v=z_0^n f .
       \label{ideals}
\end{align}
The last equality uses the chart trivialization \eqref{cof}. Multiplication by $z_0^n$ on the reduction modulo $z_0$ is independent of a lift and injective. The second map is injective because its kernel before quotienting is $V_a$. We must show that this value $f$ comes from the indicated cut on the shorter Hilbert scheme.

\section{Descent of the inert filtration}\label{descent}

\subsection{A line in the longer algebra}
Take $U\subset Z_n$ as in \S\ref{identify}. Above a shorter ideal $I'\in U$ the extensions by one point at zero are the lines that are quotients of $I'/(x,y)I'$. This space has dimension two since a finite-colength Gorenstein ideal in a smooth surface is a complete intersection. Equivalently the last Betti number of its quotient is the socle dimension and the number of generators is one larger. These spaces form a bundle by constant fibre dimension on the reduced base. Let $p:Y\to U$ be this projective line bundle and $r:Y\to Z_{n+1}$ the map remembering the longer algebra. We have
\[
        0\longrightarrow\ell\longrightarrow r^*B_{n+1}
                    \longrightarrow p^*B_n\longrightarrow0,\qquad
                     \ell=\OO_p(1).
\]
Positive traces on the longer algebra vanish by additivity. The total space is integral. Its general point is on the longer chart in \eqref{chart}, since a general extension of $(x^n,y-c(x))$ has equations $x^{n+1}=0$ and $y=c(x)+c_n x^n$. The map $r$ is dominant. The residual line is killed by $x,y$, giving $r^*\CC_{n+1}\to\ell^*$ by evaluation.

There is a subbundle
\begin{equation}\label{jmap}
            j:p^*P_n\longrightarrow r^*P_{n+1}\otimes\ell^*,
           \qquad j(f)(l)=\ev_0(l)\widetilde f ,
\end{equation}
where $\widetilde f$ is a polynomial lift in the other labels. Here is a verification including the bundle assertion. On the full nested scheme the substitution placing the residual point in position zero gives a surjection $r^*P_{n+1}\to p^*P_n$. Indeed the ordered coordinate functions generate the algebra and the relations hold on the dense set of distinct points, hence everywhere on the smooth irreducible nested scheme \cite{ES,H1}. Dualize using the perfect multiplication pairings into the sign lines \cite[Theorem 1 and (44)--(45)]{H1}. Since $r^*L_{n+1}=\ell\otimes p^*L_n$, the result is a subbundle as in \eqref{jmap}. On distinct configurations multiplication by $\ev_0(l)$ selects exactly the orderings with the residual point at zero index. Expansion of the alternating determinant in that slot identifies the dual map with the formula up to a fixed nonzero scalar, which we absorb. This equality of bundle maps extends by density. Restrict to $Y$. In the frame $x^n$ of $\ell$ on the longer chart, the image is $z_0^n C_n$ with the chart coefficients adjoined.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.89cm,y=.9cm,>=Latex,font=\small]
\node[anchor=east] at (3,3.85) {$B_{6}$};
\node[anchor=east] at (3,.48) {$B_{5}$};
\foreach \i in {0,...,5}{
\pgfmathsetmacro{\xx}{3.35+1.43*\i}
\draw[sea!70,fill=bluegrey!54] (\xx,3.35) rectangle ++(1.43,1);
\node at (\xx+.715,3.85) {$x^{\i}$};
\ifnum\i<5
\draw[sea!70,fill=bluegrey!54] (\xx,0) rectangle ++(1.43,1);
\node at (\xx+.715,.5) {$x^{\i}$};
\fi}
\draw[rust,fill=rust!12,thick] (10.5,3.35) rectangle ++(1.43,1);
\node[rust] at (11.215,3.85) {$x^5$};
\draw[sea,fill=sea!14,thick] (6.21,0) rectangle ++(1.43,1);
\node[sea] at (6.925,.5) {$x^2$};
\node[rust,anchor=west] at (12.16,3.85) {socle line};
\node[anchor=east] at (3,2.15) {$h\mapsto h(z_0)v$};
\foreach \i in {0,...,5}{
\pgfmathsetmacro{\xx}{3.35+1.43*\i}
\ifnum\i>2 \draw[fill=black!3,draw=black!28] (\xx,1.73) rectangle ++(1.43,.85);
\node[black!60] at (\xx+.715,2.15) {$0$};
\else \draw[fill=sea!5,draw=sea!55] (\xx,1.73) rectangle ++(1.43,.85);\fi}
\node at (4.065,2.15) {$v$};
\node at (5.495,2.15) {$z_0v$};
\node[sea] at (6.925,2.15) {$z_0^2v$};
\draw[->,sea,thick] (6.925,1.71)--(6.925,1.03);
\draw[->,rust,thick] (7.47,2.15)--(8.05,2.15);
\node[rust,anchor=west,fill=white,inner sep=1pt] at (12.15,2.15) {$z_0^3v=0$};
\node[anchor=west,sea] at (10.92,.5) {$z_0^2v=z_0^5 f$};
\draw[decorate,decoration={brace,amplitude=4pt,mirror},sea] (3.35,-.12)--(6.21,-.12);
\node[sea] at (4.78,-.64) {choice of lift};
\draw[decorate,decoration={brace,amplitude=4pt,mirror},rust] (7.64,-.12)--(10.5,-.12);
\node[rust] at (9.07,-.64) {vanish};
\end{tikzpicture}
\caption{The second arm on five labels. On the curve chart $z_0$ is the first coordinate of the added point. Multiplication by $1,z_0,z_0^2,\ldots$ gives a functional with values in the longer Procesi bundle. Only the value at $x^2$ must be read in the shorter bundle. A local retraction changes the first two values, which disappear in the quotient. This is the descent in \S\ref{descent}.}\label{fig}
\end{figure}
\subsection{Only the last value has to descend}
\begin{lemma}\label{inclusion}
For $0\le a<n$ there is a natural injection
\[
        V_{a+1}/V_a\ \lhook\joinrel\longrightarrow\
                  \Gamma(Z_n,P_n\otimes\FF_{n,a}).
\]
Evaluating the resulting quotient at $x^a$ gives the second map of \eqref{ideals}.
\end{lemma}
\begin{proof}
Take $v\in V_{a+1}$. Pull it to $Y$ and evaluate its socle-dual factor on $\ell$, obtaining $w\in\Gamma(Y,r^*P_{n+1}\otimes\ell^*)$. Consider the functional
\begin{equation}\label{functional}
      h\longmapsto \ev_0(h)w,\qquad h\in r^*B_{n+1}.
\end{equation}
It kills $\ell$. On the longer chart this is $z_0^n v=0$, and the target is locally free on the integral space $Y$. Thus it factors through $p^*B_n$. We need two properties of this functional.
\begin{enumerate}
\item It vanishes on $p^*\m^{a+1}$.
\item It maps $p^*\m^a$ into $j(p^*P_n)$.
\end{enumerate}
Indeed the first follows from $v\in V_{a+1}$. For the second, on the chart every degree-$a$ product gives a multiple of $z_0^a v$, which is killed by $z_0$. Hence its value lies in $z_0^n C_n$ with chart coefficients. The cokernel of $j$ is a vector bundle, so the inclusion extends everywhere on $Y$.

Locally choose a retraction of $j$ and apply it to \eqref{functional}. By the first property this gives a section of $p^*(P_n\otimes\JJ_{a+1})$ since $p$ is flat. By the second property two retractions agree on $p^*\m^a$, hence their difference belongs to $p^*(P_n\otimes\JJ_a)$. This is the step illustrated in Figure~\ref{fig}. The classes glue to a section of $p^*(P_n\otimes\FF_{n,a})$. Projective bundle descent gives a section on $U$. By Theorem~\ref{md} the target sheaf has depth at least two on the complement, so the section extends uniquely to $Z_n$.

On the chart its value at $x^a$ is the unique $f$ in \eqref{ideals}. This proves the kernel assertion. The construction commutes with row changes and the permutations fixing zero because it is independent of every retraction. Multiplication by a polynomial in the remaining labels agrees on $p^*\m^a$ with its action in the shorter Procesi bundle by \eqref{jmap}. This gives compatibility with the polynomial action.
\end{proof}

\begin{proof}[Proof of Theorem \ref{ma}]
By Theorem~\ref{md} at length $n+1$, restriction on labels gives
\[
         [V^{\rm tot}]
       = e_{1,Z}^\perp\bigl((-qt)^{-n}\nabla s_{(n+1)}\bigr)
       = \sum_{a=0}^N G_a
       = \sum_{a=0}^N [\Gamma(Z_n,P_n\otimes\FF_{n,a})].
\]
The middle equality is \eqref{sumid}. Since $V_0=0$ and $V_n=V^{\rm tot}$, the injections of Lemma~\ref{inclusion} exhaust the entire character. Each is therefore an isomorphism. Together with \eqref{mark} and \eqref{evaluation} this proves all the assertions.
\end{proof}

\subsection{Jordan blocks}
\begin{corollary}\label{blocks}
On $M_0$ take total differentiation in $x$ and on $F_0$ take marked differentiation in $x$. For either operator the space of ends of Jordan chains of length exactly $r$, with the degree of the end killed by differentiation, has character
\[
                     G_{r-1}-qG_r\qquad(1\le r\le n)
\]
where $G_n=0$. The corresponding two operators are conjugate by a bigraded label-equivariant isomorphism. The same holds for any chosen nonzero direction in the plane, in adapted coordinates.
\end{corollary}
\begin{proof}
For either sequence $W_a=M_a,F_a$, differentiation $X$ maps $W_a$ onto $W_{a+1}$ by \eqref{words}. Thus $K_a=\ker(X|W_a)$ has character $[W_a]-q[W_{a+1}]$. The quotient $K_{r-1}/K_r$ counts precisely the indicated ends. Subtraction gives the formula by Theorem~\ref{ma}. Choose homogeneous Jordan chains on each label multiplicity space. The degree of an end and the chain length determine all degrees, proving conjugacy.
\end{proof}

\section{All powers from a finite projection}\label{proj}

There is a further constraint on the multiplicities, visible when the two row weights are set to one. For $\lambda,\mu\vdash n$, let
\[
        m=n-d(\lambda),\qquad b=b(\lambda),\qquad
        p_{\lambda\mu}(k)=
            [s_\mu]\,(-1)^b(\nabla^k s_{\lambda'})\big|_{q=t=1}.
\]
Thus the input Schur index is $\lambda'$. Write $\delta_{\mu,\lambda'}$ for the Kronecker symbol. We assume $n>1$ below, since at $n=1$ the answer is one.

\begin{maintheorem}\label{me}
For every $\lambda,\mu$ there are unique integers $c_{\lambda\mu,j}\ge0$ such that for every $k\ge1$
\begin{equation}\label{powerformula}
 p_{\lambda\mu}(k)=
   \delta_{\mu,\lambda'}\binom{k-1}{b}\binom{k+m-b}{m-b}
      +\sum_{j=1}^{m} c_{\lambda\mu,j}\binom{k+m-j}{m}.
\end{equation}
They satisfy $c_{\lambda\mu,j}=c_{\lambda'\mu',m+1-j}$. The polynomial has degree $m$ for every output $\mu$, and its leading coefficient divided by $\dim[\mu]$ is independent of $\mu$.

More precisely, take a finite linear projection $\pi$ of the scheme-theoretic support of $\mathcal E_\lambda$ to $\PP^m$ defined by $m+1$ sections of $L_n$. Write $P_\mu=\Hom_{\Sn_n}([\mu],P_n)$ in this section. After forgetting the row action,
\begin{equation}\label{split}
  \pi_*(P_\mu L_n^{-1}\otimes\mathcal E_\lambda)
       \simeq (\Omega^b_{\PP^m})^{\oplus\delta_{\mu,\lambda'}}
          \ \oplus\ \bigoplus_{j=1}^{m}\OO_{\PP^m}(-j)^{\oplus c_{\lambda\mu,j}} .
\end{equation}
\end{maintheorem}

The exceptional summand in \eqref{split} remembers the input. It comes from the untwisted ordered origin under the McKay equivalence. In particular all coefficients $c_{\lambda\mu,j}$ can be recovered by taking the first $m$ values of \eqref{powerformula} in increasing order.

\begin{proof}
Such projections exist since $L_n$ is ample and generated by determinants of monomials. General $m+1$ sections have no common zero on the support, and ampleness makes the resulting proper map finite. Write $D=P_\mu L_n^{-1}\otimes\mathcal E_\lambda$ and $F=\pi_*D$. The sheaf $F$ is a vector bundle by Cohen--Macaulayness and finiteness over the smooth base. Indeed parameters at a closed point downstairs give a system of parameters on each stalk above, hence a regular sequence. The rank is positive, since $P_\mu$ has rank $\dim[\mu]$ and the support has pure dimension $m$.

For $k>0$ only $H^0(F(k))$ can occur, by Theorem~\ref{mc}. At $k=0$ we have
\begin{equation}\label{zero}
        H^i(F)=
        \begin{cases}
         \C,&i=b,\quad\mu=\lambda',\\
         0,&\text{otherwise}.
        \end{cases}
\end{equation}
Indeed $\Psi_n(\KK_\lambda)=\C\otimes[\lambda]$ and $P_n L_n^{-1}=\sgn\otimes P_n^*$. To compute negative twists, \eqref{duality} gives
\[
         \DD\mathcal E_\lambda=
           \mathcal E_{\lambda'}L_n^{-1}(qt)^{-n}[-n-d].
\]
Use duality for proper support on the smooth $H_n$ with trivial canonical bundle after forgetting weights. Since $P_\mu^*=P_{\mu'}L_n^{-1}$, we obtain
\begin{equation}\label{negative}
 H^i(F(k))^*\simeq
          H^{m-i}(Z_n,P_{\mu'}L_n^{-k-1}\otimes\mathcal E_{\lambda'}).
\end{equation}
Thus only top cohomology can occur for $k<0$.

For $\mu\ne\lambda'$ Horrocks' criterion \cite{Ho} gives a sum of lines, and \eqref{zero} puts them in the displayed range. The same applies when $\mu=\lambda'$ and $b=0$ or $m$, except that \eqref{zero} forces a single $\OO$ or $\OO(-m-1)$ respectively. On $\PP^1$ we use the splitting theorem for vector bundles on the projective line.

Suppose $\mu=\lambda'$ and $0<b<m$. The exterior Euler sequences give a map $\Omega^b\to F$ inducing an isomorphism on $H^b$. Truncate the Koszul resolution of $\OO$ on $\PP^m$ at $\Omega^b$, with terms $\bw^i H^0(\OO(1))\otimes\OO(-i)$ for $1\le i\le b$. Applying $\Hom(-,F)$ makes the connecting map
\[
               \Hom(\Omega^b,F)\longrightarrow H^b(F)
\]
onto since $H^{>0}(F(i))=0$ for $i>0$. It sends a map to the image of the generator of $H^b(\Omega^b)$. Apply the same argument to $F^*\otimes\omega_{\PP^m}$ with $m-b$ in place of $b$, using Serre duality and the negative twist vanishing. Dualizing gives a map $F\to\Omega^b$ which is an isomorphism on $H^b$. The composite on $\Omega^b$ is an invertible scalar. Indeed the same connecting map for target $\Omega^b$ is an isomorphism because $\Omega^b(i)$ is acyclic in all degrees for $1\le i\le b$, by the exterior Euler sequences and the degree-$i$ polynomial Koszul complex. This splits off $\Omega^b$. The complement has no intermediate cohomology at any twist and is acyclic at zero. Horrocks' criterion finishes \eqref{split}.

For $k>0$ the exterior Euler sequences give
$h^0(\Omega^b(k))=\binom{k-1}{b}\binom{k+m-b}{m-b}$, by taking the alternating sum of the line bundle dimensions. This gives \eqref{powerformula}. The evaluation matrix of the line terms at $k=1,\ldots,m$ is lower triangular with unit diagonal. Formula \eqref{negative} identifies the Euler polynomial at $-k$ with $(-1)^m$ times that for $\lambda',\mu'$ at $k$. Serre duality exchanges the two differential-form terms and sends the line index $j$ to $m+1-j$, proving the symmetry. Finally the leading coefficient is $\operatorname{rk}(F)/m!$. The rank is $\dim[\mu]$ times the generic length of the finite pushforward for $\mathcal E_\lambda$ alone, proving the last assertion.
\end{proof}

\subsection{The top difference and a determinant}
Write $a_i=\lambda_i-i$ and $l_i=\lambda'_i-i$ for the Frobenius coordinates, $1\le i\le d$, and put $h_{ij}=a_i+l_j+1$. Let $\partial_k$ denote forward difference in $k$.
\begin{corollary}\label{degree}
For every $\mu$,
\[
   \partial_k^m p_{\lambda\mu}(k)=\dim[\mu]\, m!\,
          \det\left[\frac{h_{ij}^{\,h_{ij}-1}}{h_{ij}!}\right]_{i,j=1}^{d}.
\]
In particular $m!$ times the determinant is a positive integer. It is the degree of $\mathcal E_\lambda$ with respect to $L_n$, with generic lengths included.
\end{corollary}
\begin{proof}
At $q=t=1$ nabla is multiplicative by \cite[\S3]{BGHT}. The ordinary parking function character \cite{H2} gives $\nabla e_h=e_h[(h+1)Z]/(h+1)$ there. Write $E(z)=\sum_{h\ge0}e_h z^h$. Lagrange inversion gives
$\nabla E(z)=E(z\nabla E(z))$, since $z\nabla E(z)$ is the solution of $w=zE(w)$. Iterating gives
$\nabla^k E(z)=E(z(\nabla^k E(z))^k)$.
Indeed apply $\nabla$ to the formula at $k$ and use the formula at one on the coefficients of $E$. Another application of inversion yields
\[
     (\nabla^k e_h)|_{q=t=1}=\frac{e_h[(kh+1)Z]}{kh+1}.
\]
Its leading term in $k$ is $k^{h-1}h^{h-1}p_1^h/h!$. A hook of size $h$ and arm $l$ is $(-1)^l e_h$ plus products of at least two elementary functions of positive degree, by Pieri. The products have smaller degree after applying $\nabla^k$. Apply Giambelli to $\lambda'$ in Frobenius coordinates, with arms $l_i$ and legs $a_j$. Every determinant term has total degree at most $m=n-d$. Its leading sign from the hooks is $(-1)^{\sum_i l_i}=(-1)^b$. Extracting the coefficient of $k^m$ gives the determinant times $p_1^n$ after removing this sign. The label coefficient of $p_1^n$ is $\dim[\mu]$. Apply Theorem~\ref{me} and take $\mu=(n)$ for the degree assertion.
\end{proof}

For example, at $\lambda=(2,2)$ we have $m=2$ and $b=1$. The table gives the ungraded multiplicities at every power. The middle entry comes entirely from the cotangent bundle.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Output $\mu$ & $c_{\lambda\mu,1}$ & $c_{\lambda\mu,2}$ & $p_{\lambda\mu}(k)$\\\midrule
$(4)$ & 0 & 1 & $\binom k2$\\
$(3,1)$ & 1 & 2 & $\binom{k+1}2+2\binom k2$\\
$(2,2)$ & 0 & 0 & $k^2-1$\\
$(2,1,1)$ & 2 & 1 & $2\binom{k+1}2+\binom k2$\\
$(1^4)$ & 1 & 0 & $\binom{k+1}2$\\
\bottomrule
\end{tabular}
\end{center}
Indeed $s_{(2,2)}=e_2^2-e_1 e_3$, so substitution of the elementary formula above at $k=1,2$ gives the two columns by triangular inversion.

\section{The Tor conjecture for the affine Springer fibre}\label{gkm}
Carlsson and Mellit \cite[Conjecture A]{GKM} proposed a categorification of signed nabla positivity using equivariant Borel--Moore homology. Theorem~\ref{mc} gives their predicted degree. For this application it matters that the identification with sections respects multiplication by the slot coordinates.

Let $Z_k^{\rm aff}$ be the positive part of the unramified $\GL_n$ affine Springer fibre for a diagonal element with distinct constant coefficients times $z^k$, as in \cite[\S1]{GKM}. Let $U_k^{\rm aff}$ be their open set obtained by removing the $n$ positive coordinate translates. Put $M_k=H_*^T(Z_k^{\rm aff})$, $N_k=H_*^T(U_k^{\rm aff})$ for the diagonal torus $T$. Use $u_i$ for the equivariant parameters and $v_i$ for the positive translations. The left action is on the slots and the right action is on the sites. We use the gradings of \cite[Theorem A]{GKM}, in which $u_i$ has weight $q$ and $v_i$ has weight $t$. Write $c=\binom n2$.

\begin{maintheorem}[Carlsson--Mellit, Conjecture A]\label{mf}
For every $n,k\ge1$ there is a bigraded isomorphism with the two permutation actions and the left $S=\C[u,v]$ action
\[
         M_k\simeq q^{-kc}\,\sgn_X\otimes A_{n,k}.
\]
In both $\Tor_i^S(M_k,\C)$ and $\Tor_i^{\C[u]}(N_k,\C)$ the left type $[\lambda]$ occurs precisely at $i=b(\lambda)$. Its right multiplicity character there is
\[
                  q^{-kc}(-1)^b\,\omega_Z\nabla^k s_{\lambda'}[Z].
\]
In the weight filtration of $H_*^{\rm BM}(U_k^{\rm aff})$ this determines the character of each step of the associated graded. A left type $[\lambda]$ occurs only $b(\lambda)$ steps from purity.
\end{maintheorem}

\begin{proof}
Write $\delta=\prod_{i<j}(u_i-u_j)$ and work in the crossed product $\C(u)[v]\rtimes\Sn_n$, where permutations act on both sets of variables. By \cite[Proposition 6.1 and \S6.2]{GKM},
\[
 M_k=\mathcal A\cap\delta^{-k}(S\rtimes\Sn_n),\qquad
 \mathcal A=\langle S,\ A_i=(1-s_i)/(u_i-u_{i+1})\rangle .
\]
Here $s_i$ interchanges $i,i+1$ and the denominator is placed on the left. For a scalar $f\in\mathcal A$ the scalar
\[
            \frac{f-s_i(f)}{u_i-u_{i+1}}
                  = A_i f-s_i(f) A_i
\]
also belongs to $\mathcal A$, since $s_i$ belongs to it. The longest divided difference is
$\delta^{-1}\sum_w\sgn(w)w$. This follows from the nil-Hecke relations and expansion along a reduced word, since right multiplication by each simple reflection negates the result and the longest coefficient is $(-1)^c/\delta$. Consequently $a/\delta$ belongs to $\mathcal A$ as a scalar for every alternant $a$ in the pairs $(u_i,v_i)$, by applying this divided difference to $a/n!$.

Trivialize the determinant on the slots as in Corollary~\ref{betti}. To a function $g\in J_Y^{k-1}A_n$ associate
\begin{equation}\label{affmap}
               \delta^{-k}\sum_{w\in\Sn_n}\sgn(w)
                              g(wY,Y)\,w ,
           \qquad (wY)_i=Y_{w(i)} .
\end{equation}
For $g=1$ at $k=1$ this is the longest divided difference. Slot and site polynomials act by left and right multiplication respectively. Every additional alternating factor in the slots, together with its denominator, acts by a scalar $a/\delta$ as above. Hence \eqref{affmap} lands in $M_k$. It is injective since the separate coefficients recover every graph restriction. Left multiplication by a permutation contributes its sign to the power $k+1$, already accounted for by the slot twist $\sgn_Y^{k-1}$ of Corollary~\ref{betti}. Right multiplication contributes one sign. The denominator shifts weights by $q^{-kc}$.

For surjectivity, before imposing the slot equations the same localization as in \eqref{euler} gives
\[
        \Frob A_{n,k}=\nabla_Z^k e_n[ZU/M],\qquad M=(1-q)(1-t).
\]
Here $U$ is the slot alphabet and $\nabla$ acts on the $Z$ factor of the Cauchy expansion. After the indicated shift and right sign this is the character of $M_k$ by \cite[Theorem A(b)]{GKM}. All bidegrees are finite, which proves surjectivity. By \cite[Corollary 6.3 and Remark 6.11]{GKM}, $M_k$ is free over $\C[v]$ and $N_k=M_k/(v)M_k$. Computing the $v$ Koszul homology first gives the asserted equality of the two Tor calculations. Now use Theorem~\ref{mc}, and \cite[Corollary 6.15]{GKM} for the weight filtration.
\end{proof}

The same comparison shows that $A_{n,k}$ is free over either one-coordinate polynomial subring, using the symmetry in $u,v$. For $k=1$ this also gives the freeness assertion in \cite[Conjecture 5.8]{Nab}. The separate refinement for the individual open Hessenberg varieties in \cite[Conjecture A$'$]{GKM} requires control of the pieces of a paving.

\section{Components and generic lengths}\label{cycles}

Cut the diagram of $\lambda$ at its $d$ by $d$ square. Read the part to its right by rows and the part below it by columns.
\[
        \alpha_i=\lambda_i-d,\qquad \beta_i=\lambda'_i-d
                         \quad (1\le i\le d).
\]
Let $\gamma$ range over partitions of $n-d^2$ of length at most $d$, padded by zeros, and put
\[
        \Lambda(\gamma)_i=d+\gamma_i,\qquad
        \rho(\gamma)_i=2(d-i)+1+\gamma_i\qquad(1\le i\le d).
\]
The $\rho(\gamma)$ are exactly the partitions of $n$ into $d$ positive parts with adjacent gaps at least two. For such a $\rho$ write $I_\rho$ for the monomial ideal with standard monomials $x^j y^{i-1}$ for $0\le j<\rho_i$. Denote the closure of its punctual Hilbert--Samuel stratum by $C_\rho$. We write $[E]_{\rm cyc}$ for the cycle of a pure sheaf, with the length at each generic point as coefficient.

\begin{maintheorem}\label{mg}
The following equality holds on individual components, including the generic lengths.
\begin{equation}\label{lr}
 [\mathcal E_\lambda]_{\rm cyc}
     =\sum_{\gamma}c_{\alpha\beta}^{\gamma}
                  [\mathcal E_{\Lambda(\gamma)}]_{\rm cyc},
\end{equation}
where $c_{\alpha\beta}^{\gamma}$ are the Littlewood--Richardson coefficients. The cycles $[\mathcal E_{\Lambda(\gamma)}]_{\rm cyc}$, as $\gamma$ varies, form an integral basis of the group on the $C_\rho$. More precisely
\begin{equation}\label{monic}
 [\mathcal E_{\Lambda(\gamma)}]_{\rm cyc}
       =[C_{\rho(\gamma)}]+
          \sum_{\sigma\lhd\rho(\gamma)}m_{\sigma\gamma}[C_\sigma],
                 \qquad m_{\sigma\gamma}\in\mathbb Z_{\ge0},
\end{equation}
where $\lhd$ means strict dominance below the indicated partition, among partitions with $d$ parts and adjacent gaps at least two. In particular every $C_{\rho(\gamma)}$ with $c_{\alpha\beta}^\gamma>0$ occurs with length at least $c_{\alpha\beta}^\gamma$. The unique largest component in this order is indexed by $\rho(\alpha+\beta)$ and has length one. Formula \eqref{system} below computes every generic length.
\end{maintheorem}

For example $[\mathcal E_{(3,2,1)}]_{\rm cyc}=[\mathcal E_{(4,2)}]_{\rm cyc}+[\mathcal E_{(3,3)}]_{\rm cyc}$. Thus both $C_{(5,1)}$ and $C_{(4,2)}$ occur. At $(5,4,3,2,1)$ the two remaining partitions are both $(2,1)$. Since $c_{(2,1),(2,1)}^{(3,2,1)}=2$, the length along $C_{(8,5,2)}$ is at least two.

\subsection{A triangular matrix of local multidegrees}
For a punctual algebra $B$ let $t_j=\dim \m^j/\m^{j+1}$. If the order of its ideal is $r$, then $t_j=j+1$ for $j<r$, and the nonnegative drops $e_j=t_{j-1}-t_j$ for $j\ge r$ sum to $r$. The case $n=1$ is immediate, so suppose $n\ge2$. By Brian\c con and Iarrobino \cite[Theorem 2.4 and \S2.2]{BCJ}, each stratum is smooth irreducible of dimension
\[
                     n-r-\sum_{j\ge r}\binom{e_j}{2}.
\]
Thus dimension $n-d$ in \eqref{order} requires $r=d$ and all drops at most one. The drop positions in decreasing order are $\rho_i+i-1$, as is seen by counting the monomials of each degree outside $I_\rho$. This proves that the $C_\rho$ are all the possible components of Theorem~\ref{mc}.

If $I_\rho\in C_\sigma$, then $\sigma$ dominates $\rho$. Indeed the dimensions of $B/\m^u$ can only increase under specialization. At $I_\rho$ they are
\[
     \sum_{i=1}^d\big((u-i+1)_+-(u-\rho_i-i+1)_+\big).
\]
Consequently the list of drop positions for $\sigma$ majorizes the one for $\rho$, by the positive-part criterion for majorization. The lists have equal sums and are decreasing. Subtracting $i-1$ in position $i$ gives the claim.

For an equivariant coherent sheaf $D$ on $H_n$ supported in codimension at least $n+d$, let $L_\rho(D)$ be the coefficient of $Q^n T^d$ in the Euler character of its derived fibre at $I_\rho$, on putting $q=e^{-Q},t=e^{-T}$. Only the cycle of dimension $n-d$ contributes. To see this, use the multidegree formula for the first possible homogeneous term of a $K$-polynomial \cite[\S1.7]{KM}. On a smooth ambient chart this term is the sum of the multidegrees of the top components with generic lengths. One may embed the chart in a representation as described below and divide by the conormal Euler factor. This description also applies when the grading has weights of both signs.

Define
\[
              D_{\rho\sigma}=
              \frac{L_\rho(\OO_{C_\sigma})}{\prod_i\rho_i!}.
\]
The preceding specialization argument gives triangularity. We claim $D_{\rho\rho}=1$. The point $I_\rho$ is smooth on $C_\rho$. For the ambient cotangent space the weights at a box of arm $a$ and leg $l$ are $q^{-a}t^{l+1}, q^{a+1}t^{-l}$ \cite{H2}. Each row end has leg zero. Hence the product of their additive weights has lowest term in $T$
\[
            T^d Q^{2n-d} (-1)^{n-d}
                            \prod_i(\rho_i-1)!\rho_i! .
\]
On the stratum the cotangent weights at $T=0$ are $-sQ$, once for each $1\le s<\rho_i$ and each $i$. Put $\rho_{d+1}=0$. In the Hilbert--Burch chart of \cite[Example 2.9 and Proposition 2.11]{BCJ} the matrix has diagonal $-y$ and subdiagonal $x^{\rho_j-\rho_{j+1}}$ in column $j$. Its parameters in entry $i\le j$ multiply $x^h$ with $0\le h<\rho_j-\rho_{j+1}$, excluding $h=0$ at $i=j$. There are no further exclusions since the drops are distinct. Comparing the weight of the column relation with that of the added monomial times the row generator gives $-(\rho_i-\rho_j+h)Q$ at $T=0$. For fixed $i$ these are the claimed consecutive weights. Dividing the ambient product by the stratum product proves the diagonal formula.

\subsection{Evaluation of the right hand side}
Let $u_\sigma(\lambda)$ be the length of $\mathcal E_\lambda$ at the generic point of $C_\sigma$, taken to be zero off its support. The triangular system is
\begin{equation}\label{system}
             \sum_\sigma D_{\rho\sigma}u_\sigma(\lambda)
                           =(-1)^b\chi^\lambda(\rho)
                   \qquad\text{for every such }\rho .
\end{equation}
Here $\chi^\lambda$ is the ordinary irreducible symmetric-group character. By Theorem~\ref{mc} the derived fibre character in the definition of $L_\rho$ is
\[
           (-1)^b [s_\lambda(U)]\,\Ht_\rho[(1-q)(1-t)U].
\]
A permutation with $j$ cycles contributes order at least $j$ in $T$, and $\chi^\lambda$ vanishes for $j<d$ by Giambelli, since each of its $d$ hooks contributes at least one power sum. We may therefore use the specialization $t=1$ in the coefficients of $\Ht_\rho$ when extracting $T^d$.

For completeness this specialization is
\[
       \Ht_\rho[U;q,1]=\prod_i (q;q)_{\rho_i}
                                       h_{\rho_i}[U/(1-q)],
             \qquad(q;q)_h=\prod_{j=1}^h(1-q^j).
\]
Indeed deform the standard monomial algebra by replacing $y^{i-1}$ in its boundary generators by $\prod_{j<i}(y-z_j)$, including the generator at $i=d+1$. For each $x$ degree the coefficient ring in $y$ has a monic relation of the same degree as before, so the family is flat and preserves the $x$ grading. Distinct $z_j$ give disjoint curvilinear schemes of lengths $\rho_j$. The Procesi bundle there is induced from the tensor product on the separate schemes by ordering their points \cite{H1}. Each factor is the ordinary coinvariant algebra by \eqref{chart}, giving the formula by the regular sequence of elementary symmetric functions. The $x$-graded character is constant in this family.

Now $h_r[(1-t)U]=T p_r[U]+O(T^2)$. The product gives $p_\rho[U]$ times $\prod_i(q;q)_{\rho_i}$ at $T^d$, and the lowest term of the latter is $Q^n\prod_i\rho_i!$. This proves \eqref{system}.

The matrix can be computed independently of all Procesi sheaves. On the basis chart at $I_\rho$ use as ambient coordinates the coefficients of the monomials just outside the basis obtained by one multiplication by $x$ or $y$, expressed in the basis. A common monomial has only one column. Commutation of the two multiplication matrices cuts out the Hilbert chart, since the basis is closed under divisors and generated by $1$. The coefficient expressing $w$ at basis monomial $v$ has weight $\mathrm{wt}(w)/\mathrm{wt}(v)$, which is nontrivial. Impose punctuality and the ranks of the spans of monomials of degrees $j$ through $n-1$ for $1\le j<n$, using the dimensions of $\m^j$ at $I_\sigma$. Taking the reduced closure by minors, saturation at the open rank conditions and radical gives $C_\sigma$ in this chart. An empty intersection gives zero. A monomial initial ideal gives its ambient multidegree by summing products of the additive weights of the defining coordinates of the top coordinate spaces with their lengths \cite[Theorem 1.7.1]{KM}. Multiply by the product of the Hilbert cotangent weights and divide by the product of the ambient weights. Indeed a smooth embedding inserts the conormal exterior Euler factor in every derived fibre, by the Koszul resolution. The resulting homogeneous polynomial gives $L_\rho$ by coefficient extraction. This is a finite calculation in polynomial rings for each $n,d$.

\subsection{Straightening the characters}
Regard $v_h=p_h/h$ as independent variables. The part of $(-1)^b s_\lambda$ of least possible power-sum length $d$ is
\[
                   \det[v_{a_i+l_j+1}]_{i,j=1}^d
\]
by Giambelli and the character of a hook at a full cycle. Its coefficients in $p_\rho/z_\rho$, with $z_\rho$ the centralizer size, are precisely the right sides of \eqref{system} for the indicated $\rho$. The largest index in dominance is $(a_i+l_i+1)_i=\rho(\alpha+\beta)$, with coefficient one in this normalization. Indeed uncrossing two opposite assignments strictly increases dominance since both coordinate lists are strictly decreasing. The diagonal entries have distinct indices.

Apply the linear functional $z^h\mapsto v_{h+1}$ independently in $d$ variables to
\[
            \frac1{d!}\det[z_j^{a_i}]_{i,j}\det[z_j^{l_i}]_{i,j}.
\]
Expansion gives the displayed determinant. The product before applying the functional is the squared Vandermonde times $s_\alpha(z)s_\beta(z)/d!$. Expand this Schur product by Littlewood--Richardson and use the same identity with $\beta=0$. This proves \eqref{lr} on the right sides of \eqref{system}, hence on the cycles by invertibility. Triangularity and the diagonal coefficient one give \eqref{monic} and the largest-component assertion. The remaining coefficients are nonnegative integers because they are generic lengths. This proves Theorem~\ref{mg}.

\subsection{The two components at six points}
We compute the first off-diagonal entry of \eqref{system}. For $n=6,d=2$ the two indices in decreasing order are $(5,1),(4,2)$. We claim
\[
 D=\begin{pmatrix}1&0\\-2&1\end{pmatrix},
 \qquad
 \begin{aligned}
 [\mathcal E_{(4,2)}]_{\rm cyc}&=[C_{(5,1)}]+[C_{(4,2)}],\\
 [\mathcal E_{(3,3)}]_{\rm cyc}&=[C_{(4,2)}],\\
 [\mathcal E_{(3,2,1)}]_{\rm cyc}&=[C_{(5,1)}]+2[C_{(4,2)}].
 \end{aligned}
\]
Indeed the signed characters for $(4,2)$ at the two indices are $1,-1$ by the hook determinant. Thus the cycles follow from the matrix and Theorem~\ref{mg}.

A dense family in $C_{(5,1)}$ has basis $1,x,x^2,x^3,x^4,y$ and equations
\[
 x^5=0,\qquad xy=a x^2+b x^3+c x^4,\qquad
 y^2=a^2x^2+2ab x^3+e x^4.
\]
The only overlap to check beyond nilpotence is $xy^2$, and the two reductions agree. The four free coefficients recover four independent parameters in the smooth four-dimensional stratum. To pass to the chart of $I_{(4,2)}$, replace $x^4$ in the basis by $xy$, so $c\ne0$. Write $u=1/c$, $w=ub$, $h=ue$ and put
\[
       A=2a-h,\quad p=A-2ub^2,\quad l=A^2,\quad r=Ab .
\]
The six functions $u,w,h,p,l,r$ give a closed embedding of the part of the closure in this chart. Indeed the three border reductions are
\begin{align*}
  x^4&=u\,xy-\big(u(p+h)/2+w^2\big)x^2-wx^3,\\
  x^2y&=w\,xy-(ur+hw)x^2/2+(p+h)x^3/2,\\
  y^2&=h\,xy+(l-h^2)x^2/4+r x^3.
\end{align*}
These recover all six functions, and multiplication by $x$ gives the remaining border reductions. The identities extend by density.

In this affine six-space the closure is the component meeting $u\ne0$ of the complete intersection
\[
         u^2r-puw-2w^3=0,\qquad ul-p^2u-2pw^2-2ruw=0 .
\]
There $A=p+2w^2/u$ and the equations recover $r,l$. At $u=0$ there is just the subspace $u=w=0$ of codimension two. Its generic length in the intersection is three. Indeed substitute $u=2pw^2/(l-p^2-2rw)$ from the second equation into the first. The coefficient of $w^3$ is $-2l/(l-p^2)$ and lower terms vanish.

The additive weights of $u,w,h,p,l,r$ are respectively
$3Q-T,Q,T-Q,T-Q,2(T-Q),2T-3Q$. The two equations have weights $3Q,Q+T$. Subtracting three copies of this subspace gives multidegree
\[
                3Q(Q+T)-3(3Q-T)Q=6Q(T-Q).
\]
Divide by the product of the six weights and multiply by the Hilbert cotangent product as in \S\ref{cycles}. Equivalently one can use the coefficient embedding in the full border space, where the other coordinates are a graph over these six and their factors cancel. The six weights have product $18Q^6$ at $T=0$ and the Hilbert product starts with $288Q^{10}T^2$. Thus the desired entry is $-6\cdot288/(18\cdot4!\,2!)=-2$. In particular the two reduced components have degrees $51$ and $10$ by Corollary~\ref{degree}.

\subsection{Reading the lower coefficients}\label{question}
A component in \eqref{monic} has index $\sigma=\rho(\delta)$. The shift by the odd staircase separates the geometry of the Hilbert function from the boxes added to the square. In the notation of Theorem~\ref{sc:main}, which indexes this same component by $\delta$, the lower coefficient is
\[
        m_{\rho(\delta),\gamma}=[z^\delta]s_\gamma(z_1,\ldots,z_d).
\]
Indeed $\Lambda(\gamma)$ has outside diagrams $\gamma$ and $\varnothing$. Its two-tableau count is just one Kostka number. The proof below determines the full cycle and then the transverse action on the sheaf.

\section{Rectangular Delta equations in every width}\label{rect}

The cohomology at twist zero in \S\ref{proj} gives an explicit bound for adding any number of tautological factors. The bound will be independent of the partitions used for those factors.

Let $n\ge3$. In addition to $\Delta_f$ of \S\ref{sum}, use the operators with eigenvalues
\[
      \Delta'_f:\ f[B_\mu-1],\qquad
      \mathsf D_\eta:\ s_\eta[B_\mu-1-q-t]
\]
on $\Ht_\mu$. Put $\mathcal T=\prod_i\Delta_{s_{\xi_i}}\prod_j\Delta'_{s_{\zeta_j}}$ for arbitrary finite lists of partitions. We use the following inputs, with $d=d(\lambda)$.
\begin{equation}\label{threshold}
\begin{array}{lll}
 \Phi_k=(-1)^{b(\lambda)}\nabla^k s_{\lambda'} &(d(\lambda)\ge2),&
                         k_0=\max(1,n-d(\lambda)-1),\\
 \Phi_k=\sum_{a=u}^{v-1}G_a^{(k)} &(0\le u<v\le n),&
                         k_0=n-2 .
\end{array}
\end{equation}
Write $\mathsf p_2$ for specialization of the row alphabet to $q,t$ after skewing.

\begin{maintheorem}\label{mh}
For every $k\ge k_0$ and $\ell(\eta)\le n-2$,
\[
               \mathsf D_\eta\mathcal T\Phi_k
\]
is Schur positive in the two alphabets. For the first input with $d\ge2$ the length restriction can be omitted. For each sequence in \eqref{threshold} and each $\mathcal T$ there are Schur-positive characters $U_k(X;Z)$ for $k\ge k_0$, supported on row partitions of length at most $N=n-1$ and third part at most $k-k_0$, satisfying
\begin{align*}
 \mathsf p_2 s_\kappa^\perp U_{k+w}&=
           \Delta'_{s_{\kappa^\vee}}\mathcal T\Phi_k
         &&(w\ge0,\ \kappa\subseteq(w^N)),\\
 e_N^\perp U_{k+1}&=U_k .
\end{align*}
The complement $\kappa^\vee$ is rotated through $180^\circ$ in the rectangle. The second identity is in the full row alphabet. Multiplication by $(qt)^a$ in the single-arm case also gives the first positivity assertion for unnormalized signed hooks at $k\ge n-2$.
\end{maintheorem}

\subsection{Resolutions independent of the number of factors}
Use $B=B_n$, $L=L_n$ on $Z_n$. Every tensor power of $B$ has a locally split left resolution whose term in homological degree $i$ is a finite sum of $L^{-i}$. To see this choose an evaluation $e:V\otimes\OO\to B$ by finitely many monomials. For every maximal minor $\delta$ the adjugate gives a map $s_\delta:B\to V\otimes L$ with $e s_\delta=\delta\,\mathrm{id}$. These sections of $L$ have no common zero.

More generally, given a bundle quotient $e$ with such maps and kernel $K$, the maps $\delta\,\mathrm{id}-s_\delta e$ give an evaluation from copies of $V\otimes\OO$ onto $K L$. Indeed on $K$ each is multiplication by $\delta$. For each $\delta$ the inclusion of $K L$ in $V\otimes L$ in the corresponding copy provides the next $s_\delta$. Iterate, undo the twists, and tensor the resulting resolutions. Each diagonal in the tensor product is finite and local splitting gives exactness.

Take $E=\mathcal E_\lambda$ and $m=n-d$. Tensor the resolution with $P_n E L^{k-1}$. For positive total cohomological degree only terms $0\le i<m$ matter, since the support has dimension $m$. If $k\ge m-1$, then $k-i\ge0$. For $k-i>0$ we have acyclicity by Theorem~\ref{mc}. For $k=i=m-1$ the sole possible sheaf-cohomology degree is $b$ by \eqref{zero}, so only $b=m$ needs further attention. This argument can also be made by truncating the resolution at $m$ with the last kernel, which contributes in total degrees at most zero.

When $b=m$ the diagram is a column. By Theorem~\ref{md} we need $P_n\CC_n$ with any tensor power of $B$. Use the reversed dual resolution from \eqref{can}, undoing its line twist. Its terms are $B^*$ times summands of sums of tensor powers of $B$ and constant bundles on $H_n$. After tensoring by $P_n$ and the additional factors they are acyclic by \cite[Theorem A]{E}, since $P_nB^*=\sgn\otimes P_n^*\otimes\bw^N B$. The same proof includes all further determinant twists, which are summands of tensor powers. This proves the required vanishing for all inputs, using Theorem~\ref{md} and extensions for the intervals. In particular it holds for arbitrary tensor products of Schur functors of $B$ and $\m$, since $\m$ is the trace summand complementary to the constants.

For $\mathsf D_\eta$ use the Schur complex of the two-term map
$\langle x,y\rangle\otimes\OO\to\m$ in degrees $-1,0$. The map is a subbundle inclusion away from the punctual schemes contained in a line. If $d\ge2$ the support misses that locus by \eqref{order}. Otherwise the locus is a projective line of codimension $n-2$ in $Z_n$, and lies in the curvilinear locus. There our coefficients are locally free by \eqref{chart} in suitable coordinates. Cancel a unit in the map. With one remaining odd letter the complex has length at most $\ell(\eta)$, by the vertical strip rule. Consequently its negative cohomology is zero even on the line locus. Indeed applying local cohomology there gives total degrees at least $n-2-\ell(\eta)$ by depth, and the complex on the complementary open is in degree zero. Each term before cancellation is acyclic by the preceding paragraph, so derived sections are in degree zero.

Localization gives the claimed characters. They are Laurent characters of finite-dimensional representations. The modified Macdonald transition matrix is invertible at $q=0$ over $\mathbb Q(t)$ by Hall--Littlewood triangularity, and likewise at $t=0$ \cite{Mac}. Since the starting characters and the eigenvalues of the additional operators are polynomial, negative exponents are impossible. This proves the positivity assertion.

\subsection{The simultaneous skews}
We give the inversion to specify the support of $U_k$. Write $F=\mathcal T\Phi_{k_0}=\sum_\mu f_\mu\Ht_\mu$. For $h\ge0$ put
\[
       R_h(F)=\sum_\mu f_\mu\Ht_\mu
                   \prod_{i=1}^h\prod_{\beta\in B_\mu-1}(\beta+u_i).
\]
Each product over $\beta$ uses the noninitial cells. This polynomial has the cancellation property that $u_h=-t$ gives an expression independent of $t$. In fact only the row survives. In \eqref{euler} the coefficient of $\Ht_{(n)}[Z]$ at input $\lambda$ is zero for nonhooks and for a hook it is $(-t)^a$ times the coefficient for $\nabla^k e_n$, since
$\Ht_{(n)}[MU]=(q;q)_n h_n[(1-t)U]$. The coefficient for $\nabla^k e_n$ is $q^{k\binom n2}/\prod_{i=1}^{N}(q^i-t)$ by the same formula. Hook normalization replaces the extra factor by $q^{-a}$, and $\mathcal T$ on this row depends only on $q$. 

Since $\Ht_{(n)}$ is independent of $t$, the factors at $u_h=-t$ cancel the denominator. The corresponding statement at $u_h=-q$ follows by symmetry.

Let $U=(u_1,\ldots,u_h)$. Expand $R_h$ in the hook Schur functions
\[
       s_\theta(q,t\mid U)=\sum_\kappa s_{\theta/\kappa}(q,t)s_{\kappa'}(U)
                              \qquad(\theta_3\le h).
\]
Here is a direct induction. At $h=0$ take the two-row expansion. At $u_h=0$ we get $R_{h-1}(\nabla F)$, to which the same argument applies. Subtract that expansion evaluated with all $h$ odd variables. The remainder vanishes when any $u_i=0$. By cancellation it also vanishes at $u_i=-t,-q$, since the value after cancellation can be computed by setting the cancelled variables to zero. Divide by $\prod_i u_i(q+u_i)(t+u_i)$. Each product $s_{(a,b)}(q,t)s_\xi(U)$ in the quotient gives the hook Schur function of first two rows $h+a,h+b$ and tail conjugate to $\xi+(1^h)$ by the factorization of \cite{BR}. These are the new indices with $\theta_3=h$. The degree bound $N$ in each $u_i$ gives $\ell(\theta)\le N$, since the old terms have the same bound and $\xi_1\le N-3$ for the new terms. If $N=2$ the remainder vanishes. The induction proves independence as well. Denote the resulting ordinary character, with each hook Schur function replaced by $s_\theta[X]$, by $U_{k_0+h}$.

For positivity it suffices to compute the new coefficients at each step, including the two-row base case with all further powers. Divide $R_h$ by $\prod_i(q+u_i)(t+u_i)$ and expand at infinity. For a new tail $\gamma$ take the coefficient of $\prod_i u_i^{\gamma'_i+h-i}$ after multiplying by $\det[u_i^{h-j}]_{i,j=1}^h$. For $\theta_2<h$ each alternant term before division has an exponent at most one, by the skew expansion, so cannot contribute. For $\theta_2\ge h$ factorization selects precisely the desired tail. On the product side the expansion in each $u_i$ is
\[
        u_i^{N-2}\sum_{r\ge0}e_r[B_\mu-1-q-t]u_i^{-r}.
\]
Dual Cauchy therefore gives the coefficient at $\theta=(h+a,h+b,\gamma)$ as
\[
        [s_{(a,b)}(q,t)]\,\mathsf D_{\gamma^\vee}F ,
\]
where the complement now lies in $(h^{N-2})$. This is nonnegative by the first assertion, also with $\nabla^j F$ in place of $F$.

Finally compare $s_{\kappa'}(U)$ using dual Cauchy on the original product. For $h=w+k-k_0$ the complement in $(h^N)$ adds $k-k_0$ full columns to that in $(w^N)$, multiplying the eigenvalue by $T_\mu^{k-k_0}$. This gives the first skew formula. The coefficient of $u_h^N$ gives the full-column identity by independence, since a vertical strip of size $N$ must remove one box from every row. This proves Theorem~\ref{mh}.

\section{Adding unconstrained ordered points}\label{sc:bound}
We recall the support assertion of Theorem~\ref{mc} and record its consequence when only part of the configuration is constrained. We write $\EE_\lambda=\mathcal E_\lambda$.
\begin{proposition}\label{sc:mc}
For $\lambda\vdash n$ the complex $\KK_\lambda$ is $\EE_\lambda[b(\lambda)]$, where $\EE_\lambda$ is a nonzero Cohen--Macaulay sheaf of pure dimension $n-d$. Its support is on the punctual fibre at zero and every ideal there in its support is contained in $(x,y)^d$. On $H_N$ with $N\ge n$, take the same multiplicity and Koszul complex on only the first $n$ ordered pairs in $P_N$. Every scheme in the support contains a length-$n$ subscheme in $\Supp \EE_\lambda$.
\end{proposition}
\begin{proof}
The full assertion is Theorem~\ref{mc}. For the partial assertion, start with $\KK_\lambda$ on $H_n$ and apply the free point functor in the proof of Lemma~\ref{line} successively up to $H_N$. Formula~\eqref{nested} identifies the result with the partial complex, since the Koszul maps involve only the original labels. Pullback followed by proper direct image can add only schemes containing a scheme in the preceding support.
\end{proof}

From now on the subscript of $C$ is the partition \emph{after} subtracting the odd staircase. Thus $C_\delta$ below is $C_{\rho(\delta)}$ in \eqref{monic}.
\section{The two diagrams outside the square}\label{sc:intro}
The symmetric group $\Sn_n$ acts by permuting $n$ copies of the plane. Its irreducible representations at the origin give objects on the Hilbert scheme of points by the derived McKay correspondence. We determine which families of punctual ideals occur in each of these objects and how often each family occurs.

For a partition $\lambda\vdash n$, $n\ge1$, let $d$ be its Durfee size, the side of its largest square. Set\par\noindent
\[
 \alpha_i=\lambda_i-d,\qquad \beta_i=\lambda'_i-d\quad(1\le i\le d),
 \qquad g=n-d^2,\quad m=n-d.
\]
Here $\alpha$ lies to the right of the square and $\beta$ is the transpose of the part below it. We pad partitions by zeros. For $\delta\vdash g$ with at most $d$ parts define
\[
       \rho_i(\delta)=2(d-i)+1+\delta_i,\qquad
       w_i(\delta)=2d-i+\delta_i\quad(1\le i\le d).
\]
\par\noindent For a punctual algebra $B$ with maximal ideal $\m$, write $t_j=\dim\m^j/\m^{j+1}$. Let $C_\delta$ be the reduced closure of the stratum where $t_j=j+1$ for $j<d$ and thereafter $t_j$ drops by one at the $d$ indices $w_i(\delta)$, staying constant between drops. Equivalently this is the Hilbert function of the monomial ideal with diagram $\rho(\delta)$.

Let $Z_n$ be the punctual fibre at zero. On $H_n=\Hilb^n(\C^2)$ write $B_n$ for the tautological algebra, $L_n=\det B_n$ and $P_n$ for the Procesi bundle in its algebra normalization. Put $S=\C[u_1,v_1,\ldots,u_n,v_n]$. It acts on $P_n$ by the ordered coordinates. For the Specht module $[\lambda]$ set
\begin{equation}\label{sc:def}
 \KK_\lambda=\Hom_{\Sn_n}([\lambda],P_n\tL_S\C),\qquad
 b=\sum_{i\ge1}\min(i-1,\lambda_i),\qquad \EE_\lambda=\HH^{-b}(\KK_\lambda).
\end{equation}
The integer $b$ counts the boxes strictly below the diagonal. We use the equivalence with functor $\RG(P_n^*\otimes-)$ towards ordered points. Proposition~\ref{sc:mc} proves that $\KK_\lambda=\EE_\lambda[b]$ and $\EE_\lambda$ is Cohen--Macaulay of pure dimension $m$. Write $[\EE_\lambda]_{\rm cyc}$ for its cycle with generic lengths.
\begin{maintheorem}\label{sc:main}
For every $\lambda$ one has
\begin{equation}\label{sc:formula}
  [\EE_\lambda]_{\rm cyc}=\sum_{\delta\vdash g,\ \ell(\delta)\le d}
       [z^\delta]\big(s_\alpha(z)s_\beta(z)\big)\,[C_\delta],
           \qquad z=(z_1,\ldots,z_d).
\end{equation}
The components are precisely the $C_\delta$ for $\delta\unlhd\alpha+\beta$ in dominance order. The component indexed by $\alpha+\beta$ has length one. When $\ell(\lambda)=d$ the lengths are $K_{\alpha,\delta}$.
\end{maintheorem}

Thus two semistandard tableaux with entries in $[d]$, shapes $\alpha,\beta$ and combined content $\delta$ count one unit of length each. The support is irreducible precisely when the largest and smallest parts of $\alpha+\beta$ differ by at most one. Indeed the most balanced partition is the unique minimum in this dominance order. To see the support assertion from \eqref{sc:formula}, the constituent of highest weight $\alpha+\beta$ occurs once and contains every dominated partition as a weight. All remaining highest weights are strictly dominated, by the Littlewood--Richardson rule.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.93cm,y=0.91cm,font=\small,>=Stealth]
\foreach \i/\w in {1/5,2/4,3/3,4/2,5/1}{
 \foreach \j in {1,...,\w}{
 \pgfmathtruncatemacro{\c}{(\i>3)*2+(\j>3)}
 \ifcase\c\def\cl{bluegrey}\or\def\cl{sea!37}\or\def\cl{rust!33}\fi
 \draw[white,fill=\cl] (.63*\j-.63,3.62-.63*\i) rectangle ++(.625,.625);}}
\node[sea] at (2.21,3.29){$1$};\node[sea] at (2.84,3.29){$2$};
\node[sea] at (2.21,2.67){$3$};
\node[rust] at (.31,1.4){$1$};\node[rust] at (.31,.78){$1$};
\node[rust] at (.94,1.4){$2$};
\node at (.94,2.65){$3\times3$};
\node at (1.48,0){$\lambda=(5,4,3,2,1)$};
\node at (5.92,3.16){$\color{sea}s_{21}(z)\,\color{rust}s_{21}(z)$};
\node at (5.92,2.46){$[z_1^3 z_2^2 z_3]\,(s_{21}^2) = 6$};
\draw[->,sea,thick] (3.42,2.45)--(4.06,2.45);
\foreach \i/\v in {1/6,2/5,3/4}{
 \draw[thick,bluegrey!65!black] (9.19,1.56)--(13.79,3.76-1.1*\i);
 \node[anchor=west] at (13.9,3.76-1.1*\i){$\v$};}
\fill[sea] (9.19,1.56) circle (3pt);
\node[align=center] at (11.51,3.44){Orders at the origin};
\draw[thick,rust] (12.16,2.27) circle (3pt);
\draw[thick,rust] (11.78,1.56) circle (3pt);
\draw[thick,rust] (12.95,1.56) circle (3pt);
\draw[thick,rust] (12.53,.76) circle (4.2pt);
\draw[thick,rust] (12.53,.76) circle (2.2pt);
\draw[thick,rust] (10.89,1.15) circle (3pt);
\node at (11.6,-.02){Residual lengths $1,2,3$};
\node at (5.92,1.31){$\delta=(3,2,1)$};
\node at (5.92,.64){$\rho=(8,5,2)$};
\draw[->,sea,thick] (7.78,1.56)--(8.71,1.56);
\end{tikzpicture}
\caption{One of six tableau pairs, reading the lower diagram by columns. The orders $d+\delta_i$ add to $15$. A form of degree seven leaves six points on these three lines, counted with multiplicities. A transposition joins two residual labels at the double circle. The trace in \S\ref{sc:geom} counts assignments of entire cycles to lines.}\label{sc:fig}
\end{figure}

The proof recovers the whole polynomial in \eqref{sc:formula} from a single family with auxiliary points. The multiplicity of each component can be read separately because a permutation of these points prescribes how many of them must coincide. On the symmetric function side, the same trace becomes a Jack scalar product at a singular parameter. The two parts of $\lambda$ outside the square contribute one alternant apiece, cancelling the singularity in a finite-variable integral.

The relation to nabla is
\begin{equation}\label{sc:nabla}
 \chi(H_n,P_n L_n^{k-1}\otimes\EE_\lambda)
    =(-1)^b\nabla^k s_{\lambda'}\qquad (k\ge1).
\end{equation}
Here $\chi$ retains both coordinate weights and the Frobenius characteristic, and $\nabla$ multiplies the modified Macdonald polynomial $\Ht_\mu$ by the product of the cell weights of $\mu$. We derive \eqref{sc:nabla} in \S\ref{sc:degree}. Theorem~\ref{sc:main} determines the geometric contribution of each reduced component to the leading coefficient in $k$.

\section{A complete intersection with residual points}\label{sc:geom}

We use two facts proved in \S\ref{sc:bound}. The first is the assertion about $\KK_\lambda$ following \eqref{sc:def}, including the containment $I\subseteq(x,y)^d$ on its support. The second concerns the same Koszul equations on only the first $n$ points of a longer ordered configuration. At a point of its support the algebra at zero has a quotient of length $n$ whose ideal is contained in $(x,y)^d$.

If the order of a punctual ideal is $r$, its Hilbert function starts with $1,\ldots,r$ and the subsequent drops $e_j=t_{j-1}-t_j$ for $j\ge r$ are nonnegative with sum $r$. By Brian\c con and Iarrobino \cite[Theorem 2.4]{BCJ} the stratum is smooth and irreducible of dimension
\[
                  n-r-\sum_{j\ge r}\binom{e_j}{2}.
\]
Hence $r\ge d$ and dimension $n-d$ require $r=d$ and $d$ distinct drops by one. The drop indices in decreasing order must then be $2d-i+\delta_i$, since the least possible list is $2d-i$ and increasing a drop position by one increases length by one. Thus the $C_\delta$ exhaust the possible components. Write $u_\delta$ for the unknown generic lengths, including zero, and put
\[
       F(z)=\sum_{\delta}u_\delta\,m_\delta(z)
\]
with $m_\delta$ the monomial symmetric polynomial in $d$ letters. Each distinct permutation of the exponent vector occurs once. Our aim is to determine $F$ by tracing permutations on additional labels.

\subsection{Branch orders}\label{sc:orders}
Let $f,g_0$ be two plane germs at zero, both of order at least $d$, with $f$ of order $d$ and having $d$ distinct tangent lines. Choose $x$ nonvertical on every branch, so the branches have equations $y=x c_i(x)$ with distinct $c_i(0)$. Denote the finite orders of $g_0$ on them by $a_1\ge\cdots\ge a_d$. If $\sum a_i=n$, the quotient by $(f,g_0)$ lies in the stratum defining $C_{\delta}$ with $\delta_i=a_i-d$.

Indeed in $A=\C[[x,y]]/(f)$ the length modulo $\m^h$ is
$\sum_{j=1}^d (h-j+1)_+$, where $u_+=\max(u,0)$. The order in $A$ is the minimum of the branch orders. A lowest form vanishing at all $d$ directions is divisible by the initial form of $f$ and can be removed. The rank of multiplication by $g_0$ modulo $\m^h$ is
\[
 \sum_{j\ge0}\min\big(j+1,\#\{i:a_i+j<h\}\big)
       =\sum_i (h-a_i-d+i)_+ .
\]
To see the first equality, evaluate the multiplier on the branches to the respective precisions $(h-a_i)_+$. In degree $j$ the diagonal block is evaluation of a polynomial of degree at most $j$ at the surviving directions. It has maximal rank. Up to the first surjective block the blocks are injective, and from that block on they are surjective. Thus off-diagonal blocks do not change the sum of the ranks. Subtraction gives the asserted drop positions, and letting $h$ grow gives the length $\sum a_i$.

There is a useful transversality assertion here. In the space of pairs of germs defining length $n$ near zero, the reduced inverse image of the order-at-least-$d$ punctual locus is smooth near this pair. Its equations are
\begin{equation}\label{sc:jets}
 \begin{gathered}
    f_{<d}=(g_0)_{<d}=0,\\
    [x^h]g_0(x,x c_i(x))=0\qquad(d\le h<a_i,\ 1\le i\le d).
 \end{gathered}
\end{equation}
In fact the directions can be ordered locally after an \'etale extension. Each coefficient at $a_i$ stays nonzero, so no order can increase. The sum has to be $n$, hence no order can decrease either. In degree $h\ge d$ the coefficients of the homogeneous term of $g_0$ map onto all $d$ branch values. These give independent equations, successively in $h$. Their total number including the first line is $d(d+1)+g=n+d$.

More precisely, one may use polynomials of sufficiently large degree as the space of germs, in the formal neighbourhood of the given pair. The length-$n$ factor deforms flatly since the two equations form a regular sequence in the fibre, and the special finite factor lifts over Artin bases. The map to the completed Hilbert scheme is smooth. The tangent map sends changes of the two equations to their two classes in the quotient algebra, which range freely in
$\Hom(I,\OO/I)=(\OO/I)^2$ since the conormal module is free on the two generators. Both parameter space and Hilbert scheme are smooth. This argument also follows by restricting to a neighbourhood of the finite factor in the analytic topology. The equations \eqref{sc:jets} consequently give one smooth reduced component locally. This remains true for repeated orders, since the directions stay distinct.

It follows that any smooth family through this pair in which \eqref{sc:jets} have independent differentials pulls back $\EE_\lambda$ there with generic length $u_\delta$, with no higher Tor. Here and below the transversality concerns the reduced support. For the length assertion, on a smooth support chart take parameters along the support and complete. The module is finite over the power series ring in those parameters, since a power of the ideal of the support annihilates it. It is free over this ring by Cohen--Macaulayness, of rank $u_\delta$. One can apply this argument to the product with the parameter space and cut by the graph of the map. The graph equations restrict to part of a regular system of parameters on the smooth reduced support by transversality. Using them among the chosen parameters proves both statements, including the case of a thickening.

\subsection{The permutation trace}
Choose $M\ge d$ with $N=dM\ge n$. Put
\[
 u=M-d,\quad R=N-n,\qquad
 A_{d,M}=\prod_{i=1}^d i!\prod_{j=0}^{d-1}(M-j)!.
\]
Take fixed leading forms $f_d=\prod_i(y-c_i x)$ and $g_M$ with no common factor, the $c_i$ distinct. Let $\cA$ be the affine space of all coefficients in smaller degrees of $f$ and $g_0$ respectively. The family $(f,g_0)$ has constant length $N$ and is flat. Indeed the highest forms are a regular sequence, so the associated graded quotient is the fixed homogeneous complete intersection. Give coefficients at degree $j$ of a form of degree $h$ weight $h-j$, and each point coordinate weight one.

For a permutation of the last $R$ labels with cycle lengths $\tau=(r_1,\ldots,r_c)$ define
\begin{equation}\label{sc:trace}
 T_{\lambda,\tau}(q)=(-1)^b
  \left\langle [s_\lambda(U)]\,
      \Ht_{(M^d)}[(1-q)^2 U+X;q,q],\,p_\tau(X)\right\rangle_X .
\end{equation}
Here $\langle-,-\rangle_X$ is the Hall pairing, and substitutions in brackets are plethystic. Products over the empty list have value one.
\begin{proposition}\label{sc:traceprop}
With $q=e^{-Q}$,
\[
 T_{\lambda,\tau}(q)
 =Q^{N+d-c}\frac{A_{d,M}}{\prod_j r_j}\,
       [z_1^u\cdots z_d^u]\, F(z)p_\tau(z)
          +O(Q^{N+d-c+1}).
\]
\end{proposition}

\begin{proof}
Pull back $P_N$ to $\cA$, take the Koszul complex at zero on the first $n$ ordered pairs and take the $[\lambda]$ multiplicity there. Include the sign $(-1)^b$ in the Euler trace. This is a bounded graded complex finite over the coefficient ring. Its alternating Hilbert trace, multiplied by $\prod_{w}(1-q^w)$ over the weights of $\cA$, is \eqref{sc:trace}. Indeed each term is a vector bundle, so the numerator is the character of the fibre at the homogeneous pair, by the coordinate Koszul complex on $\cA$. Coprime pairs of homogeneous forms of the two degrees form a connected open set and their Procesi fibres have constant character for simultaneous dilation and the label action. At $(y^d,x^M)$ the character is the displayed rectangle by Haiman's theorem \cite{H1}. A cycle of length $s$ among the first $n$ slots contributes $(1-q^s)^2$ from the Koszul terms. This proves the numerator assertion.

Keep the ordered coordinates of the residual points as variables on an additional affine space $(\C^2)^R$. The complex is a complex of modules there by ordered multiplication. Restrict it in the derived sense to the subspace fixed by the permutation, using the Koszul complex on the moving linear coordinates. This multiplies its trace series by
\begin{equation}\label{sc:moving}
       \prod_{j=1}^c\left(\frac{1-q^{r_j}}{1-q}\right)^2,
\end{equation}
which tends to $\prod_j r_j^2$. The two powers account for the two plane coordinates. We compute the leading pole of this new trace on the fixed subspace.

At a point in its support the origin factor has length $h\ge n$ and ideal contained in $(x,y)^d$, by the partial assertion of Proposition~\ref{sc:mc}. This forces $f=f_d$ and $(g_0)_{<d}=0$. The remaining free coefficients give independently on each line the polynomial
\[
       g_0(x,c_i x)=g_M(1,c_i)x^d G_i(x),\qquad G_i\ \text{monic of degree }u .
\]
Indeed evaluation in every degree from $d$ to $M-1$ is onto. The unused coordinates form a space $D$ of dimension $\binom{u+1}2$, with $j+1-d$ coordinates of weight $M-j$ for $d\le j<M$.

The residual points, including any at zero, are determined as an unordered cycle by removing $n$ copies of zero. This follows from the support of the isospectral scheme, since the first $n$ ordered pairs vanish on Koszul homology. Each residual cycle must have a common location. Away from zero the lines are disjoint. If a cycle is at zero or two cycle locations coincide, there are at most $c-1$ free point parameters. Indeed once the nonzero roots are specified with multiplicity, the unused roots of each monic $G_i$ are zero. These loci have dimension at most $\dim D+c-1$. The same bound covers $h>n$.

The contributions of dimension $\dim D+c$ therefore have $h=n$ and distinct nonzero cycle locations. Choose a line $i(j)$ for cycle $j$ and put $s_i=\sum_{i(j)=i}r_j$. This is possible just when every $s_i\le u$. With $t_j$ the coordinate of cycle $j$ the equations are
\begin{equation}\label{sc:roots}
      G_i(x)=x^{u-s_i}\prod_{i(j)=i}(x-t_j)^{r_j}.
\end{equation}
The reduced closure with the locations recorded is an affine space with coordinates $D,t_1,\ldots,t_c$, since all other coordinates are given by these polynomials. The orders are $d+u-s_i$. Thus the length at zero is weighted by $u_\delta$ for the decreasing rearrangement $\delta$ of $(u-s_i)_i$, by \eqref{sc:jets}. The degree range needed in those equations ends at most at $M-1$.

We detail the trace at this generic point. The product decomposition of the isospectral scheme on disjoint clusters separates the first $n$ points from the remaining clusters. Only orderings putting the first $n$ at zero survive, and recording the residual coordinates fixes the cluster of every residual label. On each nonzero cluster $x$ is a local parameter on the curve $f=0$. Its ordered cover is the ordinary cover by the roots of a monic polynomial. Indeed a curvilinear family with basis $1,x,\ldots,x^{r-1}$ is specified by a monic polynomial and $y$ as a polynomial in $x$. Adjoining all ordered roots gives a finite flat cover of degree $r!$, equal to the reduced ordered cover by density of distinct roots and flatness. The local polynomial coefficients at the nonzero clusters are independent parameters also after imposing \eqref{sc:jets}. On the reduced locus this is the factorization of $G_i$ into its prescribed power of $x$ and relatively prime nonzero factors. Multiplication of the latter is \'etale by the Chinese remainder theorem. They can thus be included among the free parameters in the preceding transversality argument.

Consequently on adjoining the roots the pulled-back multiplicity module is free of rank $u_\delta$ over the local parameters on the reduced ordered support. Its basis can be taken from the origin factor before adjoining the roots. The differences of the $x$ coordinates in each cycle form a regular sequence there, and the permutation acts trivially on the coefficient module after they are set to zero. The differences of the $y$ coordinates now vanish even on the thickening, since the same function of $x$ gives $y$ throughout each cluster. Their exterior algebra in the Koszul calculation has alternating trace $\prod_j r_j$ at $q=1$, by the determinant of $1-\tau$ on the moving subspace of one coordinate. This leaves one factor $1/r_j$ per cycle after division by \eqref{sc:moving}. The shift $(-1)^b$ has cancelled the degree of the origin sheaf.

For clarity, on the fixed subspace the permutation acts only on the module. Decompose it into eigenspaces and apply the graded multiplicity formula to each. A component contributes its generic length times the leading pole of its reduced coordinate ring, by a prime filtration. Thus the pole computed above has order at most $\dim D+c$. Passing to the numerator raises the order in $Q$ by $\dim\cA$. We have
\[
 \dim\cA-\dim D=N+d,\qquad
 \frac{\prod_{\cA}w}{\prod_D w}
   =\prod_{i=1}^d i!\ \prod_{h=0}^{M-1}(M-h)^{\min(h+1,d)}
   =A_{d,M}.
\]
Finally, summing over the choices $i(j)$ is precisely the multiplication by $p_\tau$ and the coefficient extraction in the proposition.
\end{proof}

\section{A rectangular Jack calculation}\label{sc:jack}
We evaluate the same leading coefficient from the symmetric function in \eqref{sc:trace}. Set $A_i=\lambda_i-i$ and $B_i^\circ=\lambda'_i-i$, the Frobenius coordinates. Use the polynomial in power sums
\[
 D_\lambda=\det[p_{A_i+B_j^\circ+1}]_{i,j=1}^d,
 \qquad \Vd(z)=\det[z_j^{d-i}]_{i,j=1}^d .
\]
The power-sum expansion of $s_\lambda$ has no terms of length less than $d$. At length $d$ it satisfies
\begin{equation}\label{sc:giamb}
 (-1)^b\sum_{\ell(\nu)=d}\frac{\chi^\lambda(\nu)}{z_\nu}
         \left(\prod_i\nu_i\right)p_\nu=D_\lambda ,
 \qquad z_\nu=\prod_{i\ge1}i^{m_i(\nu)}m_i(\nu)!.
\end{equation}
Here $m_i(\nu)$ counts parts equal to $i$. Indeed Giambelli writes the Schur function as a determinant of hooks. The single-cycle term of a hook with leg $l$ and size $h$ is $(-1)^l p_h/h$, and $\sum_i B_i^\circ=b$. In $d$ variables the determinant factors as
\begin{equation}\label{sc:twoalternants}
 D_\lambda(z)=(z_1\cdots z_d)\Vd(z)^2s_\alpha(z)s_\beta(z).
\end{equation}
This follows by factoring the power-sum matrix into two matrices of powers with a diagonal matrix of the $z_i$ between them.

\subsection{The coefficient before specialization}
Use the Jack scalar product
$\langle p_\nu,p_\mu\rangle_\xi=\mathbf1_{\nu=\mu}z_\nu \xi^{\ell(\nu)}$ and the integral form $J_\mu^{(\xi)}$ of \cite[Chapter VI, \S10]{Mac}. For $\xi>0$ replace $q,t$ in \eqref{sc:trace} by $e^{\xi Q},e^{-Q}$, using $(1-q)(1-t)$ at the slots. The coefficient of $Q^{N+d-c}$ is
\begin{equation}\label{sc:pair}
 \frac{(-1)^{N+c}\xi^{-c}}{\prod_j r_j}
      \big\langle J_{(M^d)}^{(\xi)}, D_\lambda p_\tau\big\rangle_\xi .
\end{equation}
All lower coefficients vanish. In fact
\[
 \Ht_\mu[Y;q,t]=t^{n(\mu)} J_\mu[Y/(1-t^{-1});q,t^{-1}],
       \qquad n(\mu)=\sum(i-1)\mu_i ,
\]
where the right hand side uses the integral Macdonald polynomial. Before substitution in $Y$, the latter divided by $(1-t^{-1})^N$ tends to $J_\mu^{(\xi)}$. In a slot power sum of degree $h$ the multiplier is
$(1-q^h)(1-t^h)/(1-t^{-h})=\xi h Q+O(Q^2)$.
In a residual power sum it is $-1/(hQ)+O(1)$. Hence only slot length $d$ can contribute at the indicated order. For a term $p_{\nu\cup\tau}$ the choices of factors and the residual Hall pairing contribute $z_{\nu\cup\tau}/z_\nu$. Equation~\eqref{sc:giamb} now gives \eqref{sc:pair}.

Each Taylor coefficient before taking the limit in $\xi$ is polynomial in $\xi$, since the modified Macdonald coefficients are polynomials \cite{H1}. Thus we can evaluate \eqref{sc:pair} by rational continuation at $\xi=-1$. At this value $q=t=e^{-Q}$ as required. We evaluate the expression before putting the parameter at this value.

\subsection{Cancellation at the singular parameter}
Put $v=1/\xi$, $W(z)=\prod_{i\ne j}(1-z_i/z_j)$ and define
\[
   I_v(G)=\frac{\CT G(z) W(z)^v}{\CT W(z)^v}
\]
first for nonnegative integers $v$. For any symmetric Laurent polynomial $G$ this is a rational function of $v$ regular at zero, with $I_0(G)=\CT G$. Indeed multiply by a sufficiently high power of $z_1\cdots z_d$ and expand in monic Jack polynomials of parameter $1/v$. The required average is the coefficient of the corresponding rectangle, by finite-variable orthogonality \cite[VI, (10.35)--(10.36)]{Mac}. At $v=0$ the basis specializes to the monomial symmetric polynomials. Equivalently the orthogonal projection is continuous as $v\downarrow0$ by the torus integral, whose weight tends boundedly to one.

If $G$ is homogeneous of degree $N$ in the symmetric function ring, then
\begin{equation}\label{sc:rectpair}
  \langle J_{(M^d)}^{(\xi)},G\rangle_\xi
       = c'_{(M^d)}(\xi)\,I_v\big((z_1\cdots z_d)^{-M}G(z)\big),
   \qquad
  c'_{(M^d)}(\xi)=\prod_{j=0}^{d-1}\prod_{i=1}^M(\xi i+j).
\end{equation}
Expand in monic Jacks. The longer shapes vanish in $d$ variables and the rectangular monic Jack is the monomial $(z_1\cdots z_d)^M$. Its pairing with the integral form is $c'$ by the Jack norm formula \cite[VI, \S10]{Mac}.

Write $D=\binom d2$. Since $\Vd(z)^2=(-1)^D(z_1\cdots z_d)^{d-1}W(z)$, substitution of \eqref{sc:twoalternants} in \eqref{sc:rectpair} gives
\[
 (-1)^D c'_{(M^d)}(1/v)
  \frac{\prod_{i=1}^d(dv+i)}{(v+1)^d}
  I_{v+1}\big((z_1\cdots z_d)^{-u}s_\alpha s_\beta p_\tau\big).
\]
The middle quotient follows for positive integers from Dyson's constant term
$\CT W^v=(dv)!/(v!)^d$ \cite{Good}, and hence as a rational identity. It has a pole of order $d-1$ at $v=-1$. The factors $i=j$ for $1\le j<d$ in $c'$ give precisely the cancelling zeros. Explicitly
\[
 \lim_{v\to-1}(v+1)^{1-d}c'_{(M^d)}(1/v)
 =(-1)^{N+D-d+1}\prod_{j=0}^{d-1}j!(M-j)!,
 \qquad
 \lim_{v\to-1}\frac{\prod_{i=1}^d(dv+i)}{v+1}=(-1)^{d-1}d!.
\]
Multiplying, including the sign in \eqref{sc:pair}, proves
\begin{equation}\label{sc:trans}
  [Q^{N+d-c}]T_{\lambda,\tau}(e^{-Q})=
   \frac{A_{d,M}}{\prod_j r_j}\,[z_1^u\cdots z_d^u]\,
                           s_\alpha(z)s_\beta(z)p_\tau(z).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{sc:main}]
Comparing \eqref{sc:trans} with Proposition~\ref{sc:traceprop} gives the same rectangular coefficient for $F$ as for $s_\alpha s_\beta$ after multiplication by any symmetric polynomial of degree $du-g$, since the $p_\tau$ span. Choose $u\ge g$. For a given $\delta$ multiply by the monomial symmetric polynomial with exponent list $(u-\delta_d,\ldots,u-\delta_1)$. The result at the rectangle is the size of the permutation orbit of $\delta$ times the single required coefficient. This proves \eqref{sc:formula}.
\end{proof}

\subsection{Two consequences for the support}
\begin{corollary}\label{sc:rankone}
The reduced union of the top-dimensional components of the order-at-least-$d$ locus on $Z_n$ admits a rank-one maximal Cohen--Macaulay module.
\end{corollary}
\begin{proof}
The partition $(d+g,d,\ldots,d)$ with $d$ rows gives length one on every $C_\delta$. Hence their reduced union has a rank-one maximal Cohen--Macaulay module. Indeed the radical of the support annihilates this sheaf at all generic points, and its image under multiplication cannot be supported in lower dimension by purity.

\end{proof}

\begin{corollary}\label{sc:allone}
All nonzero lengths in \eqref{sc:formula} are one precisely under the following condition. Remove full columns of height $d$ from $\alpha$ and $\beta$. At least one remaining diagram must be empty. The other can be empty, a row, a column or a rectangle of height $d-1$.
\end{corollary}
\begin{proof}
To prove necessity, if each diagram has a nonconstant weight, choose one in each and permute entries so the first coordinate exceeds the second in both. Moving one unit from the first to the second in either factor gives the same combined weight in two ways, by the root string property. For one nonempty diagram with two distinct strict drops at $i<j<d$, lower the highest weight by the root $e_i-e_{j+1}$. There are two tableaux. In the row-constant highest tableau one can replace the last $i$ in row $i$ by $j+1$, or replace it by $j$ and the last $j$ in row $j$ by $j+1$. Both changed cells have no cell below. For a rectangle of width at least two and height $2\le h\le d-2$, fill its lower right two-by-two square with $h-1,h,h+1,h+2$ in the two standard orders, leaving the other entries row-constant. The weights coincide. Sufficiency follows from symmetric and exterior powers of the defining representation and the dual of a symmetric power up to a determinant.

\end{proof}

\section{Equivariant classes of the reduced components}\label{sc:local}
For a monomial ideal $I_\omega$ let $Q,T$ denote the additive weights in the convention $q=e^{-Q},t=e^{-T}$. We give the restrictions of the equivariant fundamental classes to all fixed points. These restrictions determine the classes over the rationals by equivariant formality and localization for the Hilbert scheme \cite{H2,Nak}. Write $\langle-,-\rangle$ for the Hall scalar product. Use the linear operation
\[
  \mathcal P(z_1^{j_1}\cdots z_d^{j_d})=
                  \prod_{i=1}^d \frac{p_{j_i+1}}{j_i+1}.
\]
Brackets with subscript $n+d$ on a series in $Q,T$ take the homogeneous part of that degree.
\begin{maintheorem}\label{sc:classes}
For every $\omega\vdash n$ the restriction of $[C_\delta]$ is
\begin{equation}\label{sc:fullclass}
 \left.[C_\delta]\right|_{I_\omega}=
 \frac1{d!}\left[
     \left\langle \Ht_\omega[(1-q)(1-t)X;q,t],
                    \mathcal P\big(\Vd^2 m_\delta\big)[X]\right\rangle
                                                \right]_{n+d}.
\end{equation}
In particular for $\rho=\rho(\epsilon)$ with $\epsilon\vdash g$ of length at most $d$,
\begin{equation}\label{sc:matrix}
 \frac{[Q^nT^d]\left.[C_\delta]\right|_{I_\rho}}{\prod_i\rho_i!}
            =[z^{\rho-\one}]\Vd(z)^2 m_\delta(z).
\end{equation}
\end{maintheorem}

\begin{proof}
The degree $n+d$ term in the equivariant Chern character of $\EE_\lambda$ is the class of its cycle by the leading term formula for a coherent sheaf on a smooth variety \cite{Ful}. Equivalently one may use the leading multidegree of the $K$-polynomial on an invariant affine chart \cite[\S1.7]{KM}. With reversed additive weights as above this is the convention in which one equation of weight $q$ contributes $Q$. At a fixed point \eqref{sc:def} gives its value as the degree $n+d$ part of
\[
  (-1)^b\langle\Ht_\omega[(1-q)(1-t)X;q,t],s_\lambda[X]\rangle .
\]
In the first entry each power sum of length $l$ has coefficient vanishing to order at least $n+l$. Indeed at generic ratio of $Q,T$ the integral Macdonald form vanishes to order at least $n$ before the alphabet substitution, and the residual alphabet in this case is $(1-q)(1-t)X/(1-t^{-1})$. Each part contributes one more order. Polynomiality gives the claim in both variables. Thus by \eqref{sc:giamb} only the terms of length $d$ in the signed second entry contribute. They equal
\[
             \frac1{d!}\mathcal P\big(\Vd^2 s_\alpha s_\beta\big)
\]
by expansion of the two alternants. In \eqref{sc:formula} take $\beta=0$ and let $\alpha$ vary. Since the $s_\alpha$ form a basis, linearity gives \eqref{sc:fullclass} for each $m_\delta$.

For \eqref{sc:matrix} use
\[
       \Ht_\rho[X;q,1]=\prod_i(q;q)_{\rho_i}h_{\rho_i}[X/(1-q)],
          \qquad(q;q)_a=\prod_{i=1}^a(1-q^i)
\]
from the specialization of the modified Macdonald polynomials \cite{BGHT}. Every term of power-sum length $d$ in the pairing already contains $T^d$ from the substituted alphabet. Thus we can set $t=1$ in the coefficients of $\Ht_\rho$ when taking this term. Since $h_r[(1-t)X]=Tp_r[X]+O(T^2)$ for $r>0$, extraction of $Q^n T^d$ gives $\prod_i\rho_i!$ times the pairing of $p_\rho$ with $\mathcal P(\Vd^2m_\delta)/d!$. The parts are distinct so $z_\rho=\prod_i\rho_i$. All $d!$ permutations of $\rho-\one$ have the same coefficient. This proves the formula.
\end{proof}

For $n=6,d=2$ the exponent lists $\rho-\one$ are $(4,0)$ and $(3,1)$. Using $(z_1-z_2)^2$ in \eqref{sc:matrix} gives the two columns $(1,-2)^{\mathsf t}$ and $(0,1)^{\mathsf t}$. The negative entry is an equivariant coefficient of a reduced component. The generic lengths at $\lambda=(3,2,1)$ are $1,2$ by $s_1^2=m_2+2m_{11}$.

\subsection{Which label does the cycle determine?}\label{sc:identify}
There are two useful comparisons. For $g\ge2$, Gordon and Stafford \cite[\S6.4 and Theorem 6.7]{GS} obtain Kostka numbers for characteristic cycles of standard modules for the type $A$ rational Cherednik algebra, under their hypotheses on the parameter. Their components $Z_\delta$ lie over configurations on a line in the centred scheme for $g$ points. On the free groups of components send $[Z_\delta]$ to $[C_\delta]$ when $\ell(\delta)\le d$, and to zero otherwise. By Theorem~\ref{sc:main} this homomorphism sends the sum of their standard cycles with coefficients $c_{\alpha\beta}^\gamma$ at label $\gamma$ to our cycle at $\lambda$, by Littlewood--Richardson. This comparison is on the cycle groups.

The terms of smallest power-sum length in $s_\lambda$ are the bottom Schur function of Clifford and Stanley \cite{CS}. The cycle gives exactly this function with the sign $(-1)^b$. Indeed \eqref{sc:formula} gives $s_\alpha s_\beta$, and the calculation before \eqref{sc:matrix} gives the signed bottom term from this product. Conversely \eqref{sc:giamb} and \eqref{sc:twoalternants} recover the product. By unique factorization of tensor products for $\mathrm{SL}_d$ \cite{Raj}, the resulting ambiguity consists of interchanging the two diagrams and transferring full columns of height $d$ between them. One restricts to $\mathrm{SL}_d$ to remove determinant powers and uses the total degree to recover their sum. At $d=1$ the assertion is immediate.

\begin{corollary}\label{sc:twochern}
The terms of degrees $n+d$ and $n+d+1$ of the equivariant Chern character of $\EE_\lambda$ determine $\lambda$. Once the cycle is given, it suffices to add the coefficients of $Q^nT^{d+1}$ at fixed points indexed by partitions with $d+1$ parts.
\end{corollary}
\begin{proof}
Let $S_j$ denote the part of $(-1)^bs_\lambda$ of power-sum length $j$. Subtract the known pairing with $S_d$ in the fixed point formula before \eqref{sc:matrix}, using the entire series in the first entry. Only $S_{d+1}$ can now contribute to $Q^nT^{d+1}$. At a fixed point $\omega$ of length $d+1$ the specialization used in \eqref{sc:matrix} gives precisely
\[
              \left(\prod_i\omega_i!\right)(-1)^b\chi^\lambda(\omega).
\]
This holds with repeated parts as well, by the Hall pairing. Hence $S_d,S_{d+1}$ are known.

For completeness put $x_i=y_i+t_i$ in two alphabets of size $d$. Supersymmetric Schur factorization gives
\[
 (-1)^b s_\lambda[X-Y]=(-1)^{\binom d2}
               \prod_{i,j}(x_i-y_j)\,s_\alpha(X)s_\beta(Y).
\]
This follows by cancellation of a common letter and the top bidegrees in the skew Schur expansion of the difference. The prefactor has order $d$ in the $t_i$ and each power sum has order at least one. The two known terms therefore give the product and its first $X$-derivatives on the diagonal by division. Taking ratios gives every logarithmic derivative of $s_\alpha$ and determines it up to scalar. This recovers $\alpha$ and then $\beta$.
\end{proof}

\section{Degrees and strict inequalities}\label{sc:degree}

Write $\deg C=\int_C c_1(L_n)^m$ for a component of dimension $m$. Put
\[
   \mathcal L(z^j)=\frac{(j+1)^j}{(j+1)!}\quad(j\ge0),
\]
extended linearly in one variable. Denote by $o_\delta$ the number of distinct permutations of the $d$ entries of $\delta$, including zeros.
\begin{maintheorem}\label{sc:degrees}
The degree of each reduced closure is
\begin{equation}\label{sc:deg}
    \deg C_\delta=\frac{m!}{d!}
               \mathcal L^{\otimes d}\big(\Vd^2 m_\delta\big).
\end{equation}
At fixed $n,d$ the numbers $\deg C_\delta/o_\delta$ increase strictly in dominance order. With $d$ fixed and the size allowed to vary the normalized degrees
\[
  a(v)=\frac{d!\deg C_{\operatorname{sort}(v)}}
                {o_{\operatorname{sort}(v)}(d^2-d+|v|)!},
                \qquad v\in\mathbb N^d,
\]
are moments of a positive measure on $[0,e]^d$. Every finite matrix
$\big(a(v_i+v_j+w)\big)_{ij}$ with distinct $v_i$ and fixed $w\in\mathbb N^d$ is positive definite.
\end{maintheorem}

\begin{proof}
We first compute the degree with lengths included. Write $M_0=(1-q)(1-t)$ and $T_\mu$ for the product of the weights of the cells of $\mu$ with both coordinates starting at zero. Fixed point localization and the modified Macdonald Cauchy formula \cite[\S3]{H2} give
\[
 \sum_{\mu\vdash n}\frac{T_\mu^k}{w_\mu}
       \Ht_\mu[Z]\Ht_\mu[M_0 U]
                 =\nabla_Z^k e_n[ZU].
\]
Here $w_\mu/T_\mu$ is the tangent denominator and $w_\mu$ is the modified norm. The factors are the two Procesi fibres with the Koszul multiplier in the second and the determinant twist $k-1$. Taking the coefficient of $s_\lambda(U)$ and using \eqref{sc:def} gives \eqref{sc:nabla}. Localization is applied to the complex with proper support on the punctual fibre.

At $q=t=1$ nabla is multiplicative. Indeed at $t=1$ the product basis of \S\ref{sc:local} makes this immediate, and \eqref{sc:nabla} gives regularity at $(1,1)$ on the Schur basis by proper support. Haiman's diagonal coinvariant formula gives $\nabla e_h=e_h[(h+1)Z]/(h+1)$ there \cite{H2}. If $E(v)=\sum e_h v^h$, Lagrange inversion gives $\nabla E(v)=E(v\nabla E(v))$. Iterating yields $\nabla^k E(v)=E(v(\nabla^k E(v))^k)$ by applying $\nabla$ to the coefficients of the preceding identity. Thus
\[
      \nabla^k e_h\big|_{q=t=1}=\frac{e_h[(kh+1)Z]}{kh+1}.
\]
At degree $h-1$ in $k$ its coefficient is $h^{h-1}p_1^h/h!$. A hook of size $h$ with arm $a$ equals $(-1)^a e_h$ plus products of at least two positive elementary functions by Pieri. Those products have smaller degree after $\nabla^k$. Giambelli for $\lambda'$ therefore gives the coefficient of $k^{n-d}$ in the signed character at $q=t=1$ as
\[
      p_1^n\det[\mathcal L(z^{A_i+B_j^\circ})]_{i,j=1}^d .
\]
The $S_n$-invariants in $P_n$ give the trivial line. Taking their multiplicity and using the leading coefficient of the Hilbert polynomial gives
\[
    \sum_\delta u_\delta\,\deg C_\delta
          =\frac{m!}{d!}\mathcal L^{\otimes d}
                        \big(\Vd^2 s_\alpha s_\beta\big),
\]
by expanding the determinants. Theorem~\ref{sc:main} and the Schur basis with $\beta=0$ give \eqref{sc:deg}.

For the inequalities, let $W_0$ be the principal Lambert function. By the Stieltjes representation of Kalugin, Jeffrey, Corless and Borwein \cite[Theorem 2.1 and (27)]{Lam},
\[
   \frac{W_0(v)}v=\int_0^e \frac{d\nu(x)}{1+vx}
\]
for a probability measure with positive density on $(0,e)$. In fact the density is $\pi^{-1}\Im W_0(-1/x+i0)$. The Taylor coefficients by Lagrange inversion give $\mathcal L(z^j)=\int x^j\,d\nu(x)$. Thus $a(v)$ is the $v$-moment of $\Vd(x)^2\prod_i d\nu(x_i)$. Integrating a nonzero squared polynomial times $x^w$ proves positive definiteness. For strict dominance apply the strict convexity of the exponential to the dot product of the exponent vector with $(\log x_i)_i$ and average over permutations. A strictly dominated vector is a convex combination of at least two distinct permutations of the larger one. Equality would require a linear equality among the logarithms, a null set. This proves the strict assertion.
\end{proof}

For example the six-point components have degrees $51$ and $10$ in the order of \S\ref{sc:local}. In Figure~\ref{sc:fig} the component of length six has degree $691\,576\,380$. At $d=1$ formula~\eqref{sc:deg} gives $n^{n-2}$ for the entire punctual fibre, the classical intersection number of Ellingsrud and Str{\o}mme \cite{ES}.

\subsection{A limit law for the component degrees}\label{sc:limit}
Fix $d\ge2$, let $g$ grow and put $r=d-1$. Sample a component of the reduced union in Theorem~\ref{sc:main} for $\alpha=(g)$ and $\beta=0$, with probability proportional to its degree. Equivalently take the component containing a uniformly chosen point of a general complementary linear section in a sufficiently high determinant embedding. The sample has a partition $\delta$ of $g$. The following result describes how much of $g$ lies outside the first part.

Use $V_h(x)=\prod_{i<j\le h}(x_i-x_j)$ and
\[
 \mathscr Z_h(a)=\int_{[0,e]^h} V_h(x)^2\prod_{i=1}^h(e-x_i)^a\,d\nu(x_i),
             \qquad \mathscr Z_0(a)=1.
\]
\begin{maintheorem}\label{sc:limlaw}
As $g\to\infty$ with $d$ fixed,
\[
   \sum_{\delta}\deg C_\delta\ \sim\
           \frac{m!}{r!}\mathcal L(z^{g+r})\,\mathscr Z_r(1).
\]
The law of $(\delta_2,\ldots,\delta_d)$ converges in total variation to the following law. Sample $(X_1,\ldots,X_r)$ with density $V_r(x)^2\prod_i(e-x_i)/\mathscr Z_r(1)$ relative to $\nu^{\otimes r}$. Conditionally take independent nonnegative integers $Y_i$ with
\[
       \Pr(Y_i\ge k\mid X)=(X_i/e)^k\quad(k\ge0)
\]
and sort them in decreasing order to obtain $\eta$. For $1\le j\le r$,
\begin{equation}\label{sc:tails}
     \Pr(\eta_j\ge k)\sim
         \binom rj\frac{\mathscr Z_{r-j}(2j+1)}{\mathscr Z_r(1)}
          e^{j(j+1)}
          \left(\frac{\sqrt2}{\pi}\right)^j
          j!\prod_{i=0}^{j-1}i!\,\Gamma(i+5/2)
          \ k^{-j^2-3j/2}.
\end{equation}
\end{maintheorem}

In particular $\delta_1=g-O_{\mathbb P}(1)$. The largest residual part in the limiting law has a finite second moment and infinite third moment.

\begin{proof}
Sum \eqref{sc:deg} over $\delta$. The sum of the monomials is $h_g(x)$, and partial fractions give
\[
   h_g(x)=\sum_{i=1}^d
        \frac{x_i^{g+d-1}}{\prod_{k\ne i}(x_i-x_k)} .
\]
One Vandermonde factor cancels the denominators. By symmetry the sum of the degrees is
\[
     \frac{m!}{r!}\int t^{g+r}
          V_r(x)^2\prod_i(t-x_i)\,d\nu^{\otimes r}(x)\,d\nu(t).
\]
The probability measure proportional to $t^{g+r}d\nu(t)$ tends weakly to the point mass at $e$, since $e$ is the upper endpoint of the support. This proves the asymptotic.

For a fixed $\eta$ of length at most $r$, the partition $(g-|\eta|,\eta)$ has a unique largest part for large $g$. Select its variable in \eqref{sc:deg}. The same argument, using
$\mathcal L(z^{g-|\eta|})/\mathcal L(z^{g+r})\to e^{-r-|\eta|}$, gives limiting probability
\[
    \frac1{\mathscr Z_r(1)}
     \int V_r(x)^2\prod_i (e-x_i)(1-x_i/e)\,
                      m_\eta(x/e)\,d\nu^{\otimes r}(x).
\]
This is the probability of the stated sorted sample. Since the limiting masses sum to one, pointwise convergence gives total variation convergence.

For the tail, first require $Y_i\ge k$ at $j$ specified indices. The integral acquires the factors $(x_i/e)^k$ there. Put $x_i=e(1-t_i/k)$ at those indices. The expansion of $w e^w$ at $w=-1$ in the density for $\nu$ gives
\[
     \frac{d\nu}{dx}(e(1-s))\sim\frac{\sqrt{2s}}\pi
                 \qquad(s\downarrow0).
\]
Each selected index therefore contributes
$k^{-5/2}(\sqrt2\,e^2/\pi)t_i^{3/2}e^{-t_i}\,dt_i$ to leading order. The mutual squared differences give $(e/k)^{j(j-1)}V_j(t)^2$, and the cross differences give the additional power $2j$ at the remaining indices. The density divided by $\sqrt{s}$ is bounded on $0<s<1$ and $(1-t_i/k)^k\le e^{-t_i}$ on the integration range, so dominated convergence applies. The remaining integral in the $t_i$ is
\[
 \int_{\mathbb R_+^j}V_j(t)^2\prod_i t_i^{3/2}e^{-t_i}\,dt_i
       =j!\det[\Gamma(a+b+5/2)]_{a,b=0}^{j-1}
       =j!\prod_{i=0}^{j-1}i!\Gamma(i+5/2).
\]
For the last equality factor $\Gamma(a+5/2)$ from each row and use the monic rising factorials in the columns. Intersections of distinct $j$-index events involve more indices and have strictly smaller order. This proves \eqref{sc:tails}.
\end{proof}

\section{Growing diagrams on both sides of the square}\label{sc:general}
There is a different limit if we weight each component by the degree it contributes to the sheaf. The number of large parts is determined by the two diagrams. Even when there is just one large part, the smaller parts can have infinite variance.

Fix $d$ and let $g\to\infty$. Pass to any sequence with
\[
 \alpha/g\to a,\qquad \beta/g\to c,\qquad
 p=\ell(a),\quad q=\ell(c),\quad k=\max(p,q),\quad r=d-k.
\]
Here lengths count strictly positive coordinates of the limiting vectors. In this section $q$ is an integer. Write $\alpha=(A,\gamma)$, $\beta=(B,\theta)$, with $A,B$ the first $p,q$ parts respectively. Thus $h=|\gamma|+|\theta|=o(g)$. There is no spacing condition on the large parts. Use $\sigma$ for the distribution of $x/e$ when $x$ has law $\nu$, and put
\begin{align*}
 D_g&=s_A(1^k)s_B(1^k),&
 H_g(y)&=\frac{s_\gamma(1^{k-p},y)s_\theta(1^{k-q},y)}
                         {\prod_{i=1}^r(1-y_i)^{p+q}},\\
 d\mu(y)&=V_r(y)^2\prod_{i=1}^r(1-y_i)^{2k}\,d\sigma^{\otimes r}(y),&
 B_g&=\int H_g(y)\,d\mu(y).
\end{align*}
In $s_\gamma(1^{k-p},y)$ the alphabet consists of $k-p$ ones followed by the $r$ variables. Define a random vector $R_g\in\mathbb N^r$ by
\begin{equation}\label{sc:reslaw}
   \Pr(R_g=v)=\frac{[y^v]H_g(y)}{B_g}\int y^v\,d\mu(y).
\end{equation}
For the large parts take independent Haar unitary matrices $U,W$ of size $k$. Pad $a,c$ to $k$ entries, write $D(a)$ for a diagonal matrix and set
\[
 Z=\operatorname{diag}\big(U D(a)U^*+W D(c)W^*\big),\qquad
 J(z)=\int_{\mathbb R_+^k} V_k(t)^2\prod_{i=1}^k t_i^{1/2}e^{-z_i t_i}\,dt_i .
\]
Here $\operatorname{diag}$ takes the vector of diagonal entries. At least one of $D(a),D(c)$ is positive definite, so $Z_i$ are uniformly bounded away from zero. Let $Z^*$ have the law of $Z$ weighted by $J(Z)/\mathbb E J(Z)$. A down arrow sorts a vector in decreasing order.

\begin{maintheorem}\label{sc:many}
Sample $\delta$ with probability proportional to the generic length in \eqref{sc:formula} times $\deg C_\delta$. Then
\[
  (\delta_1,\ldots,\delta_k)/g\ \Longrightarrow\ (Z^*)^\downarrow,
  \qquad
  d_{\rm TV}\big(\operatorname{Law}(\delta_{k+1},\ldots,\delta_d),
                   \operatorname{Law}(R_g^\downarrow)\big)\longrightarrow0 ,
\]
where $\operatorname{Law}$ denotes probability law. The two conclusions hold jointly with independence in the following sense. For each fixed continuous test function on $[0,1]^k$ and any sequence of tests bounded by one on the remaining parts, the expectation of the product differs by $o(1)$ from the product of the expectations under the two displayed laws. Also
\begin{equation}\label{sc:manydeg}
 \deg\EE_\lambda\sim
 \frac{m!\,e^m D_g B_g}{k!\,r!}
           \left(\frac{e\sqrt 2}{\pi}\right)^k
          g^{-k^2-k/2}\,\mathbb E J(Z).
\end{equation}
If the two smaller diagrams $\gamma,\theta$ are fixed, the limiting residual partition $\eta=R_g^\downarrow$ satisfies, for $1\le j\le r$ and some $0<C_j<\infty$,
\begin{equation}\label{sc:univtail}
              \Pr(\eta_j\ge l)\sim C_j l^{-j^2-j(1/2+|p-q|)} .
\end{equation}
\end{maintheorem}

Keep the smaller diagrams fixed. With one large row on the right and no growing column below, the exponent for the second part is $5/2$ as in Theorem~\ref{sc:limlaw}. With one large row and one large column it is $3/2$, so the limiting second part has finite mean and infinite variance. When $k=d$ there are no residual coordinates, and $H_g$ is the constant given by the two Schur evaluations at ones.

\subsection{Splitting the tableau weights}
For a vector $t$ write $e^{-t/g}$ coordinatewise. Write $Z_a=\operatorname{diag}(U D(a)U^*)$ and
\[
 H_{\alpha}(y)=s_\gamma(1^{k-p},y)\prod_j(1-y_j)^{-p}.
\]
We need a uniform coefficient estimate, since the smaller diagrams themselves may grow.
\begin{lemma}\label{sc:split}
Coefficientwise in $y$,
\[
       s_\alpha(1^k,y)\ \le\ s_A(1^k)H_\alpha(y).
\]
For $|v|\le L_g$ with any $L_g=o(g)$ and $t$ in compact subsets of $[0,\infty)^k$,
\[
 [y^v]s_\alpha(e^{-t/g},y)
 =s_A(1^k)[y^v]H_\alpha(y)
           \big(\mathbb E e^{-t\cdot Z_a}+o(1)\big)
\]
uniformly. The analogous statements hold for $\beta$.
\end{lemma}

\begin{proof}
Expand by the first $k$ letters and write the diagram on these letters as $(\omega,\tau)$, with $\omega\subseteq A$ and $\tau\subseteq\gamma$ of length at most $k-p$. The remaining skew diagram contributes at most $s_{A/\omega}(y)s_{\gamma/\tau}(y)$ coefficientwise, by forgetting the inequalities between the two pieces. For $|A|-|\omega|\le L_g$ these pieces are separated for large $g$ since $A_p$ grows linearly when $p>0$. The Weyl dimension formula gives
\[
 \frac{s_{(\omega,\tau)}(1^k)}{s_A(1^k)}
  =\frac{s_\omega(1^p)}{s_A(1^p)}s_\tau(1^{k-p})
       \prod_{i\le p<j\le k}
        \frac{\omega_i-\tau_{j-p}+j-i}{A_i+j-i}.
\]
The product is at most one, and is $1+o(1)$ uniformly in the indicated range. In this range every such pair gives a partition. Moreover
\[
 \sum_{\omega\subseteq A}
      \frac{s_\omega(1^p)}{s_A(1^p)}s_{A/\omega}(y)
        \ \le\ \prod_j(1-y_j)^{-p}
\]
coefficientwise, with equality in degrees at most $A_p$ if $p>0$. Indeed the coefficient of $s_\zeta(y)$ on the left is the fraction of the dimension of
$V_A\otimes V_\zeta^*$ accounted for by polynomial summands, times $s_\zeta(1^p)$, by tensor adjunction for $\GL_p$. Here $V_\xi$ denotes the irreducible polynomial representation indexed by $\xi$. Terms of length greater than $p$ vanish. For $|\zeta|\le A_p$ every summand is polynomial, by factoring off $\det^{A_p}$. Now apply Cauchy's identity. The $\tau$ sum gives $s_\gamma(1^{k-p},y)$ by branching. Empty blocks contribute one.

Finally for a partition $F$ of length at most $k$ set $\varrho=(k-1,\ldots,0)$ and $\Phi(b,t)=\mathbb E\exp(-t\cdot\operatorname{diag}(U D(b)U^*))$. The Harish-Chandra--Itzykson--Zuber integral \cite[(1.3)]{Mc} and the alternant formula give
\[
  \frac{s_F(e^{-t/g})}{s_F(1^k)}
             =\frac{\Phi((F+\varrho)/g,t)}{\Phi(\varrho/g,t)}.
\]
This extends by continuity to coincident coordinates. With $F=(\omega,\tau)$ the ratio tends uniformly to $\Phi(a,t)$ in the indicated range, since $F/g\to a$ uniformly. All coefficients used in the branching sums are nonnegative, proving the lemma.
\end{proof}

\subsection{Control near the endpoint}
Give $(v,y)$ the joint distribution with masses and densities
\[
             B_g^{-1} [y^v]H_g(y)\ y^v\,d\mu(y).
\]
We shall use
\begin{equation}\label{sc:tight}
            \mathbb E\left(|v|+\sum_i(1-y_i)^{-1}\right)
                                  \le C_d(1+h).
\end{equation}
Expand the numerator of $H_g$ into monomials $y^w$, with $|w|\le h$. Conditional on this choice and $y$, each $v_i-w_i$ is the sum of $p+q$ independent geometric variables with survival probabilities $y_i^l$. Thus it suffices to bound the inverse gaps. Given all other coordinates and $w$, the law of $y_i$ is proportional to
\[
                 y_i^{w_i}(1-y_i)^{2k-p-q}P(y_i)^2\,d\sigma(y_i)
\]
for a polynomial of degree at most $r-1$. The density of $\sigma$ is comparable on $(0,1)$ to $(1-y)^{1/2}$. At one this follows from the expansion in \S\ref{sc:limit}. At zero the imaginary part of $W_0$ on the upper bank tends to $\pi$, as is seen by writing $W_0=-v\cot v+iv$ with $0<v<\pi$ on the cut.

For $a_0=2k-p-q+1/2$ and $s=w_i$, the ratio of the integrals against $y^s(1-y)^{a_0-1}$ and $y^s(1-y)^{a_0}$ with the same square $P^2$ is $O_d(s+1)$. Indeed put $t=(s+1)(1-y)$. After removing the factor $s+1$ the ratio is a quotient of two quadratic forms on polynomials of bounded degree. Their matrices converge to the positive definite moment matrices for $t^{a_0-1}e^{-t}$ and $t^{a_0}e^{-t}$ by dominated convergence. For bounded integer $s$ each denominator is positive definite as well. This proves \eqref{sc:tight}.

\subsection{Proof of Theorem~\ref{sc:many}}
Divide the total degree by $m!e^m/d!$. By Theorems~\ref{sc:main} and \ref{sc:degrees} the result is
\[
 \int_{[0,1]^d} V_d(z)^2\,s_\alpha(z)s_\beta(z)\,d\sigma^{\otimes d}(z).
\]
Selecting a monomial with its contribution to this integral and sorting its exponents gives the law of $\delta$. By symmetry restrict to the sector where the first $k$ variables $x$ are at least the last $r$ variables $y$, multiplying by $\binom dk$. Within each group retain every ordering. Denote the exponents by $(u,v)$ in these two groups. Put $x_i=e^{-t_i/g}$.

We show that after division of the sector integral by
\begin{equation}\label{sc:scale}
          D_g B_g (e\sqrt2/\pi)^k g^{-k^2-k/2}
\end{equation}
the measure of $v$ tested against $e^{-s\cdot u/g}$ differs in sum of absolute values by $o(1)$ from
\begin{equation}\label{sc:target}
    \Pr(R_g=v)\int_{\mathbb R_+^k}
        V_k(t)^2\prod_i t_i^{1/2}\,\mathbb E e^{-(t+s)\cdot Z}\,dt ,
                    \qquad s\in[0,\infty)^k .
\end{equation}
The exponential test replaces $t$ by $t+s$ in the Schur polynomials alone. On bounded $t$ the measure $V_k(x)^2d\sigma^{\otimes k}(x)$ divided by the last two factors of \eqref{sc:scale} tends to $V_k(t)^2\prod_i t_i^{1/2}dt$ with uniformly vanishing relative error off its zeros. This follows from the endpoint expansion and the mean value theorem. For $|v|\le\sqrt{g(1+h)}$, Lemma~\ref{sc:split} applied to both factors gives the Laplace transform in \eqref{sc:target} with a uniform $o(1)$ error. The remaining $v$ have total contribution $o(1)$ on bounded $t$ by the coefficient bound and \eqref{sc:tight}. The cross differences, divided by $\prod_j(1-y_j)^{2k}$ and set to zero outside the sector, are
\[
           \prod_{i,j}\left(1-\frac{1-x_i}{1-y_j}\right)_+^2 .
\]
This factor lies in $[0,1]$ and its expected deficit from one for bounded $t$ is $O((1+h)/g)$ by \eqref{sc:tight}.

For unbounded $t$, split each monomial into two square roots. One is at most $\exp(-c_0\sum_i t_i)$ for a fixed $c_0>0$ on this sector, since its exponent is dominated by $\alpha+\beta$ before halving and $(\alpha_k+\beta_k)/g$ has positive limit. For the other square root set $x=1$ and apply Lemma~\ref{sc:split}. Thus the product of Schur polynomials is bounded by
\[
           e^{-c_0\sum_i t_i}D_g H_g(\sqrt y).
\]
The integral of $H_g(\sqrt y)$ against $\mu$ is at most a constant times $B_g$. To see this put $y_j=w_j^2$ and use $|w_i^2-w_j^2|\le 2|w_i-w_j|$, $1-w_j^2\le2(1-w_j)$ and the density comparison above. Also $|x_i-x_j|\le |t_i-t_j|/g$ and $d\sigma(x_i)\le C g^{-3/2} t_i^{1/2}dt_i$ in these variables. This gives an integrable bound after \eqref{sc:scale} and proves \eqref{sc:target}.

Taking $s=0$ gives \eqref{sc:manydeg}. The integral in \eqref{sc:target} equals $\mathbb E[J(Z)e^{-s\cdot Z}]$. Linear combinations of the exponential tests approximate all continuous tests on the cube by Stone--Weierstrass. Finally $\min_i u_i/g$ stays above a fixed positive constant with probability tending to one, whereas $|v|/g$ tends to zero by \eqref{sc:tight} and the total variation estimate. Sorting therefore gives the two assertions about the sampled partition.

For the last assertion fix $\gamma,\theta$. In the mixture used for \eqref{sc:tight} the shifts $w_i$ are now bounded. Given $y$, the probability that a sum of $p+q$ geometric variables with parameter $y_i$ is at least $L$ is
\[
         y_i^L\sum_{b=0}^{p+q-1}\binom{L+b-1}{b}(1-y_i)^b\qquad(L\ge1).
\]
This follows by counting failures before the $L$th success in Bernoulli trials of success probability $y_i$. For $L=l-w_i$ and $y_i=1-t_i/l$ it tends to $e^{-t_i}\sum_{b=0}^{p+q-1}t_i^b/b!$ and is bounded by a polynomial times $e^{-t_i/2}$ for large $l$. At each of $j$ specified indices the density and differential now give $l^{-3/2-(2k-p-q)}$, and their squared differences give $l^{-j(j-1)}$. As in \S\ref{sc:limit}, dominated convergence gives a finite positive leading constant for each choice and overlaps have smaller order. Since $2k-p-q=|p-q|$, this proves \eqref{sc:univtail}.

Explicitly let $b_0=|p-q|$ and let $P_g(y)$ be the numerator in $H_g(y)$. Define
\[
 B^{(j)}=\int P_g(1^j,y)\,V_{r-j}(y)^2\prod_{i=1}^{r-j}(1-y_i)^{b_0+2j}
                      \,d\sigma^{\otimes(r-j)}(y).
\]
The same determinant expansion as in \S\ref{sc:limit} gives
\[
 C_j=\binom rj\frac{B^{(j)}}{B_g}\left(\frac{e\sqrt2}{\pi}\right)^j j!
      \det\left[\sum_{b=0}^{p+q-1}\frac{\Gamma(i+l+b+b_0+3/2)}{b!}
                                  \right]_{i,l=0}^{j-1}.
\]
Indeed each selected variable contributes the density $t^{b_0+1/2}e^{-t}\sum_{b=0}^{p+q-1}t^b/b!$ up to its scalar factor. The cross differences give the extra power $2j$ in $B^{(j)}$.\hfill$\square$

\subsection{A second growing scale}
Suppose $r>0$ and the remaining diagrams are rectangles
$\gamma=(u^{d-p})$, $\theta=(v^{d-q})$ with $l=u+v\to\infty$ and $l=o(g)$. Write $\Gamma(a,1)$ for a gamma law of shape $a$ and rate one.
\begin{corollary}\label{sc:secondscale}
Independently of the limiting first $k$ parts in Theorem~\ref{sc:many}, the last $r$ parts divided by $l$ converge jointly to
\[
          \left((1+G_i/T_i)_{i=1}^r\right)^\downarrow ,
\]
where the $G_i$ are independent $\Gamma(p+q,1)$ variables, independent of $T$, and the density of $T$ on $\mathbb R_+^r$ is proportional to
\[
          V_r(t)^2\prod_i t_i^{|p-q|+1/2}e^{-t_i}.
\]
In particular for $d=2$ and $p=q=1$ the limit for the second part is one plus a beta prime variable of parameters $2,3/2$.
\end{corollary}
\begin{proof}
Here $P_g(y)=\prod y_i^l$. In the law of $y$ from \eqref{sc:tight} set $t_i=l(1-y_i)$. The endpoint expansion and $(1-t_i/l)^l\le e^{-t_i}$ give the displayed limit by dominated convergence. Conditional on $y$ the $i$th coordinate of $R_g$ is $l$ plus the sum of $p+q$ independent geometric variables. Such a summand divided by $l$ has survival probability $(1-t_i/l)^{\lceil ls\rceil}$ at $s>0$, which tends to $e^{-t_i s}$. Conditional independence gives the claimed gamma variables, and the joint assertion follows by Theorem~\ref{sc:many}.
\end{proof}

\section*{From multiplicities to annihilators}
A generic length counts the whole module at the generic point of a component. It does not determine how the transverse parameters act. To test this action we let residual points move independently, compute their permutation traces and then let them return to the origin.
\section{The generic fibre}
Let $H_n=\Hilb^n(\C^2)$ and let $P_n$ be the Procesi bundle in its algebra normalization. Write $S_n=\C[u_1,v_1,\ldots,u_n,v_n]$ for the ordered coordinate ring and $[\lambda]$ for the irreducible $\Sn_n$-module indexed by $\lambda\vdash n$. Under the inverse of $\mathbf R\Gamma(P_n^*\otimes-)$ the simple $\C_0\otimes[\lambda]$ goes to
\[
        \KK_\lambda=\Hom_{\Sn_n}([\lambda],P_n\tL_{S_n}\C_0).
\]
Let $d$ be the Durfee size of $\lambda$. Use the diagrams
$\alpha_i=\lambda_i-d$ and $\beta_i=\lambda'_i-d$ for $1\le i\le d$ and set
\[
      b=\binom d2+|\beta|,\qquad g=n-d^2,\qquad
      \EE_\lambda=\HH^{-b}(\KK_\lambda).
\]
We use the concentration and cycle theorems of Proposition~\ref{sc:mc} and Theorem~\ref{sc:main}. The former gives $\KK_\lambda=\EE_\lambda[b]$ with $\EE_\lambda$ Cohen--Macaulay of pure dimension $n-d$. We recall the latter with its indexing.

For $\delta\vdash g$ of length at most $d$, pad with zeros and let $C_\delta$ denote the reduced closure of the punctual stratum with Hilbert function $h_j=j+1$ for $0\le j<d$ and subsequent drops of one at $2d-i+\delta_i$, $1\le i\le d$. Set
\[
   m_\delta=[z^\delta]s_\alpha(z)s_\beta(z),
             \qquad Z_\lambda=\bigcup_{m_\delta>0} C_\delta
             \quad\text{with its reduced structure}.
\]
Here $z$ has $d$ letters. The cycle theorem gives length $m_\delta$ at the generic point $\eta_\delta$, and these are all the components with nonzero length.

\begin{maintheorem}\label{rs:rad}
For every $\lambda$ one has
\[
     \Ann_{\OO_{H_n}}\EE_\lambda=\cI_{Z_\lambda},
       \qquad
     (\EE_\lambda)_{\eta_\delta}\simeq
                 \kappa(\eta_\delta)^{\,m_\delta}.
\]
Thus $\EE_\lambda$ is a maximal Cohen--Macaulay module on the reduced union, locally free on its smooth locus. In the filtration by the maximal ideal of $\OO_{H_n,\eta_\delta}$ the Hilbert series is the constant $m_\delta$.
\end{maintheorem}

For instance $\lambda=(5,4,3,2,1)$ gives $\alpha=\beta=(2,1,0)$ and $m_{(3,2,1)}=6$. All six dimensions survive in the fibre. More generally, for $\ell(\lambda)=d$ the ranks are Kostka numbers. One further consequence is the full derived fibre at a smooth point $p$ of $Z_\lambda$ on $C_\delta$,
\begin{equation}\label{rs:derived}
    \dim\HH^{-b-i}(\KK_\lambda\tL\kappa(p))
                         =m_\delta\binom{n+d}{i}.
\end{equation}
Indeed the embedding there is regular of codimension $n+d$.

The difficulty is that a length counts all powers of the maximal ideal. We pass to a larger scheme, retaining the first coordinates of the extra ordered points as variables. Over their polynomial ring the module has generators in one degree. This allows us to separate the choices of branches even when some of the extra points coincide. By choosing many points on each branch we make every symmetric polynomial of a prescribed range of positive degrees vanish while retaining the chosen germ at the origin. The range can be increased with the order to which the branches are deformed.

\section{The rectangular trace}\label{rs:trace}
Fix $M\ge d$ with $N=dM\ge n$. Put $R=N-n$, $u=M-d$ and write $[z^u]$ for $[z_1^u\cdots z_d^u]$. Let $\tau\vdash R$ have parts $r_1,\ldots,r_c$. For plethystic alphabets $U,X$ set
\[
 T_{\lambda,\tau}(q)=(-1)^b
   \left\langle [s_\lambda(U)]\,
     \Ht_{(M^d)}[(1-q)^2U+X;q,q],p_\tau(X)\right\rangle_X .
\]
The pairing is the Hall product. With $(q)_h=\prod_{i=1}^h(1-q^i)$, put
\[
       D(q)=\prod_{j=0}^{d-1}(q)_{j+1}(q)_{M-j},\qquad
       e=M\binom d2+d^2+|\beta|-\binom{d+2}3 .
\]
\begin{maintheorem}\label{rs:rect}
For every such $M,\lambda,\tau$,
\begin{equation}\label{rs:traceformula}
 \frac{\prod_{j=1}^c(1-q^{r_j})}{D(q)}T_{\lambda,\tau}(q)
          = q^e [z^u]s_\alpha(z)s_\beta(z)p_\tau(z).
\end{equation}
More generally, let $T_{\lambda,\tau}(q,t)$ use $\Ht_{(M^d)}[(1-q)(1-t)U+X;q,t]$ in the definition of the signed trace. For independent $q,t$,
\begin{equation}\label{rs:independent}
 \frac{\prod_j(1-q^{r_j})\, T_{\lambda,\tau}(q,t)}
      {t^{|\beta|} T_{(M^d),\varnothing}(q,t)}
   =[P_{(u^d)}(\,\cdot\,;q,q/t)]\,s_\alpha s_\beta p_\tau .
\end{equation}
The brackets on the right extract a coefficient in the monic Macdonald basis, with the empty diagram at $u=0$.
\end{maintheorem}
The leading coefficient at $q=1$ gives the rectangular calculation of \S\ref{sc:jack}. Here we need the single power of $q$ in the whole quotient.

\subsection{Shifting the finite scalar product}
Let $(a;q)_k=\prod_{i=0}^{k-1}(1-aq^i)$. For $v=q^k$, $k\ge1$, write
\[
 W_v(z)=\prod_{i\ne j}(z_i/z_j;q)_k,\qquad
 I_v(B)=\frac{\CT B W_v}{\CT W_v}.
\]
For a symmetric Laurent polynomial $B$ this normalized functional continues rationally in $v$. Indeed after multiplication by a power of $z_1\cdots z_d$ it extracts the coefficient of the corresponding rectangle in the monic Macdonald basis of parameters $q,v$ by finite orthogonality \cite[Ch.~VI]{Mac}. At $v=1$ the functional is ordinary constant term. This follows also from the finite scalar product on the unit torus for $0<q,v<1$, where each quotient $(z_i/z_j;q)_\infty/(v z_i/z_j;q)_\infty$ stays bounded as $v\uparrow1$ and tends to one almost everywhere.

For homogeneous $B$ of degree $N$, standard Macdonald orthogonality gives
\[
  \langle J_{(M^d)},B\rangle_{q,v}
     =\prod_{j=0}^{d-1}(qv^j;q)_M\,
           I_v\big((z_1\cdots z_d)^{-M}B(z)\big).
\]
In fact monic polynomials of length greater than $d$ vanish on $d$ letters, the rectangle specializes to $(z_1\cdots z_d)^M$, and the prefactor is $c'_{(M^d)}$.

First replace the second parameter of $\Ht$ by $v^{-1}$ and the slot multiplier $(1-q)^2$ by $(1-q)(1-v^{-1})$. Use
$\Ht_\rho[Y;q,v^{-1}]=v^{-n(\rho)}J_\rho[Y/(1-v);q,v]$, where $n(\rho)=\sum_i(i-1)\rho_i$. Moving multipliers through the power-sum pairing, the resulting trace times $\prod_j(1-q^{r_j})$ is
\[
       (-1)^b v^{-M\binom d2}
       \big\langle J_{(M^d)},s_\lambda[(1-v^{-1})Z]\,p_\tau(Z)
               \big\rangle_{q,v}.
\]
Indeed the Macdonald scalar product already inserts $(1-q^i)/(1-v^i)$ on each $p_i$. On $d$ letters the supersymmetric factorization gives
\[
 s_\lambda[Z-v^{-1}Z]=
 (-v^{-1})^{d^2+|\beta|}(z_1\cdots z_d)^d
     (1-v)^d\prod_{i\ne j}(1-vz_i/z_j)\,s_\alpha(z)s_\beta(z).
\]
To recall the factorization, $s_\lambda[X-Y]$ vanishes if one letter cancels in the two lists of length $d$, by the skew Schur expansion. Division by $\prod_{i,j}(x_i-y_j)$ leaves bidegree $(|\alpha|,|\beta|)$ by that expansion. The top $X$-degree identifies the quotient as $(-1)^{|\beta|}s_\alpha(X)s_\beta(Y)$.

Multiplication by the off-diagonal product changes $W_v$ to $W_{qv}$. Its normalizing ratio is
\begin{equation}\label{rs:qdyson}
 \frac{\CT W_{qv}}{\CT W_v}
  = \prod_{i=1}^d
       \frac{(1-q^i v^d)(1-v^i)}{(1-v)(1-(qv)^i)}.
\end{equation}
For $v=q^k$ the $q$-Dyson identity \cite{ZB} gives
$\CT W_v=d!(q)_{kd}/((q)_k^d[d]_v!)$, where $[d]_v!=\prod_{i=1}^d(1-v^i)/(1-v)$. Indeed the Dyson product differs from $W_v$ by a product of $(1-vz_j/z_i)/(1-z_j/z_i)$ over $i<j$. Summing this factor over permutations cancels all diagonal poles and gives the constant $[d]_v!$, by taking successive ratios of variables to zero. Division gives \eqref{rs:qdyson}, and rationality gives the shift for general parameters.

\subsection{The two parameters}
Set $v=t^{-1}$. Apart from the scalar factors the resulting expression is
\[
       I_{qv}\big((z_1\cdots z_d)^{-u}s_\alpha s_\beta p_\tau\big).
\]
For the reference trace of $(M^d)$ this functional is applied to $1$, since the diagram on the right is $(u^d)$ and the bottom diagram is empty. Taking the ratio cancels all prefactors except $t^{|\beta|}$, the sign being cancelled by $(-1)^b$. This proves \eqref{rs:independent}. Extraction on $d$ letters agrees with extraction in the full ring by stability. In particular exchanging the two outer diagrams changes the signed trace only by the indicated power of $t$.

\subsection{Equal parameters}
Now take $v\to q^{-1}$. The normalized functional $I_{qv}$ takes the ordinary constant term of $(z_1\cdots z_d)^{-u}s_\alpha s_\beta p_\tau$. In \eqref{rs:qdyson} the factor $1-q^dv^d$ cancels the denominator at $i=d$, and the other $d-1$ denominators $1-(qv)^i$ cancel the factors with equal indices in $\prod_{j=0}^{d-1}\prod_{i=1}^M(1-q^iv^j)$. Including $(1-v)^d$, the products left are
\[
       \prod_{j=0}^{d-1}(q)_{M-j}
          \prod_{j=1}^{d}\prod_{i=1}^j(1-q^{-i}).
\]
The second product contributes the sign $(-1)^{\binom{d+1}2}$ and the power $q^{-\binom{d+2}3}$ when converted to positive exponents. Combining the remaining prefactors gives \eqref{rs:traceformula}. Polynomiality of $\Ht$ \cite{H1} justifies this specialization of the original trace.

\section{Separating the ordered points}\label{rs:partial}
Choose distinct complex numbers $c_i$ for $1\le i\le d$. Use variables $x,y$ on the plane and let
\[
 F=\prod_i(y-c_i x),\qquad
 L_i=\prod_{j\ne i}\frac{y-c_j x}{c_i-c_j}.
\]
Consider the family of pairs
\begin{equation}\label{rs:slice}
 f=F+f_{<d},\qquad
 G=G_{<d}+\sum_{i=1}^d L_i\sum_{h=d}^M v_{ih}x^{h-d+1},
                   \qquad v_{iM}=1 .
\end{equation}
The coefficients of the two parts of degree below $d$ and the $v_{ih}$ with $h<M$ are the coordinates on an affine space $B$ of dimension $N+d$. The top forms have no common factor. The quotient by the two equations is free over the base of rank $N$, by the degree filtration and the regular sequence of top forms. Give each coefficient at degree $h$ weight $d-h$ or $M-h$ according to its equation. The product of $1-q^w$ over these weights is $D(q)$.

Pull the Procesi algebra $P_N$ back to this family, take the Koszul complex on the first $n$ ordered pairs and take the $[\lambda]$ multiplicity under permutations of those $n$ slots. Write $\mathcal K$ for the resulting complex. The last $R$ pairs still act. Denote their coordinates by $t_j,y_j$ and set $A=\C[t_1,\ldots,t_R]$. The variables $t_j$ have weight one.

For an assignment $\omega:[R]\to[d]$ set $s_i=|\omega^{-1}(i)|$ and $\delta_i=u-s_i$. Write $m_\omega=[z^\delta]s_\alpha s_\beta$, zero if any $\delta_i<0$. For nonnegative $\delta_i$ define the graph $\Gamma_\omega$ over $\Spec A$ by
\begin{equation}\label{rs:graph}
 \begin{gathered}
       f_{<d}=G_{<d}=0,\qquad y_j=c_{\omega(j)}t_j,\\
      G(x,c_i x)=x^{M-s_i}\prod_{\omega(j)=i}(x-t_j).
 \end{gathered}
\end{equation}
These are graphs in the product of $B$ and the space of ordered residual points. We state the result for the module including both sets of coordinate actions. A generator of $A(-e)$ has weight $e$.

\begin{maintheorem}\label{rs:split}
The complex $\mathcal K$ has cohomology only in degree $-b$, and on the indicated product
\[
            \cM:=\HH^{-b}(\mathcal K)
           \simeq\bigoplus_{\omega:\,m_\omega>0}
                      \OO_{\Gamma_\omega}(-e)^{\,m_\omega}.
\]
The residual symmetric group permutes assignments, acting trivially on the multiplicity space of each assignment under its stabilizer.
\end{maintheorem}

\subsection{Support and freeness}
We first establish freeness without identifying the action of the coefficient ring. We use the partial support assertion of Proposition~\ref{sc:mc}. Every scheme in the support has an origin factor containing a length-$n$ subscheme whose ideal lies in $(x,y)^d$. Consequently the two low parts in \eqref{rs:slice} vanish on the support. Since the first $n$ ordered pairs are zero there, the unordered residual cycle is obtained by removing $n$ copies of the origin. On each line $G(x,c_i x)$ is monic of degree $M$ and divisible by $x^d$. Nonzero roots, with multiplicities, are the residual points on that line. Any remaining residual slots at zero can be distributed among the unused roots above the mandatory $d$ per line, since there are $du\ge R$ slots available. This puts the set-theoretic support in the union of the graphs. In particular the cohomology is finite over $A$, even in the presence of nilpotents, and supported in codimension at least $n+d$ on $B$.

\begin{lemma}\label{rs:free}
The only possible cohomology is $\cM$, which is graded free over $A$. Its generator space $W=\cM/(t_1,\ldots,t_R)\cM$ is concentrated in weight $e$, with character
\begin{equation}\label{rs:gen}
                 \tr(\tau\mid W)=[z^u]s_\alpha s_\beta p_\tau .
\end{equation}
\end{lemma}
\begin{proof}
At the origin of $B$ all the ordered coordinates act nilpotently on the Procesi fibre. Adding the residual Koszul equations preserves the highest nonzero cohomological degree of the fibre complex. For one equation the cokernel on top cohomology is nonzero by nilpotence. With all equations imposed, the fibre is a sum with multiplicities of derived fibres of $\KK_\nu$ on $H_N$ for $\nu\supseteq\lambda$ by branching. Concentration in Theorem~\ref{sc:main} bounds their degrees above by $-b(\nu)\le-b$, since $b$ counts boxes below the diagonal. Derived pullback preserves the upper bound. Thus $\mathcal K$ is in degrees at most $-b$ by derived Nakayama and the strictly positive weights of $B$.

The same argument applies to $\lambda'$. The multiplication pairing on $P_N$ identifies its dual with a line twist and the sign twist of $P_N$ \cite{H1}. The determinant of the $2n$ equations is trivial on $\Sn_n$. Hence the dual of $\mathcal K$ is, up to twists, the complex for $\lambda'$ shifted by $[-2n]$. Dualizing back, the Ext bound in codimension $n+d$ gives a lower degree bound $n+d+b(\lambda')-2n=-b$. This proves concentration. Duality also shows that $\cM$ is Cohen--Macaulay of dimension $R$ if nonzero. The $t_j$ are a system of parameters by finiteness. They form a regular sequence on the module via the finite ordered algebra over $B$. More explicitly, dimension and depth at the graded maximal ideal are unchanged on passing to this finite algebra, as the radical of the extended maximal ideal is the graded maximal ideal. Lifting a homogeneous basis of $W$ now gives a free basis over $A$ by graded Nakayama and the Hilbert series.

At the homogeneous pair the graded Procesi character is $\Ht_{(M^d)}[X;q,q]$. Indeed the coprime top forms of the two degrees form a connected open set, and graded ranks are constant there. Use $(y^d,x^M)$ and Haiman's fibre theorem \cite{H1}. Taking the Koszul Euler trace and using concentration gives $T_{\lambda,\tau}(q)/D(q)$ as the trace series of $\cM$. For this calculation each cycle of length $h$ in the first $n$ slots contributes $(1-q^h)^2$, and the numerator of a graded bundle on $B$ is its fibre character at the origin by the coordinate Koszul resolution. Passing to $W$ multiplies the series by $\prod_j(1-q^{r_j})$. Apply Theorem~\ref{rs:rect}.
\end{proof}

\subsection{Divisibility for an individual ordered point}\label{rs:div}
The following argument also works for a homogeneous deformation of \eqref{rs:slice} over $\C[\eps]/(\eps^L)$ with $\deg\eps=-1$, provided it reduces to that family and the quotient algebra stays flat of rank $N$. We use polynomial deformations with nilpotent parameter. The complex pulls back from $H_N$ and consists of bundles. Filtration by powers of $\eps$ gives concentration by Lemma~\ref{rs:free}, and lifting the homogeneous generators shows that the module is free over $A[\eps]/(\eps^L)$ with the same generator degrees. Indeed the associated graded consists of $L$ shifted copies of the old module. The generators can be lifted equivariantly by averaging.

\begin{lemma}\label{rs:divlemma}
For each residual slot $j$, multiplication by $y_j$ on this free module is divisible by $t_j$.
\end{lemma}
\begin{proof}
First impose $t_j$ and then $y_j$ by adding their Koszul complexes. The top cohomology is $\cM/(t_j,y_j)\cM$, with the deformed module understood when appropriate. On the other hand these equations add a full slot to the original $n$. Branching expresses the top cohomology as a sum for partitions obtained from $\lambda$ by adding a box. Those with a box below the diagonal have $b$ increased by one and give zero in this degree. If a larger square occurs, its full fibre at the homogeneous pair vanishes by the line bound in \S\ref{concentration}, since the quotient by $x$ has length $d$. For clarity, the bound for this partial complex follows by adding all remaining nilpotent equations on the fibre as in Lemma~\ref{rs:free}. Every full label would still have the larger square. Vanishing on the special family implies vanishing on the deformation.

The remaining boxes enlarge $\alpha$ in its first $d$ rows, leaving $d,\beta,b$ unchanged. By Lemma~\ref{rs:free} these summands are free over the other first coordinates, also over the nilpotent base. Their ranks add to the original rank, since
\[
    \sum_{\alpha^+}[z^u]s_{\alpha^+}s_\beta p_1^{R-1}
       =[z^u]s_\alpha s_\beta p_1^R
\]
by Pieri in $d$ variables. The surjection from $\cM/t_j\cM$ to the indicated quotient is between free modules of the same finite rank, hence is an isomorphism.
\end{proof}

\subsection{The summands and their stabilizers}
Write $y_j=t_j B_j$ on the module. Since the $t_j$ are regular, the matrices $B_j$ commute with one another and with every coefficient action. They have weight zero. On the special family they are therefore constant matrices, and their joint generalized eigenspaces are indexed by assignments $\omega$, with eigenvalues $c_{\omega(j)}$. This follows from the support on the graphs after inverting the $t_j$. Write $W_\omega$ for these spaces.

\begin{lemma}\label{rs:stabilizer}
We have $\dim W_\omega=m_\omega$. The stabilizer $\prod_i\Sn_{s_i}$ of $\omega$ fixes $W_\omega$ pointwise.
\end{lemma}
\begin{proof}
At distinct nonzero $t_j$ the ordered cover factors into an origin cluster and the labelled simple residual points, by the product description of the isospectral scheme on disjoint open sets. Only the orderings putting the first $n$ points in the origin cluster survive. In the summand under consideration the latter cluster at the reduced point has branch orders $a_i=M-s_i$.

We recall the local calculation from \S\ref{sc:geom}. Near a complete intersection with $d$ distinct tangents and orders $a_i\ge d$, the equations for its reduced punctual component are that the two low parts vanish and that the second equation restricted to branch $i$ vanish in degrees $d,\ldots,a_i-1$. Indeed the branches lift after ordering the tangents, and no order can increase near this point. The length is the sum of the orders. These conditions give independent differentials since the homogeneous terms of each degree at least $d$ can prescribe all $d$ branch values. They describe the reduced component also on the Hilbert scheme, since deformation of the two equations maps smoothly to it, by the conormal description of the tangent space. Its index is the decreasing rearrangement of $(a_i-d)_i$.

In \eqref{rs:slice} the two low parts and the coefficients $v_{ih}$ with $h<a_i$ give these $n+d$ independent equations. The remaining $s_i$ coefficients on each line give independent parameters for the distinct nonzero roots by the Vandermonde determinant. Thus fixing the $t_j$ cuts transversely to the reduced support. The Cohen--Macaulay module of Theorem~\ref{sc:main} has length $m_\omega$ on this section. Indeed on completing along a smooth point of its support it is finite free over parameters along that support, of rank the generic length. The same argument after adjoining the parameters of the slice and cutting by the graph of the map proves the transverse pullback assertion, even with nilpotents. This gives the stated dimension. Assignments with a negative $\delta_i$ have empty support off the diagonals.

A transposition of residual labels has trace $[z^u]s_\alpha s_\beta p_2p_1^{R-2}$ on $W$ by \eqref{rs:gen}. Expanding the power sums, this is exactly the sum of $m_\omega$ over fixed assignments. Nonfixed assignments contribute zero to the trace and on each fixed assignment the trace is at most the dimension. Thus each such transposition acts as the identity on every summand it preserves. They generate the stabilizer.
\end{proof}

Over the nilpotent base the decomposition lifts uniquely by lifting the spectral idempotents of the commuting $B_j$. Concretely, a sufficiently large power of $\prod_i(B_j-c_i)$ vanishes, so one can use the Chinese remainder theorem for the distinct $c_i$. The projectors have weight zero. Project equivariant lifts of the generators to the corresponding summands. They remain bases by reduction modulo $\eps$. Thus on the summand of $\omega$ the stabilizer acts just by permuting the $t_j$ in the coefficient ring. In particular, the matrix of every invariant coefficient action has entries symmetric separately in the $s_i$ variables on each branch. If the weight of that action is $w$, its coefficient of $\eps^k$ has ordinary polynomial degree $w+k$ in the $t_j$.

\section{Removing the transverse action}\label{rs:finish}
Choose formal series $c_i(X)$ with distinct constants $c_i=c_i(0)$. Fix $a_i=d+\delta_i$ adding to $n$, and suppose $m_\delta>0$. Fix also units $r_i(x)$ in $\C[[x]]$. We want the length-$n$ germ with equations
\begin{equation}\label{rs:target}
     F_\eps=\prod_{i=1}^d(y-xc_i(\eps x)),\qquad
     G_\eps(x,xc_i(\eps x))=x^{a_i}r_i(x).
\end{equation}
The second equation is specified modulo $F_\eps$. Put
\[
   L_{i,\eps}=\prod_{j\ne i}
         \frac{y-xc_j(\eps x)}{c_i(\eps x)-c_j(\eps x)}.
\]
Then $G_\eps=\sum_i L_{i,\eps}x^{a_i-d+1}r_i(x)$ works. Branch values determine the class modulo $F_\eps$ by division by this monic polynomial, followed by Vandermonde interpolation after inverting $x$. Moreover, it suffices to prescribe each $r_i$ modulo $x^d$. Ratios of two such choices are $1+x^d h_i(x)$, which are the branch values of the common unit $1+\sum_i x L_{i,\eps}h_i(x)$. This observation will keep the length-$n$ germ fixed while $M$ increases.

\subsection{Deformation to any prescribed order}
Fix $L\ge1$ and take $\eps^L=0$. In \eqref{rs:slice} replace $F,L_i$ by $F_\eps,L_{i,\eps}$. This gives polynomials modulo $\eps^L$, homogeneous with $\deg\eps=-1$. The quotient stays finite free of rank $N$. Indeed it is finite by nilpotence and lifting generators, and the Koszul complex on the two equations is a resolution by filtration in $\eps$, since the special equations form a regular sequence. The successive quotients of the algebra are copies of the original free algebra, so lifts of its basis are free generators. The preceding results therefore apply.

Choose $H>\max_i a_i+d+L$ and $M$ so large that all $s_i=M-a_i$ exceed $H+d+2$. Take an assignment with these counts and work on its lifted summand. In the following identities coefficients of $f,G$ act by commuting matrices. We first show
\begin{equation}\label{rs:vanish}
         f_{<d}=0,\qquad y_j=t_j c_{\omega(j)}(\eps t_j)
                   \quad\text{on this summand}.
\end{equation}
Each labelled point satisfies both equations scheme-theoretically, since it does so on the reduced isospectral scheme before base change. Write $f_{<d}=\sum_{h<d} f_h$ with $f_h$ homogeneous in $x,y$. Assume the terms of smaller degree than $h$ have vanished. Substitute $x=t_j,y=t_j B_j$ into $f$, cancel $t_j^h$ and reduce modulo $t_j$. This gives
\[
                       f_h(1,B_j)=0\pmod {t_j}.
\]
To prove that the coefficient matrices of $f_h$ vanish, induct on their $\eps$-order $k$ from zero to $L-1$. At order $k$ only the constant matrix $B_j\bmod\eps$ enters. For a fixed branch $i$ this matrix is the same for every $j$ assigned to $i$, since conjugation by its stabilizer permutes them and is trivial on $W_\omega$. Thus the resulting polynomial matrix is divisible by every $t_j$ on this branch. Its degree $d-h+k$ is less than $s_i$, so it vanishes identically. This gives evaluations at $d$ commuting matrices whose pairwise differences are invertible, since their respective sole eigenvalues are distinct. The Vandermonde matrix over their commutative algebra is invertible. All $h+1$ coefficients vanish, completing the two inductions. With $f=F_\eps$, cancel $t_j^d$ from its equation. All factors except the one for $\omega(j)$ are invertible by reduction modulo $\eps$. This proves \eqref{rs:vanish}.

\subsection{Prescribing the germ and cancelling symmetric polynomials}
Write $G_i(x)=G(x,xc_i(\eps x))$. This is monic of degree $M$, since its low part has degree at most $d-1+L-1<M$ and the interpolating terms are exactly $\sum_{h=d}^M v_{ih}x^h$. Equation~\eqref{rs:vanish} gives
\begin{equation}\label{rs:division}
   G_i(x)=\prod_{\omega(j)=i}(x-t_j)
             \left(x^{a_i}+\sum_{k=1}^{a_i} C_{ik}\,x^{a_i-k}\right).
\end{equation}
Indeed each $t_j$ on the branch is a root, and differences of distinct $t_j$ are nonzerodivisors on the matrix entries. This proves divisibility successively, before any specialization. Each $C_{ik}$ is invariant under the stabilizer and has weight $k$ by monic division. Its coefficient of $\eps^\ell$ thus has positive degree $k+\ell\le H$ in the point variables.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.86cm,y=.92cm,font=\small]
\fill[sea!12] (0,1.2) rectangle (3.8,2);
\fill[gray!12] (3.8,1.2) rectangle (8.3,2);
\fill[rust!11] (8.3,1.2) rectangle (14,2);
\fill[sea!12] (14,1.2) rectangle (15.2,2);
\draw[gray] (0,1.2) rectangle (15.2,2);
\foreach \x in {3.8,8.3,14}{\draw[gray](\x,1.2)--(\x,2);}
\node[sea] at (1.9,1.60){$r_i\bmod x^d$};
\node at (6.05,1.6){free coefficients};
\node[rust] at (11.15,1.60){$H$ zero coefficients};
\node[sea] at (14.6,1.6){$1$};
\foreach \x/\z in {0/0,3.8/d,8.3/{s_i-H},14/{s_i}} {
 \draw[gray](\x,1.2)--(\x,1.07);
 \node[below] at (\x,1.05){$\z$};
}
\node[sea] at (1.9,2.44){Prescribe the germ};
\node[rust] at (11.15,2.44){Kill the entries of $C_{ik}$};
\end{tikzpicture}
\caption{Coefficients of the monic polynomial $P_i$ in increasing powers of $x$. The first $d$ on each branch determine the local ideal. At the other end, the zeros force the first $H$ elementary symmetric functions of the roots to vanish. The length of the middle interval is under our control.}\label{rs:pic}
\end{figure}

Choose distinct nonzero complex numbers $t_j$ so that on each branch the polynomial
\[
       P_i(x)=\prod_{\omega(j)=i}(x-t_j)
\]
is congruent to $r_i(x)$ modulo $x^d$ and has zero coefficients at $x^{s_i-1},\ldots,x^{s_i-H}$. Figure~\ref{rs:pic} illustrates the choice. There is room to vary the coefficient of $x^d$. Only finitely many values give a repeated root, since away from zero such a root is a critical point of the fixed part divided by $x^d$. Avoid the previously chosen roots as well.

Every separately symmetric homogeneous polynomial of degree between $1$ and $H$ now vanishes, by the elementary generators on each branch. Consequently all the $C_{ik}$ vanish, to the full order $L$ chosen at the start. Thus $G_i=x^{a_i}P_i$. This forces $G_{<d}=0$ by interpolation in successive degrees below $d$ at the distinct constant directions. The remaining $v_{ih}$ act by precisely the scalar coefficients of $x^{a_i}P_i$. Together with \eqref{rs:vanish}, this identifies the entire action after the specialization over $\C[\eps]/(\eps^L)$.

\subsection{Returning to $n$ points}
Let $D_L=\C[\eps]/(\eps^L)$. We explain why the calculation with extra points gives the ordinary pullback of $\EE_\lambda$ to the $D_L$-point \eqref{rs:target}.

After imposing the chosen first coordinates on the summand, the module is free of rank $m_\delta$ over $D_L$. Imposing in addition the coefficients of the pair just obtained and the indicated residual second coordinates makes no further quotient, because they already act by those scalars. Every other summand disappears upon imposing these data, since some second coordinate has a different eigenvalue modulo $\eps$ and $t_j\ne0$. Thus the ordinary restriction of $\cM$ to the specified ordered section has rank $m_\delta$ and is free there.

Equivalently, first specialize the pair. Taking cohomology in highest possible degree commutes with this base change, since the complex consists of bundles and has no cohomology above $-b$. The specialized complete intersection is the disjoint union of the length-$n$ germ and $R$ simple sections. Indeed this is so modulo $\eps$, where the nonzero roots are simple and the length at zero is $\sum a_i$, and the idempotents lift. All residual coordinates are prescribed roots on their respective curves. The Procesi algebra on this open locus is the sum over choices of labels for the clusters of the tensor products of their Procesi algebras. This factorization follows on the reduced ordered cover before base change and therefore also after pulling it back. The first $n$ Koszul pairs exclude any assignment of those slots to the nonzero points. Specifying the residual coordinates selects just one ordering of the simple points. What remains is the pullback of $\KK_\lambda$ for the origin factor. Again its top cohomology is the ordinary pullback of $\EE_\lambda$. By the unit observation following \eqref{rs:target} that factor is the same prescribed germ for every $M$ and $L$.

\begin{proof}[Proof of Theorem~\ref{rs:rad}]
The family \eqref{rs:target} may be taken over the entire affine $\eps$-line. It is enough to use the germs modulo $(x,y)^n$, since every punctual quotient of length $n$ is killed by that power. Their coefficients in the truncation are polynomial in $\eps$, and the quotient has constant dimension $n$ at every complex value by the branch orders. Hence the truncated family is flat. Its restrictions to $D_L$ agree with the preceding origin factors. To see this also over the nonreduced base, the monic equation $F_\eps$ gives a free rank-$d$ algebra over $D_L[[x]]$ before imposing $G_\eps$. The determinant of multiplication by $G_\eps$ is $x^n\prod_i r_i(x)$, as seen after inverting $x$. The quotient is finite and flat of rank $n$ over $D_L$ by the regular sequence modulo $\eps$. Its surjection onto the truncated family, free of the same rank, is an isomorphism.

For every $L$ the restriction of the pulled-back sheaf to $D_L$ is free of rank $m_\delta$. Thus it has this rank over $\C[[\eps]]$, by the structure theorem over a discrete valuation ring. Equivalently its generic rank on the line is $m_\delta$. Every fibre on this line has dimension at least $m_\delta$ by semicontinuity. The opposite inequality at $\eps=1$ follows from the transverse length calculation at a smooth point of the support, as in Lemma~\ref{rs:stabilizer}. The fibre is a quotient of the transverse section of length $m_\delta$.

These points are dense in each $C_\delta$. Indeed a pair with these orders lies on a unique smooth reduced component by the independent branch equations recalled above. Pairs defining a complete intersection with a first generator of order $d$ and distinct nonvertical tangents persist on an open neighbourhood there, by lifting generators of the universal ideal and applying Nakayama. On this component the orders remain fixed locally after ordering the tangents. Such a generator splits formally, up to a unit, into the branches in \eqref{rs:target}. The other generator gives the prescribed units. This proves the generic fibre assertion.

At the generic point the dimension modulo the maximal ideal is now the full length, so the maximal ideal kills the localized module. The image of $\cI_{Z_\lambda}\EE_\lambda$ therefore has smaller support dimension and is zero by purity. The reverse containment of the annihilator follows from the support. Depth is unchanged when regarded as a module over this quotient. On the smooth locus local freeness follows by Auslander--Buchsbaum.
\end{proof}

\subsection{The ordered module at collisions}\label{rs:splitproof}
\begin{proof}[Proof of Theorem~\ref{rs:split}]
Return to \eqref{rs:slice} at any $M$ in the statement. On the dense open set of distinct nonzero first coordinates each assignment gives just the graph \eqref{rs:graph} with the origin factor on the smooth locus already considered. There $\EE_\lambda$ is free over the reduced support. Transversality, with the residual points ordered, gives the scalar action of every graph coordinate on the corresponding summand. By Lemmas~\ref{rs:free} and \ref{rs:stabilizer} those summands are free over $A$ and already separated by constant projectors. Equality of the action matrices on a dense open set implies equality throughout $\Spec A$. Choosing bases on representatives of the assignment orbits and transporting them by the residual permutations proves the equivariant assertion.
\end{proof}

\section{Any number of free points}\label{rs:freepoints}
The complete intersections in the proof were used to determine the action at the origin. The conclusion extends over the full Hilbert scheme. Fix distinct points $p_1,\ldots,p_s$ in the plane. In disjoint blocks of $n_a$ ordered slots impose the equations for $p_a$ by the Koszul complex with coefficients in $P_N$. Take the multiplicity of $\boxtimes_a[\lambda^{(a)}]$ for $\prod_a\Sn_{n_a}$. Leave $r=N-\sum_a n_a\ge0$ slots free. Write
\[
     b_*=\sum_a b(\lambda^{(a)}),\qquad c_*=\sum_a(n_a+d_a),
      \qquad d_a=d(\lambda^{(a)}).
\]
For a tuple $\boldsymbol\delta$ of indices of nonzero multiplicity let $Z_{\boldsymbol\delta}$ be the reduced closure of the locus consisting of a translated member of $C_{\delta^{(a)}}$ at each $p_a$, together with $r$ distinct points away from the $p_a$. Write $m_*=\prod_a m_{\delta^{(a)}}$ using the respective diagrams.

\begin{maintheorem}\label{rs:global}
The complex on $H_N$ is concentrated in degree $-b_*$. Its sheaf is Cohen--Macaulay of codimension $c_*$ with annihilator the ideal of the reduced union of the $Z_{\boldsymbol\delta}$. Its generic rank on each such component is $r!\,m_*$. Taking the multiplicity of any $[\rho]$ for the free slots leaves the same support and replaces $r!$ by $\dim[\rho]$. If the free coordinates are recorded instead, the annihilator on $H_N\times(\C^2)^r$ is also radical, and the generic rank is $m_*$ on the corresponding closures with the extra points ordered.
\end{maintheorem}

\begin{proof}
At an arbitrary geometric point group the support into disjoint clusters. The Procesi fibre is a sum indexed by distributions of the labels among these clusters. A constrained label in a wrong cluster makes its Koszul complex contractible. For the cluster at $p_a$ with length $h_a\ge n_a$, translate to zero and add the remaining $h_a-n_a$ Koszul pairs at zero. They act nilpotently on the fibre. As in Lemma~\ref{rs:free}, full concentration and branching give the upper bound $-b(\lambda^{(a)})$ before adding the pairs. Tensoring the cluster calculations gives the upper bound $-b_*$ on the derived fibre everywhere and hence on the complex.

The partial support bound of Proposition~\ref{sc:mc} implies that the ideal of the cluster at $p_a$ is contained in the $d_a$th power of its maximal ideal in the plane. Such punctual schemes of length $h_a$ have dimension at most $h_a-d_a$ by the Hilbert function stratum formula \cite[Theorem 2.4]{BCJ}. Thus the support has dimension at most
\[
     2\big(N-\sum_a h_a\big)+\sum_a(h_a-d_a)
       = 2N-c_*-\sum_a(h_a-n_a).
\]
Duality with the transposed partitions gives the lower bound
$c_*+\sum_a b((\lambda^{(a)})')-2\sum_a n_a=-b_*$, and the same Ext argument proves Cohen--Macaulayness.

Every component must therefore have $h_a=n_a$ throughout a dense open set. The residual scheme is generically reduced, since the locus of $r$ distinct points is dense in the irreducible $H_r$. On this open set the product description identifies the sheaf, locally after ordering the residual points, with the external product from Theorem~\ref{rs:rad} tensored with the regular representation of $\Sn_r$. This proves the component and rank assertions. Taking a multiplicity is a direct summand operation. Recording the ordered coordinates gives one copy for each ordering and is finite over $H_N$ on the support. In each case the ideal of the reduced support kills the sheaf generically and therefore everywhere by purity, since the image of a subsheaf supported in smaller dimension still has smaller dimension under a finite map.
\end{proof}

\section{Equations on the free slots and powers of nabla}\label{rs:eqns}
There is a sharp test for imposing further equations on the ordered points in Theorem~\ref{rs:global}. We give it for one prescribed block at the origin. The test detects failure on global sections at high powers as well.

Let $N=n+r$ and write $Y=(\C^2)^r$ for the remaining ordered slots. Use $Q=\C[Y]$. Let $\mathcal E$ be the degree-$-b$ sheaf of Theorem~\ref{rs:global}, retaining the $Q$-action. In formulas on $H_N$ we use its finite direct image. Set $L_N=\det B_N$ for the determinant of the tautological algebra, and put
\[
 A_{N,k}=\Gamma(H_N,P_N\otimes P_N\otimes L_N^{k-1}),
 \qquad
 U_k=\Hom_{\Sn_n}([\lambda],\Tor_b^{S_n}(A_{N,k},\C_0)).
\]
The polynomial action comes from the second copy of the Procesi algebra. The first copy carries the site representation. We use the full-slot result of Theorem~\ref{mc}, which identifies the unique Tor degree and the site character for all slots constrained to zero. In the notation of Theorem~\ref{mf}, the identification with the equivariant homology module of the positive affine Springer fibre in \cite{CM} respects these polynomial actions.

Stratify $Y$ by specifying which slots are zero and which of the others coincide. A stratum $D$ with $c(D)$ distinct nonzero points has dimension $2c(D)$. For homogeneous polynomials $f_1,\ldots,f_l$ of positive degrees on $Y$ write $V$ for their common zero set. The test is
\begin{equation}\label{rs:criterion}
              \dim(V\cap D)\le r+c(D)-l
                       \qquad\text{for every }D,
\end{equation}
where the empty set has dimension $-\infty$. Regularity below is in the displayed order. For sheaves we mean Koszul exactness in positive homological degrees and ordinary regularity at points of the common zero set on the support.

\begin{maintheorem}\label{rs:test}
For every $k\ge1$ the $[\lambda]$ multiplicity in $\Tor_i^{S_n}(A_{N,k},\C_0)$ vanishes for $i\ne b$, and
\[
          U_k=\Gamma(H_N,P_N L_N^{k-1}\otimes\mathcal E)
\]
with no higher cohomology. Condition \eqref{rs:criterion} is equivalent to regularity on $\mathcal E$ and to regularity on $U_k$ for every $k\ge1$. If it fails, the sequence fails to be regular on $U_k$ for every $k\ge1$. In particular the Koszul complex for the partial slot equations followed by the $f_i$ then has additional Tor in the $[\lambda]$ multiplicity.
\end{maintheorem}
The argument here first proves failure for all sufficiently large $k$. Theorem~\ref{op:test} removes this restriction by calculating the last nonzero Tor degree at every power. In particular no more than $r$ equations can satisfy the test, by the all-zero stratum. For linear equations it reads
$\rk(f|_{\overline D})\ge l-r+c(D)$ on every diagonal subspace. Indeed that subspace is the union of its open stratum and strata with fewer distinct nonzero points, so one may replace $D$ by its closure in the test.

\begin{proof}
We first determine the fibre dimension of $\Supp\mathcal E\to Y$ over each $D$. If $r_0$ residual slots are zero and $h_1,\ldots,h_c$ are the other cluster sizes, the upper bound from Theorem~\ref{rs:global} and the dimensions of punctual Hilbert schemes is
\[
                n+r_0-d+\sum_i(h_i-1)=n-d+r-c .
\]
Equality holds. In the origin cluster impose the remaining $r_0$ zero pairs as well. The full label obtained by adding $r_0$ boxes to the first row of $\lambda$ has Durfee size $d$, contains $\lambda$ upon restriction and gives support of dimension $n+r_0-d$. At every point of that support the derived fibre with all those pairs imposed is nonzero, so the partial fibre is nonzero there too. The ordered coordinates of this cluster have only the origin in their joint spectrum. In every other cluster the full punctual scheme occurs by the product description, with no equations imposed. This proves equality for every fixed point of $D$.

It follows by the dimension formula that the part over $V\cap D$ has dimension $\dim(V\cap D)+n-d+r-c$. The uncut dimension is $n-d+2r$. The Cohen--Macaulay criterion for a regular sequence now gives \eqref{rs:criterion}. One can check all prefixes as well. The supports and the zero sets are invariant under simultaneous dilation. Any component for a prefix meets the fibre over $0\in Y$, since the map from the support to $Y$ is proper by Hilbert--Chow and the prescribed cycle. Therefore a dimension excess for a prefix survives the remaining cuts. The same reasoning applies locally on the finite ordered support, where depth agrees with the depth over $H_N$.

The complex for partial Tor is
\[
       \mathbf R\Gamma(H_N,P_N L_N^{k-1}\otimes\mathcal E)[b]
\]
by the acyclicity of $P_N\otimes P_N L_N^{k-1}$ in \S\ref{bound} and Theorem~\ref{rs:global}. Thus it has no degrees below $-b$. Its cohomology is finite graded over $Q$ by properness and the ordered action. Adding the Koszul complex at the origin of $Y$ preserves its highest nonzero degree by graded Nakayama. After this addition the full-slot theorem applies. Every full label $\nu$ contributing on restriction has $b(\nu)\ge b$, proving the opposite bound. Nonvanishing follows, for example, from the first-row extension used above.

If \eqref{rs:criterion} holds, apply the Koszul complex of the $f_i$ to the unshifted sheaf of sections before taking derived global sections. Sheaf regularity puts the result after derived global sections in nonnegative cohomological degrees. Computing instead on $U_k$ puts it in nonpositive degrees. Hence the Koszul homology on $U_k$ vanishes in positive homological degrees, which gives regularity by grading. If the test fails, a positive Koszul homology sheaf is nonzero. Tensoring with $P_N$ preserves nonvanishing. The determinant is relatively ample for Hilbert--Chow, with affine base, so relative Serre vanishing and generation make every nonzero such sheaf acyclic with nonzero sections after sufficiently high twist. The hypercohomology spectral sequence then identifies its sections with nonzero Koszul homology on $U_k$.
\end{proof}

\subsection{Character consequences}
In the following formulas $\nabla$ acts on the site alphabet $Z$ with eigenvalue the product of cell weights on each modified Macdonald polynomial. Set $\mathfrak M=(1-q)(1-t)$ with plethystic operations. Positivity means that every coefficient of $q^i t^j$ is Schur positive in $Z$. The expressions are expanded at $q=t=0$.

\begin{corollary}\label{rs:pleth}
For $\rho\vdash r$, $a,h\ge0$, $a+h\le r$ and every $k\ge1$, the series
\begin{equation}\label{rs:sympos}
      (q)_a(t)_h\,(-1)^b\,\nabla^k
        \left(s_{\lambda'}[Z]\,s_{\rho'}[Z/\mathfrak M]\right)
\end{equation}
is positive. More generally split the free slots into groups of sizes $r_i$ with $\sum_i r_i=r$, and let $\rho_i\vdash r_i$. For each group choose $D_i=0$ or $D_i=q^{a_i}t^{h_i}$ with $a_i,h_i\ge0$ and $a_i+h_i>0$. Then
\begin{equation}\label{rs:curvepos}
        (-1)^b\,\nabla^k\left(
            s_{\lambda'}[Z]\prod_i
              s_{\rho_i'}\left[\frac{(1-D_i)Z}{\mathfrak M}\right]\right)
\end{equation}
is positive. In particular one may mix $Z/(1-q)$ and $Z/(1-t)$ with $Z/\mathfrak M$ in the same product.
\end{corollary}

\begin{proof}
The bigraded Frobenius series of $A_{N,k}$ on sites and slots is
$\nabla_Z^k e_N[ZX/\mathfrak M]$ by \S\ref{gkm}. Split the slot alphabet as $X=X_0+\sum_i X_i$. Taking the Koszul Euler characteristic in the first $n$ slots replaces $X_0$ by $\mathfrak M X_0$, since a cycle of length $h$ contributes $(1-q^h)(1-t^h)$. Extract the stated label types from the dual Cauchy identity and use the sign of degree $b$ from Theorem~\ref{rs:test}. This gives \eqref{rs:curvepos} for all $D_i=0$.

For \eqref{rs:sympos} use one group and impose the first $a$ power sums of the first coordinates and the first $h$ power sums of the second coordinates. On a diagonal with $c$ moving points the first equations are the power sums in $c$ variables with positive integer weights given by cluster sizes. The first $c$ such sums have only the zero solution. Indeed collect equal nonzero variables and use the Vandermonde determinant, since the weights in each group add to a positive integer. Hence a prefix of length $a$ cuts codimension $\min(a,c)$ by the parameter criterion in a polynomial ring. The second set acts on independent variables. The total codimension on that diagonal is at least $a+h-r+c$, since $a+h\le r$ and $c\le r$. The test applies. These equations are invariant under the residual symmetric group, so their Koszul factors give exactly $(q)_a(t)_h$.

For the other choices in \eqref{rs:curvepos}, impose the monomial $u_j^{a_i}v_j^{h_i}$ in each slot of a group with $D_i\ne0$. If $l$ slots are constrained, at least $c-(r-l)$ of the moving clusters contain a constrained slot. Each such cluster loses at least one dimension. This proves the test, and a cycle of length $h$ in the group contributes $1-D_i^h$ to the Euler characteristic. Extraction gives \eqref{rs:curvepos}.
\end{proof}

The restriction $a+h\le r$ in \eqref{rs:sympos} matters already with one free point. For $n=r=k=1$, taking $a=h=1$ gives
\[
   \nabla(s_1^2)=s_2+(q+t-qt)s_{11}.
\]
This follows from the two modified Macdonald polynomials $s_2+q s_{11}$ and $s_2+t s_{11}$. The negative coefficient occurs on imposing both coordinates of the one remaining point.

\medskip
\section{The last homological degree}
We now compute the size of a failure of regularity in Theorem~\ref{rs:test}. In the remaining three sections write $R_j$ for the polynomial ring on $j$ ordered points. Earlier $R_n$ denoted its diagonal coinvariant quotient.
Let $H_N=\Hilb^N(\A^2_\C)$, $P_N$ the Procesi bundle in its algebra normalization and $L_N$ the determinant of the tautological bundle. The two bundles $P_N$ in
\[
        A_{N,k}=\Gamma(H_N,P_N\otimes P_N\otimes L_N^{k-1}),
                  \qquad k\ge1,
\]
carry the two ordered coordinate actions. Use the second action, with $N=n+r$, $n\ge1$, and write $Q=R_r$. For $\lambda\vdash n$ let $b(\lambda)$ be the number of cells strictly below the diagonal, and $d(\lambda)$ the Durfee size. Put
\[
          U_k=\Hom_{\Sn_n}([\lambda],\Tor_{b(\lambda)}^{R_n}(A_{N,k},\C_0)).
\]
We use Theorem~\ref{mc} on all slots and Theorem~\ref{rs:test} on the constrained slots. They give vanishing in every other degree and nonvanishing in the displayed one. We will also use the full-slot conclusion for an unconditioned block. Geometrically these results concern the Koszul complexes on the ordered coordinates of $P_N$. The full $\lambda$ complex on $H_n$ has a single Cohen--Macaulay sheaf $\EE_\lambda$ in cohomological degree $-b(\lambda)$.

Stratify $Y=\Spec Q$ by specifying all coincidences and which points are zero. For a stratum $D$ let $c(D)$ be the number of distinct nonzero locations. For a prime $\mathfrak p$ take the stratum of its geometric generic point.

\begin{maintheorem}\label{op:test}
For every $k\ge1$ the $Q$-module $U_k$ is finite with full support, and
\begin{equation}\label{op:pd}
              \pd_{Q_{\mathfrak p}}(U_k)_{\mathfrak p}=r-c(D).
\end{equation}
For any list $f_1,\ldots,f_l$ in $Q$ with nonempty common zero set $V$, the last nonzero homological degree of its Koszul complex on $U_k$ is
\begin{equation}\label{op:ex}
          \max_D\big\{l-r-c(D)+\dim(V\cap D)\big\},
\end{equation}
ignoring empty intersections. For a nonzero finite $Q$-module $M$ the last nonzero degree of $\Tor^Q(U_k,M)$ is
\begin{equation}\label{op:any}
       \max_{\mathfrak p\in\operatorname{Supp}M}
         \{r-c(D(\mathfrak p))-\depth M_{\mathfrak p}\}.
\end{equation}
\end{maintheorem}
In particular \eqref{op:ex} strengthens Theorem~\ref{rs:test} by detecting failure at each power and giving its size. No homogeneity is needed. Imposing both coordinates at zero on one free point has an extra degree already at the first power.

\begin{proof}
The ring of symmetric functions on the ordered pairs acts equally on the two factors, and $A_{N,k}$ is finite over the second polynomial ring by properness over the cycle space. To compute the derived fibre over a point of $Y$, first place all the slots at their indicated positions. This adds $b(\lambda)$ to the homological degrees of the derived fibre of $U_k$ by partial concentration.

We spell out factorization here. One may extend the ground field to an algebraic closure of the residue field and work at the resulting rational point. The residue-field Tor dimensions commute with this operation by base change of a free resolution. Complete at the cycle with the indicated multiplicities. A finite scheme in that formal neighbourhood splits uniquely into the parts over the distinct locations by lifting idempotents. The ordered cover is the disjoint union over distributions of the labels of the products of the smaller ordered covers. This follows on the disjoint-support open sets after ordering the clusters, since the isospectral cover is the reduced closure over distinct points. Completion preserves the resulting identities. The determinant is the product of determinants. Proper base change for completions and the external product formula now give the corresponding completed tensor products of the smaller $A$ modules, with the orders of the first set of labels contributing copies. Equivalently one can use derived sections since the bundles in the definition of $A$ have no higher cohomology by \S\ref{concentration}. Prescribing the second coordinates selects their given distribution. Translating a location to zero preserves the full-slot calculation.

If $r_0$ free points are zero, the largest possible $b$ in the origin cluster is $b(\lambda)+r_0$. Each added box contributes at most one and adding successive new bottom rows attains the bound by branching. On a nonzero cluster of size $v$ the largest possible value is $v-1$, attained at sign. Nonvanishing for these choices is part of the full-slot theorem. Adding and subtracting the initial shift gives $r-c(D)$, proving \eqref{op:pd} by the residue-field test.

By Auslander--Buchsbaum the depth at $\mathfrak p$ is $\operatorname{ht}\mathfrak p-r+c(D)$. The last Koszul index is the length of the list minus the infimum of these depths on $V$. The least height on $V\cap D$ is $2r-\dim(V\cap D)$ by taking generic points. This proves \eqref{op:ex}.

For \eqref{op:any} resolve $(U_k)_{\mathfrak p}$ minimally over the local ring. Tensoring with $M_{\mathfrak p}$ gives a complex of depth $\depth M_{\mathfrak p}-\pd(U_k)_{\mathfrak p}$. Indeed apply derived Hom from the residue field and use the tensor identity for a finite free complex. The differentials of the minimal resolution vanish on the residue field. The infimum of the local depths of a bounded coherent complex is its lowest cohomological index. The depth spectral sequence gives the lower bound and an associated prime of the first nonzero cohomology gives equality there. Negating proves the formula.
\end{proof}

\subsection{Several products}
Take finite subsets $D_v$ of a set of $s$ variable points. On each subset use one of the modules $U_k$, with its own prescribed partition, and extend to $R_s$ by adjoining the remaining variables. One may also use $A_{|D_v|,k}$ itself. In the latter case count zero as an ordinary moving location for that factor. For a common coincidence stratum let $c_v$ count the locations of its points in $D_v$ under the appropriate convention, and let $c$ count all distinct nonzero locations. Then the last homological degree of the derived tensor product is
\[
           \max_D\left\{\sum_v(|D_v|-c_v)-2(s-c)\right\}.
\]
Indeed the same proof adds the local projective dimensions before subtracting height. In particular any two such modules have zero higher Tor against one another on the same set of points. For each, the local projective dimension is at most $s-c$.

\section{The singular fibre from the punctual algebra}
Let $B=\C[X,Y]/I$ be a punctual algebra of length $n$ at zero. For induction and lattice diagram characters of Procesi fibres see \cite{Lattice}. Here we want the Betti numbers at the given ideal. The fibre $P(I)$ of $P_n$ is generated by the ordered coordinates. Multiplication followed by the alternating projection is perfect, with values in $\det B$ carrying sign \cite{H1}. For $h\le n$ define
\[
 D_h=\{u\in B^{\otimes h}:\ \Alt_h(uv)=0
                         \text{ for every }v\in B^{\otimes h}\},\qquad
 T_h=B^{\otimes h}/D_h ,
\]
where $\Alt_h(b_1\otimes\cdots\otimes b_h)=b_1\wedge\cdots\wedge b_h$ and $T_0=\C$.

\begin{maintheorem}\label{op:sing}
For $\lambda\vdash n$ let $k=n-\lambda_1$. All multiplicities
\[
          \beta_{i,\lambda}(I)=
       \dim\Hom_{\Sn_n}([\lambda],\Tor_i^{R_n}(P(I),\C_0))
\]
are given by the three consecutive chain groups and the rank formula below, using only $T_h$ for $h\le\min(n,k+i+1)$. In particular
\[
     \dim(\EE_\lambda\otimes\kappa(I))=\beta_{b(\lambda),\lambda}(I).
\]
For fixed $k,i$ the computation has polynomial arithmetic cost in $n$ given the multiplication table of $B$.
\end{maintheorem}

\begin{proof}
We first identify $T_h=P(I)^{\Sn_{n-h}}$, keeping the first $h$ positions. Every ordered coordinate pair satisfies $I$ by evaluation in the tautological algebra. Invariants in the remaining positions are generated over the first positions by the power sums on the rest, which reduce to the negatives of the sums on the marked positions. Indeed the total trace of a positive monomial on the punctual algebra is zero. Thus the map from $B^{\otimes h}$ is onto. A product of $n$ evaluated entries has alternating projection proportional to their exterior product in $\det B$, by the determinant evaluation on the isospectral scheme. This holds even at a nonreduced fibre by the sign-line identification. The perfect pairing therefore tests a proposed relation by multiplying by arbitrary entries in the first $h$ positions and completing with arbitrary $n-h$ entries. Exterior duality gives precisely $D_h$.

Here is the rank formula. Use the complex
\[
        C_j=P(I)\otimes\bigwedge^j(\C^2\otimes\C^n)
\]
with the Koszul differential on the two coordinates at each position. Take invariants on the last $n-k$ positions and retain the action of $\Sn_k$ on the marks. For every $\rho\vdash k$ compute the dimensions $c_{j,\rho}$ of the $[\rho]$ multiplicity space and the ranks $d_{j,\rho}$ of its outgoing differential. Use zero outside the complex. Then
\begin{equation}\label{op:algorithm}
   \beta_{i,(n-k,\rho)}
       = c_{i,\rho}-d_{i,\rho}-d_{i+1,\rho}
       -\sum_{\substack{\tau_1>n-k\\ \tau/\rho\ \mathrm{horizontal}\\|\tau|=n}}
                                \beta_{i,\tau}
\end{equation}
when $(n-k,\rho)$ is a partition. Start with $k=0$ and proceed upwards. Indeed the first three terms give the multiplicity after invariants by exactness, and Pieri gives the triangular subtraction. For first part $n-k$ all columns must lose one cell.

To compute the three invariant chain groups, specify the exterior basis state at each mark from $1,dx,dy,dx\wedge dy$. Among the remaining positions prescribe the counts of the four states. A representative uses $l\le j$ nonempty unmarked positions. Its coefficient space is $T_{k+l}$ with the symmetries of the stabilizer of the states. Permuting equal singleton states acts by sign and permuting double states acts trivially. Extend a coefficient to the orbit by the exterior signs. On each position the differential deletes one exterior letter and multiplies by the corresponding coordinate. When the position becomes empty one may compute directly in $T_{k+l}$ and sum over its possible former positions. Concretely, for a fixed output representative only a single new position can occur in a source term. Compute its coefficient at the first unused index and sum its translates over the unused block. The result is expressed in the used positions as follows. On a polynomial $g$ in the old positions times $f$ in the new position this sum is
\[
           g\left(n f(0)-\sum_{\rm old} f(X_j,Y_j)\right).
\]
Here the displayed trace already includes the number of choices. Exterior signs come from deleting the specified letter in wedge order. This supplies all differential matrices without enumerating orderings. A primitive Young idempotent on the $k$ marked positions gives the multiplicity matrices. Alternatively for fixed $i$ one can enumerate all exterior monomials, polynomially many, using the same orbit representatives for the coefficients.

All annihilators are kernels of matrices with entries given by multiplication and exterior projection. For fixed $k,i$ the largest tensor power is bounded and the indicated operations have polynomial arithmetic cost. Finally the ordinary fibre of the sheaf is the first possible homology of its shifted complex because highest cohomology commutes with derived restriction. This is the last assertion of the theorem on dimensions.
\end{proof}

\subsection{A closed answer for the standard representation}
\begin{maintheorem}\label{op:standard}
Let $s=\dim\soc B$ and $n\ge2$. For $\lambda=(n-1,1)$ one has
\[
       \beta_{1,\lambda}(I)=
         \begin{cases}
           1& B\text{ curvilinear},\\
           s+1&\text{otherwise}.
         \end{cases}
\]
In the second case the standard multiplicity is naturally $I/(X,Y)I$ via a relation on one marked point.
\end{maintheorem}
\begin{proof}
The curvilinear case follows from the usual monogenic presentation. Indeed write $I=(Y-f(X),X^n)$. The fibre is obtained by imposing $Y_i=f(X_i)$ and the elementary symmetric equations in the $X_i$. The former give one permutation representation and the latter only trivial representations among minimal relations. Assume embedding dimension two. Put $\m=(X,Y)$, $J=\ker(R_n\to P(I))$ and $\mathfrak n=(X_i,Y_i:i\le n)$. The first Tor is $J/\mathfrak n J$. Let $G$ permute all but position one. The $G$-invariants of $J$ are generated over $R_n^G$ by the total moments and $I$ in position one, by the one-mark presentation. The full invariants are generated by the total moments. Thus after removing the trivial representation the map from $I/\m I$ is onto.

Modulo the positive total moments the one-mark ring is $\C[X,Y]/\m^n$. Indeed the inverse product generating series on one marked position gives all products of $n$ positive monomials as relations and no others by multisymmetric elimination. To see both inclusions, write the remaining symmetric polynomials as sums over distinct slots of products of positive monomials. Inclusion--exclusion on coincidences expresses each such sum in the power sums. Modulo total moments a power sum on the other slots becomes the negative of its one marked monomial. Hence the sum over $j$ distinct slots becomes $(-1)^j j!$ times the product at the mark, giving zero for $j=n$. Conversely the substitution defines a homomorphism modulo $\m^n$. Indeed the orbit sums with at most $n-1$ distinct slots form a basis after division by the factorials of repeated entries. Multiplication of sums on arbitrary lists runs over partial matchings of the lists. The same formula holds after substitution by the polynomial identity for a constant alphabet of size $u$, evaluated at $u=-1$. Terms requiring at least $n$ distinct slots vanish modulo $\m^n$. Since embedding dimension is two, $\m^{n-1}\subset I$ by counting the first two Hilbert function values. Thus $\m^n\subset\m I$. It remains to check that $(\mathfrak n J)^G$ maps to zero modulo $\m I$ in this one-mark ring.

By averaging, the only further products to consider have the form
$\sum_{j\ne1} X_j f(1,j)$ or its $Y$ analogue, with $f$ a two-mark relation. Indeed one may average first on the positions other than the mark and the multiplier position, then eliminate their symmetric polynomials. Modulo total moments this becomes $-X_1 f(1,1)$. By the two-mark description the residue $u$ of $f$ in $B\otimes B$ belongs to $D_2$. This means that $u$ is symmetric and $(z\otimes1)u=(1\otimes z)u$ for all $z\in B$. Equivalently it defines a $B$-linear map $F:B^*\to B$ by contraction. Write $\delta(u)$ for its product in $B$.

If $B$ is not Gorenstein every such map has image in the maximal ideal. Otherwise it is onto and hence an isomorphism. For $\psi\in B^*$ one has $\psi(\delta(u))=\Tr(F\circ m_\psi)$, where $m_\psi(z)=z\psi$. This endomorphism is multiplication by $F(\psi)$ and has trace zero. If $B$ is Gorenstein the same formula shows $\delta(u)$ belongs to the socle, since applying $z\in\m$ on one factor makes that trace zero.

In the Gorenstein case $I$ is a complete intersection. Write its generators locally as $AX+BY,CX+DY$, with the four coefficients in $\m$. The socle is generated by $AD-BC$, by the comparison of the two Koszul resolutions for $I\subset\m$ and duality. Both $X(AD-BC)$ and $Y(AD-BC)$ lie in $\m I$ by the adjugate formula. This proves the required vanishing in both cases. Finally $\dim I/\m I=s+1$ by the minimal resolution of a finite-colength ideal in the regular local plane, whose quotient has last Betti number $s$.
\end{proof}

\section{Two levels of diagonal orders}\label{op:two}
Write $X_i$ for a pair of coordinates, $P_{ij}$ for the ideal of equality of two pairs, and $J_h$ for the ideal of plane alternants on the first $h$ pairs. For $2\le m<n$ let $Z_{l,h}$ parametrize nested punctual subschemes of lengths $l,h$ at the origin. For $l=0,h$ use the ordinary punctual scheme. Put
\[
       E_{m,n}=\max_{\substack{0\le l\le m,\ 0\le h-l\le n-m\\h>0}}
                    \{\dim Z_{l,h}-(h-1)\}.
\]
\begin{maintheorem}\label{op:prod}
For $a,b\ge1$ one has
\[
             J_n^a J_m^b
                =\bigcap_{i<j\le n}P_{ij}^{a+b\,\one_{j\le m}}.
\]
These ideals are free over $\C[y_1,\ldots,y_n]$ for all positive $a,b$ if and only if $E_{m,n}=0$. If $E_{m,n}>0$ they fail flatness at all sufficiently large common dilations of each pair of positive powers.
\end{maintheorem}
The product assertion is Turner's Conjecture 1.13(2) for two levels \cite{T}. The proof of nonflatness in \cite{AS} is independent of this assertion and of the concentration results. The product formula in arbitrary depth fails by \cite{Cat}.

\begin{proof}
On $H_n\times H_m\times(\A^2)^{n-m}$ put one ordered cover on each Hilbert scheme. On the product of the covers set the first $m$ ordered points in the first cover equal to the ordered points in the second, and the last $n-m$ equal to the individual points in the last factor. This imposes $2n$ equations. The ambient scheme is Cohen--Macaulay of dimension $4n$ by finite flatness over a smooth scheme. At a fixed cluster of size $h$ with $l$ points in the first block, the fibre dimension is at most $h-1+\max(0,l-1)$, by finiteness of the ordered covers and the punctual dimension theorem. Allowing two dimensions for the location gives at most $2h$, with strict inequality if $h\ge2$ and $l<h$. Summing gives the expected dimension, so the equations are regular at their common zeros.

Take the sign multiplicity for simultaneous permutations of the first $m$ positions and push the finite covers down to the displayed smooth product. This gives a Cohen--Macaulay sheaf $D$ of pure dimension $2n$, as it is a direct summand under a finite map. Its support is the closure of the distinct locus with the two smaller sets of coordinates recorded. To see this, every possible extra component must have collisions exclusively within the first block. There the ordered algebras factor over the separated clusters. On a cluster entirely in this block, of length $h$, the sign summand on the two copies of $H_h$ is supported on their diagonal. Indeed its ordinary fibre at $(I,J)$ is
\[
          \Hom_{\Sn_h}\bigl(\sgn,P(I)\otimes_{R_h}P(J)\bigr).
\]
By dualizing and the perfect sign pairing, its dual is the equivariant $R_h$-linear Hom between the two Procesi fibres, up to one-dimensional factors. This vanishes for $I\ne J$ since the fibres are the images of distinct skyscraper sheaves under the McKay equivalence $\mathbf R\Gamma(P_h\otimes -)$ of \cite[\S5]{H2}, using the determinant twist. Separating clusters commutes with taking sign by restriction to the stabilizer of a distribution. The diagonal condition drops the dimension strictly at every nontrivial such cluster. Hence no extra component exists. On the distinct locus the summand has rank one. The support is irreducible since that locus is, and purity gives the reduced annihilator. In particular the smaller scheme lies inside the larger.

Tensor $D$ by the vector bundle
\[
                      L_n^a\boxtimes(P_m L_m^{b-1})\boxtimes\OO.
\]
Call the result $D'$. The second copy of $P_m$ records an output ordering. We may work on this finite cover as well. The sheaf is still Cohen--Macaulay and the support is finite over the preceding one. The ordered coordinates at the output and the last $n-m$ individual points give an action of $R_n$. The projection to these coordinates is proper by Hilbert--Chow. On the distinct locus the output ordering now determines all data and the sheaf is a line.

On taking derived sections of the Koszul resolution before sign projection the two modules to match in the first $m$ slots are
\[
    J_n^a\otimes\sgn_n^a=\Gamma(H_n,P_n L_n^a),\qquad
    A_{m,b}=\sgn_{\rm out}^{b-1}\otimes J_{\rm out}^{b-1}A_{m,1}.
\]
We use \S\ref{concentration} for these identities and higher vanishing. The last $n-m$ slots match free polynomial variables. The resulting derived tensor over the middle polynomial ring has cohomology in nonpositive degrees, whereas the derived sections of $D'$ have cohomology in nonnegative degrees. Thus $D'$ is acyclic and its sections are the sign multiplicity in the ordinary tensor product.

Evaluate at the identity ordering on the distinct locus. This injects the sections into the rational function field by purity. The image is precisely $J_n^a J_m^b$. Here are the details of the signs. A spanning element on the first side is a product of $a$ alternants and a polynomial. Its alternants cancel the twist under permutations of the $m$ middle variables. On the second side a spanning element is a product of $b-1$ output alternants and a polynomial in the middle and output coordinates, since $A_{m,1}$ is the coordinate ring of the permutation graphs. The sign projection therefore alternates the remaining polynomial in the middle coordinates. Evaluation at the identity contributes one more alternant on those $m$ positions. Conversely one may put that alternant entirely in the middle polynomial before projection, and arbitrary multipliers in the output and the last $n-m$ variables. This gives all products. The resulting normalization of the rational trivialization is fixed by this calculation.

It remains to check extension from configurations with at most one double point. A cluster contributes codimension at least $2(h-1)$ less its punctual dimension. For $l=0,h$ this dimension is $h-1$ by \cite{Br}. For $1\le l\le h-2$ it is at most $(h-1)+(l-1)\le 2h-4$. When $l=h-1$ the shorter quotient is specified by a line in the socle. The line is unique at a curvilinear algebra. The other algebras have dimension at most $h-2$ as a family by irreducibility \cite{Br}, and their socles have dimension at most $h-1$. This gives the bound $2h-4$ for $h\ge3$. For $h=2$ there is only one shorter quotient of length one. Two double points also cost at least two. Thus every section on that open set extends by Cohen--Macaulayness. Over this open set the product just computed is locally the indicated pair power by the single-level formula of \cite{H1}. One may localize the section calculation since the output base is affine. Intersecting these pair conditions in the rational function field proves the product formula, since the powers of each pair ideal are primary, as is seen by expanding in the two coordinate differences.

Finally the support downstairs from the output ordering is the entire closure of the ordinary nested locus with the remaining points ordered. Its projection forgetting their order is finite and surjective onto the nested scheme by \cite[Theorem 3.8]{GRS}. On the output ordering the support still maps onto it by finiteness and density. Over a coincidence stratum, ordering the residual cycle has only finite choices. With all $y_i=0$ imposed, the dimension contributed by a cluster is at most $1+\dim Z_{l,h}$. If $E_{m,n}=0$ the total dimension is at most $n$, so these equations are regular on $D'$. Derived sections of their Koszul complex on $D'$ have no negative cohomology. Acyclicity now gives vanishing of positive Koszul homology on the product ideal. Freeness over the $y$ variables follows by lifting a homogeneous basis of the quotient and using graded induction and the Hilbert series. Each total degree is finite.

If one cluster exceeds the bound, take all other points distinct on the line. The zero locus has dimension greater than $n$. At the generic point of a component of excess dimension the $n$ equations have grade less than $n$ on $D'$, so their Koszul complex has a nonzero positive homology sheaf. Replacing $(a,b)$ by $(ta,tb)$ twists that complex by the $(t-1)$st power of $L_n^a\boxtimes L_m^b$, ample relative to the affine output space by Hilbert--Chow and finiteness of the orderings. For $t$ large all terms and homology sheaves are acyclic and generated by their sections. The nonzero homology sheaf therefore gives positive Koszul homology on $J_n^{ta}J_m^{tb}$, proving nonflatness.
\end{proof}

\medskip
\noindent\textbf{Question.} Which pairs $m,n$ satisfy $E_{m,n}=0$? The dimensions for $m=8,n=16$ already violate the inequality. The case $m=n-1$ satisfies it by the socle bound $\dim\{\dim\soc=s\}\le n-\binom{s+1}2$ of Lemma~\ref{socdim}.

\end{document}